\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  10pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1.8cm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\makeatletter
\newbox\HAIbox
\newif\ifHAIopen
\def\HAIbold{b}\def\HAIboldx{bx}
\protected\def\HAIchar#1#2#3#4{%
  \leavevmode
  \ifHAIopen\else\ifnum#1=1 \else\hskip0pt plus .05em\relax\fi\fi
  \ifnum#1=2 \HAIopentrue\else\HAIopenfalse\fi
  \begingroup
  \ifx\f@series\HAIbold \def\HAIstyle{B}\def\HAIid{#3}%
  \else\ifx\f@series\HAIboldx \def\HAIstyle{B}\def\HAIid{#3}%
  \else \def\HAIstyle{R}\def\HAIid{#2}\fi\fi
  \edef\HAIkey{HAIglyph@\HAIstyle @\HAIid}%
  \ifcsname\HAIkey\endcsname\else
    \setbox\HAIbox=\hbox to \dimexpr #4pt/100\relax{\vrule width0pt height8.8pt depth1.2pt%
      \pdfliteral{BT /HC 9.9626 Tf <\HAIid> Tj ET}\hss}%
    \immediate\pdfxform resources{/Font << /HC \csname HAIfont\HAIstyle\endcsname\space >>}\HAIbox
    \expandafter\xdef\csname\HAIkey\endcsname{\the\pdflastxform}%
  \fi
  \dimen@=\f@size pt\dimen@=.095\dimen@
  \scalebox{\strip@pt\dimen@}{\pdfrefxform\csname\HAIkey\endcsname\relax}%
  \endgroup}
\makeatother
\begingroup\pdfcompresslevel=0
\immediate\pdfobj stream attr {/Length1 77048 /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
>}
\edef\HAIfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /HAISUBR+HAISansSC /Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 80 /CapHeight 740 /ItalicAngle 0 /FontFile2 \HAIfile\space >>}
\edef\HAIdesc{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType2 /BaseFont /HAISUBR+HAISansSC /CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >> /CIDToGIDMap /Identity /DW 1000 /W [1 [1000] 2 [1000] 3 [1000] 4 [1000] 5 [1000] 6 [1000] 7 [1000] 8 [1000] 9 [1000] 10 [1000] 11 [1000] 12 [1000] 13 [1000] 14 [1000] 15 [1000] 16 [1000] 17 [1000] 18 [1000] 19 [1000] 20 [1000] 21 [1000] 22 [1000] 23 [1000] 24 [1000] 25 [1000] 26 [1000] 27 [1000] 28 [1000] 29 [1000] 30 [1000] 31 [1000] 32 [1000] 33 [1000] 34 [1000] 35 [1000] 36 [1000] 37 [1000] 38 [1000] 39 [1000] 40 [1000] 41 [1000] 42 [1000] 43 [1000] 44 [1000] 45 [1000] 46 [1000] 47 [1000] 48 [1000] 310 [1000] 49 [1000] 50 [1000] 51 [1000] 52 [1000] 53 [1000] 54 [1000] 55 [1000] 56 [1000] 57 [1000] 58 [1000] 59 [1000] 60 [1000] 61 [1000] 62 [1000] 63 [1000] 64 [1000] 65 [1000] 66 [1000] 67 [1000] 68 [1000] 69 [1000] 70 [1000] 71 [1000] 72 [1000] 73 [1000] 74 [1000] 75 [1000] 76 [1000] 77 [1000] 78 [1000] 79 [1000] 80 [1000] 81 [1000] 82 [1000] 83 [1000] 84 [1000] 85 [1000] 86 [1000] 87 [1000] 88 [1000] 89 [1000] 90 [1000] 91 [1000] 92 [1000] 306 [1000] 93 [1000] 94 [1000] 95 [1000] 96 [1000] 97 [1000] 98 [1000] 99 [1000] 100 [1000] 101 [1000] 102 [1000] 103 [1000] 104 [1000] 105 [1000] 106 [1000] 107 [1000] 108 [1000] 109 [1000] 110 [1000] 111 [1000] 112 [1000] 113 [1000] 114 [1000] 115 [1000] 116 [1000] 117 [1000] 118 [1000] 119 [1000] 120 [1000] 121 [1000] 122 [1000] 123 [1000] 124 [1000] 125 [1000] 126 [1000] 127 [1000] 128 [1000] 129 [1000] 130 [1000] 131 [1000] 132 [1000] 133 [1000] 134 [1000] 135 [1000] 136 [1000] 137 [1000] 138 [1000] 139 [1000] 140 [1000] 141 [1000] 142 [1000] 143 [1000] 144 [1000] 145 [1000] 146 [1000] 147 [1000] 148 [1000] 149 [1000] 150 [1000] 151 [1000] 152 [1000] 153 [1000] 154 [1000] 155 [1000] 156 [1000] 157 [1000] 158 [1000] 159 [1000] 160 [1000] 161 [1000] 162 [1000] 163 [1000] 164 [1000] 165 [1000] 166 [1000] 167 [1000] 168 [1000] 169 [1000] 170 [1000] 171 [1000] 172 [1000] 173 [1000] 174 [1000] 175 [1000] 176 [1000] 177 [1000] 178 [1000] 179 [1000] 180 [1000] 181 [1000] 182 [1000] 183 [1000] 184 [1000] 185 [1000] 186 [1000] 187 [1000] 188 [1000] 189 [1000] 190 [1000] 191 [1000] 192 [1000] 193 [1000] 194 [1000] 195 [1000] 196 [1000] 197 [1000] 198 [1000] 199 [1000] 200 [1000] 201 [1000] 202 [1000] 203 [1000] 204 [1000] 205 [1000] 206 [1000] 311 [1000] 207 [1000] 208 [1000] 209 [1000] 210 [1000] 211 [1000] 212 [1000] 213 [1000] 214 [1000] 215 [1000] 216 [1000] 217 [1000] 218 [1000] 219 [1000] 220 [1000] 221 [1000] 222 [1000] 223 [1000] 224 [1000] 225 [1000] 226 [1000] 227 [1000] 228 [1000] 229 [1000] 230 [1000] 231 [1000] 232 [1000] 233 [1000] 234 [1000] 235 [1000] 236 [1000] 237 [1000] 238 [1000] 239 [1000] 240 [1000] 241 [1000] 242 [1000] 243 [1000] 244 [1000] 245 [1000] 246 [1000] 247 [1000] 248 [1000] 249 [1000] 250 [1000] 251 [1000] 252 [1000] 253 [1000] 254 [1000] 255 [1000] 256 [1000] 257 [1000] 258 [1000] 259 [1000] 260 [1000] 261 [1000] 262 [1000] 263 [1000] 264 [1000] 265 [1000] 266 [1000] 267 [1000] 268 [1000] 269 [1000] 270 [1000] 271 [1000] 272 [1000] 273 [1000] 274 [1000] 275 [1000] 276 [1000] 277 [1000] 278 [1000] 279 [1000] 280 [1000] 281 [1000] 282 [1000] 283 [1000] 284 [1000] 285 [1000] 286 [1000] 287 [1000] 288 [1000] 289 [1000] 290 [1000] 291 [1000] 292 [1000] 293 [1000] 294 [1000] 295 [1000] 296 [1000] 297 [1000] 298 [1000] 299 [1000] 300 [1000] 301 [1000] 302 [1000] 303 [1000] 304 [1000] 305 [1000] 307 [1000] 308 [1000] 309 [1000] 312 [1000] 313 [1000] 314 [1000]] /FontDescriptor \HAIdesc\space >>}
\edef\HAIcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /HAIUCSR def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
90 beginbfchar
<0001> <203B>
<0002> <3001>
<0003> <3002>
<0004> <4E00>
<0005> <4E09>
<0006> <4E0A>
<0007> <4E0B>
<0008> <4E0D>
<0009> <4E0E>
<000A> <4E13>
<000B> <4E14>
<000C> <4E1A>
<000D> <4E24>
<000E> <4E2A>
<000F> <4E2D>
<0010> <4E3A>
<0011> <4E3B>
<0012> <4E4B>
<0013> <4E5F>
<0014> <4E86>
<0015> <4E8B>
<0016> <4E8C>
<0017> <4E8E>
<0018> <4E9B>
<0019> <4EA7>
<001A> <4EBA>
<001B> <4ECA>
<001C> <4ECD>
<001D> <4ECE>
<001E> <4EE5>
<001F> <4EEC>
<0020> <4EF6>
<0021> <4EFB>
<0022> <4EFD>
<0023> <4F46>
<0024> <4F4D>
<0025> <4F53>
<0026> <4F55>
<0027> <4F5C>
<0028> <4F60>
<0029> <4F8B>
<002A> <4F9B>
<002B> <5047>
<002C> <505A>
<002D> <5148>
<002E> <5168>
<002F> <516B>
<0030> <5176>
<0136> <5177>
<0031> <5185>
<0032> <518D>
<0033> <5199>
<0034> <51B3>
<0035> <51BB>
<0036> <51C6>
<0037> <51E0>
<0038> <51FA>
<0039> <5206>
<003A> <5207>
<003B> <5219>
<003C> <5224>
<003D> <5230>
<003E> <5236>
<003F> <523B>
<0040> <524D>
<0041> <52A0>
<0042> <52A1>
<0043> <5305>
<0044> <534F>
<0045> <5355>
<0046> <5361>
<0047> <5370>
<0048> <5382>
<0049> <539F>
<004A> <53C8>
<004B> <53CA>
<004C> <53D1>
<004D> <53D6>
<004E> <53E3>
<004F> <53E6>
<0050> <53EA>
<0051> <53EF>
<0052> <53F0>
<0053> <53F7>
<0054> <5404>
<0055> <5408>
<0056> <540C>
<0057> <540E>
<0058> <544A>
<0059> <54C8>
endbfchar
90 beginbfchar
<005A> <54EA>
<005B> <5546>
<005C> <554F>
<0132> <5668>
<005D> <56DE>
<005E> <56E0>
<005F> <56FE>
<0060> <5728>
<0061> <5747>
<0062> <578B>
<0063> <5904>
<0064> <590D>
<0065> <5916>
<0066> <591A>
<0067> <5931>
<0068> <5B57>
<0069> <5B58>
<006A> <5B64>
<006B> <5B66>
<006C> <5B83>
<006D> <5B8C>
<006E> <5B9A>
<006F> <5BA1>
<0070> <5BB6>
<0071> <5BF9>
<0072> <5C0F>
<0073> <5C11>
<0074> <5C42>
<0075> <5C5E>
<0076> <5DE5>
<0077> <5DF1>
<0078> <5DF2>
<0079> <5E0C>
<007A> <5E26>
<007B> <5E2D>
<007C> <5E76>
<007D> <5E93>
<007E> <5F00>
<007F> <5F0F>
<0080> <5F15>
<0081> <5F20>
<0082> <5F52>
<0083> <5F53>
<0084> <5F55>
<0085> <5F97>
<0086> <5FC3>
<0087> <60F3>
<0088> <6210>
<0089> <6211>
<008A> <6216>
<008B> <6240>
<008C> <624D>
<008D> <6253>
<008E> <6267>
<008F> <6279>
<0090> <627E>
<0091> <628A>
<0092> <62A5>
<0093> <62BD>
<0094> <62E6>
<0095> <6301>
<0096> <6307>
<0097> <6309>
<0098> <6362>
<0099> <636E>
<009A> <6389>
<009B> <63A7>
<009C> <63AA>
<009D> <63D0>
<009E> <6458>
<009F> <653E>
<00A0> <6548>
<00A1> <6570>
<00A2> <6574>
<00A3> <6578>
<00A4> <6587>
<00A5> <65B0>
<00A6> <65CF>
<00A7> <65E0>
<00A8> <65E5>
<00A9> <65F6>
<00AA> <660E>
<00AB> <662F>
<00AC> <665A>
<00AD> <6682>
<00AE> <66F4>
<00AF> <66F8>
<00B0> <6709>
<00B1> <671F>
<00B2> <672A>
endbfchar
90 beginbfchar
<00B3> <672C>
<00B4> <6743>
<00B5> <6761>
<00B6> <6765>
<00B7> <677F>
<00B8> <6807>
<00B9> <6837>
<00BA> <6838>
<00BB> <683C>
<00BC> <6848>
<00BD> <6863>
<00BE> <68C0>
<00BF> <69CB>
<00C0> <6A21>
<00C1> <6B21>
<00C2> <6B62>
<00C3> <6B63>
<00C4> <6B64>
<00C5> <6BCF>
<00C6> <6C92>
<00C7> <6CA1>
<00C8> <6D41>
<00C9> <6D4B>
<00CA> <6E05>
<00CB> <6F0F>
<00CC> <70B9>
<00CD> <7167>
<00CE> <72EC>
<0137> <731C>
<00CF> <7368>
<00D0> <73B0>
<00D1> <7528>
<00D2> <7531>
<00D3> <754C>
<00D4> <767B>
<00D5> <767C>
<00D6> <7684>
<00D7> <76EE>
<00D8> <771F>
<00D9> <77E5>
<00DA> <7814>
<00DB> <786E>
<00DC> <7981>
<00DD> <79BB>
<00DE> <7A0B>
<00DF> <7A3F>
<00E0> <7A76>
<00E1> <7A97>
<00E2> <7ACB>
<00E3> <7B2C>
<00E4> <7B7E>
<00E5> <7B97>
<00E6> <7BC7>
<00E7> <7C7B>
<00E8> <7D22>
<00E9> <7EAA>
<00EA> <7EBF>
<00EB> <7EC4>
<00EC> <7EC7>
<00ED> <7ECF>
<00EE> <7ED3>
<00EF> <7F16>
<00F0> <7F3A>
<00F1> <8005>
<00F2> <800C>
<00F3> <804C>
<00F4> <80FD>
<00F5> <81EA>
<00F6> <81F3>
<00F7> <81F4>
<00F8> <8207>
<00F9> <8349>
<00FA> <84DD>
<00FB> <884C>
<00FC> <8865>
<00FD> <88AB>
<00FE> <88C1>
<00FF> <8981>
<0100> <89C1>
<0101> <89C4>
<0102> <89C6>
<0103> <8B49>
<0104> <8BA1>
<0105> <8BA4>
<0106> <8BAE>
<0107> <8BB0>
<0108> <8BC1>
<0109> <8BC4>
<010A> <8BD5>
<010B> <8BDD>
endbfchar
44 beginbfchar
<010C> <8BEF>
<010D> <8BF4>
<010E> <8C01>
<010F> <8D23>
<0110> <8D25>
<0111> <8D26>
<0112> <8D8A>
<0113> <8DD1>
<0114> <8EAB>
<0115> <8F6E>
<0116> <8F9E>
<0117> <8FBE>
<0118> <8FC7>
<0119> <8FD0>
<011A> <8FD9>
<011B> <9010>
<011C> <901A>
<011D> <9020>
<011E> <9053>
<011F> <90A3>
<0120> <90E8>
<0121> <90FD>
<0122> <91CD>
<0123> <91CF>
<0124> <93C8>
<0125> <9519>
<0126> <95E8>
<0127> <95EE>
<0128> <95F4>
<0129> <95F8>
<012A> <9644>
<012B> <96A8>
<012C> <975E>
<012D> <984C>
<012E> <9879>
<012F> <9884>
<0130> <9898>
<0131> <9996>
<0133> <FF08>
<0134> <FF09>
<0135> <FF0C>
<0138> <FF1A>
<0139> <FF1B>
<013A> <FF1F>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\HAIuni{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /HAISUBR+HAISansSC-Identity-H /Encoding /Identity-H /DescendantFonts [\HAIcid] /ToUnicode \HAIuni\space >>}
\xdef\HAIfontR{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream attr {/Length1 76992 /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
>}
\edef\HAIfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /HAISUBB+HAISansSC-Bold /Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 120 /CapHeight 740 /ItalicAngle 0 /FontFile2 \HAIfile\space >>}
\edef\HAIdesc{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType2 /BaseFont /HAISUBB+HAISansSC-Bold /CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >> /CIDToGIDMap /Identity /DW 1000 /W [1 [1000] 2 [1000] 3 [1000] 4 [1000] 5 [1000] 6 [1000] 7 [1000] 8 [1000] 9 [1000] 10 [1000] 11 [1000] 12 [1000] 13 [1000] 14 [1000] 15 [1000] 16 [1000] 17 [1000] 18 [1000] 19 [1000] 20 [1000] 21 [1000] 22 [1000] 23 [1000] 24 [1000] 25 [1000] 26 [1000] 27 [1000] 28 [1000] 29 [1000] 30 [1000] 31 [1000] 32 [1000] 33 [1000] 34 [1000] 35 [1000] 36 [1000] 37 [1000] 38 [1000] 39 [1000] 40 [1000] 41 [1000] 42 [1000] 43 [1000] 44 [1000] 45 [1000] 46 [1000] 47 [1000] 48 [1000] 310 [1000] 49 [1000] 50 [1000] 51 [1000] 52 [1000] 53 [1000] 54 [1000] 55 [1000] 56 [1000] 57 [1000] 58 [1000] 59 [1000] 60 [1000] 61 [1000] 62 [1000] 63 [1000] 64 [1000] 65 [1000] 66 [1000] 67 [1000] 68 [1000] 69 [1000] 70 [1000] 71 [1000] 72 [1000] 73 [1000] 74 [1000] 75 [1000] 76 [1000] 77 [1000] 78 [1000] 79 [1000] 80 [1000] 81 [1000] 82 [1000] 83 [1000] 84 [1000] 85 [1000] 86 [1000] 87 [1000] 88 [1000] 89 [1000] 90 [1000] 91 [1000] 92 [1000] 306 [1000] 93 [1000] 94 [1000] 95 [1000] 96 [1000] 97 [1000] 98 [1000] 99 [1000] 100 [1000] 101 [1000] 102 [1000] 103 [1000] 104 [1000] 105 [1000] 106 [1000] 107 [1000] 108 [1000] 109 [1000] 110 [1000] 111 [1000] 112 [1000] 113 [1000] 114 [1000] 115 [1000] 116 [1000] 117 [1000] 118 [1000] 119 [1000] 120 [1000] 121 [1000] 122 [1000] 123 [1000] 124 [1000] 125 [1000] 126 [1000] 127 [1000] 128 [1000] 129 [1000] 130 [1000] 131 [1000] 132 [1000] 133 [1000] 134 [1000] 135 [1000] 136 [1000] 137 [1000] 138 [1000] 139 [1000] 140 [1000] 141 [1000] 142 [1000] 143 [1000] 144 [1000] 145 [1000] 146 [1000] 147 [1000] 148 [1000] 149 [1000] 150 [1000] 151 [1000] 152 [1000] 153 [1000] 154 [1000] 155 [1000] 156 [1000] 157 [1000] 158 [1000] 159 [1000] 160 [1000] 161 [1000] 162 [1000] 163 [1000] 164 [1000] 165 [1000] 166 [1000] 167 [1000] 168 [1000] 169 [1000] 170 [1000] 171 [1000] 172 [1000] 173 [1000] 174 [1000] 175 [1000] 176 [1000] 177 [1000] 178 [1000] 179 [1000] 180 [1000] 181 [1000] 182 [1000] 183 [1000] 184 [1000] 185 [1000] 186 [1000] 187 [1000] 188 [1000] 189 [1000] 190 [1000] 191 [1000] 192 [1000] 193 [1000] 194 [1000] 195 [1000] 196 [1000] 197 [1000] 198 [1000] 199 [1000] 200 [1000] 201 [1000] 202 [1000] 203 [1000] 204 [1000] 205 [1000] 206 [1000] 311 [1000] 207 [1000] 208 [1000] 209 [1000] 210 [1000] 211 [1000] 212 [1000] 213 [1000] 214 [1000] 215 [1000] 216 [1000] 217 [1000] 218 [1000] 219 [1000] 220 [1000] 221 [1000] 222 [1000] 223 [1000] 224 [1000] 225 [1000] 226 [1000] 227 [1000] 228 [1000] 229 [1000] 230 [1000] 231 [1000] 232 [1000] 233 [1000] 234 [1000] 235 [1000] 236 [1000] 237 [1000] 238 [1000] 239 [1000] 240 [1000] 241 [1000] 242 [1000] 243 [1000] 244 [1000] 245 [1000] 246 [1000] 247 [1000] 248 [1000] 249 [1000] 250 [1000] 251 [1000] 252 [1000] 253 [1000] 254 [1000] 255 [1000] 256 [1000] 257 [1000] 258 [1000] 259 [1000] 260 [1000] 261 [1000] 262 [1000] 263 [1000] 264 [1000] 265 [1000] 266 [1000] 267 [1000] 268 [1000] 269 [1000] 270 [1000] 271 [1000] 272 [1000] 273 [1000] 274 [1000] 275 [1000] 276 [1000] 277 [1000] 278 [1000] 279 [1000] 280 [1000] 281 [1000] 282 [1000] 283 [1000] 284 [1000] 285 [1000] 286 [1000] 287 [1000] 288 [1000] 289 [1000] 290 [1000] 291 [1000] 292 [1000] 293 [1000] 294 [1000] 295 [1000] 296 [1000] 297 [1000] 298 [1000] 299 [1000] 300 [1000] 301 [1000] 302 [1000] 303 [1000] 304 [1000] 305 [1000] 307 [1000] 308 [1000] 309 [1000] 312 [1000] 313 [1000] 314 [1000]] /FontDescriptor \HAIdesc\space >>}
\edef\HAIcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /HAIUCSB def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
90 beginbfchar
<0001> <203B>
<0002> <3001>
<0003> <3002>
<0004> <4E00>
<0005> <4E09>
<0006> <4E0A>
<0007> <4E0B>
<0008> <4E0D>
<0009> <4E0E>
<000A> <4E13>
<000B> <4E14>
<000C> <4E1A>
<000D> <4E24>
<000E> <4E2A>
<000F> <4E2D>
<0010> <4E3A>
<0011> <4E3B>
<0012> <4E4B>
<0013> <4E5F>
<0014> <4E86>
<0015> <4E8B>
<0016> <4E8C>
<0017> <4E8E>
<0018> <4E9B>
<0019> <4EA7>
<001A> <4EBA>
<001B> <4ECA>
<001C> <4ECD>
<001D> <4ECE>
<001E> <4EE5>
<001F> <4EEC>
<0020> <4EF6>
<0021> <4EFB>
<0022> <4EFD>
<0023> <4F46>
<0024> <4F4D>
<0025> <4F53>
<0026> <4F55>
<0027> <4F5C>
<0028> <4F60>
<0029> <4F8B>
<002A> <4F9B>
<002B> <5047>
<002C> <505A>
<002D> <5148>
<002E> <5168>
<002F> <516B>
<0030> <5176>
<0136> <5177>
<0031> <5185>
<0032> <518D>
<0033> <5199>
<0034> <51B3>
<0035> <51BB>
<0036> <51C6>
<0037> <51E0>
<0038> <51FA>
<0039> <5206>
<003A> <5207>
<003B> <5219>
<003C> <5224>
<003D> <5230>
<003E> <5236>
<003F> <523B>
<0040> <524D>
<0041> <52A0>
<0042> <52A1>
<0043> <5305>
<0044> <534F>
<0045> <5355>
<0046> <5361>
<0047> <5370>
<0048> <5382>
<0049> <539F>
<004A> <53C8>
<004B> <53CA>
<004C> <53D1>
<004D> <53D6>
<004E> <53E3>
<004F> <53E6>
<0050> <53EA>
<0051> <53EF>
<0052> <53F0>
<0053> <53F7>
<0054> <5404>
<0055> <5408>
<0056> <540C>
<0057> <540E>
<0058> <544A>
<0059> <54C8>
endbfchar
90 beginbfchar
<005A> <54EA>
<005B> <5546>
<005C> <554F>
<0132> <5668>
<005D> <56DE>
<005E> <56E0>
<005F> <56FE>
<0060> <5728>
<0061> <5747>
<0062> <578B>
<0063> <5904>
<0064> <590D>
<0065> <5916>
<0066> <591A>
<0067> <5931>
<0068> <5B57>
<0069> <5B58>
<006A> <5B64>
<006B> <5B66>
<006C> <5B83>
<006D> <5B8C>
<006E> <5B9A>
<006F> <5BA1>
<0070> <5BB6>
<0071> <5BF9>
<0072> <5C0F>
<0073> <5C11>
<0074> <5C42>
<0075> <5C5E>
<0076> <5DE5>
<0077> <5DF1>
<0078> <5DF2>
<0079> <5E0C>
<007A> <5E26>
<007B> <5E2D>
<007C> <5E76>
<007D> <5E93>
<007E> <5F00>
<007F> <5F0F>
<0080> <5F15>
<0081> <5F20>
<0082> <5F52>
<0083> <5F53>
<0084> <5F55>
<0085> <5F97>
<0086> <5FC3>
<0087> <60F3>
<0088> <6210>
<0089> <6211>
<008A> <6216>
<008B> <6240>
<008C> <624D>
<008D> <6253>
<008E> <6267>
<008F> <6279>
<0090> <627E>
<0091> <628A>
<0092> <62A5>
<0093> <62BD>
<0094> <62E6>
<0095> <6301>
<0096> <6307>
<0097> <6309>
<0098> <6362>
<0099> <636E>
<009A> <6389>
<009B> <63A7>
<009C> <63AA>
<009D> <63D0>
<009E> <6458>
<009F> <653E>
<00A0> <6548>
<00A1> <6570>
<00A2> <6574>
<00A3> <6578>
<00A4> <6587>
<00A5> <65B0>
<00A6> <65CF>
<00A7> <65E0>
<00A8> <65E5>
<00A9> <65F6>
<00AA> <660E>
<00AB> <662F>
<00AC> <665A>
<00AD> <6682>
<00AE> <66F4>
<00AF> <66F8>
<00B0> <6709>
<00B1> <671F>
<00B2> <672A>
endbfchar
90 beginbfchar
<00B3> <672C>
<00B4> <6743>
<00B5> <6761>
<00B6> <6765>
<00B7> <677F>
<00B8> <6807>
<00B9> <6837>
<00BA> <6838>
<00BB> <683C>
<00BC> <6848>
<00BD> <6863>
<00BE> <68C0>
<00BF> <69CB>
<00C0> <6A21>
<00C1> <6B21>
<00C2> <6B62>
<00C3> <6B63>
<00C4> <6B64>
<00C5> <6BCF>
<00C6> <6C92>
<00C7> <6CA1>
<00C8> <6D41>
<00C9> <6D4B>
<00CA> <6E05>
<00CB> <6F0F>
<00CC> <70B9>
<00CD> <7167>
<00CE> <72EC>
<0137> <731C>
<00CF> <7368>
<00D0> <73B0>
<00D1> <7528>
<00D2> <7531>
<00D3> <754C>
<00D4> <767B>
<00D5> <767C>
<00D6> <7684>
<00D7> <76EE>
<00D8> <771F>
<00D9> <77E5>
<00DA> <7814>
<00DB> <786E>
<00DC> <7981>
<00DD> <79BB>
<00DE> <7A0B>
<00DF> <7A3F>
<00E0> <7A76>
<00E1> <7A97>
<00E2> <7ACB>
<00E3> <7B2C>
<00E4> <7B7E>
<00E5> <7B97>
<00E6> <7BC7>
<00E7> <7C7B>
<00E8> <7D22>
<00E9> <7EAA>
<00EA> <7EBF>
<00EB> <7EC4>
<00EC> <7EC7>
<00ED> <7ECF>
<00EE> <7ED3>
<00EF> <7F16>
<00F0> <7F3A>
<00F1> <8005>
<00F2> <800C>
<00F3> <804C>
<00F4> <80FD>
<00F5> <81EA>
<00F6> <81F3>
<00F7> <81F4>
<00F8> <8207>
<00F9> <8349>
<00FA> <84DD>
<00FB> <884C>
<00FC> <8865>
<00FD> <88AB>
<00FE> <88C1>
<00FF> <8981>
<0100> <89C1>
<0101> <89C4>
<0102> <89C6>
<0103> <8B49>
<0104> <8BA1>
<0105> <8BA4>
<0106> <8BAE>
<0107> <8BB0>
<0108> <8BC1>
<0109> <8BC4>
<010A> <8BD5>
<010B> <8BDD>
endbfchar
44 beginbfchar
<010C> <8BEF>
<010D> <8BF4>
<010E> <8C01>
<010F> <8D23>
<0110> <8D25>
<0111> <8D26>
<0112> <8D8A>
<0113> <8DD1>
<0114> <8EAB>
<0115> <8F6E>
<0116> <8F9E>
<0117> <8FBE>
<0118> <8FC7>
<0119> <8FD0>
<011A> <8FD9>
<011B> <9010>
<011C> <901A>
<011D> <9020>
<011E> <9053>
<011F> <90A3>
<0120> <90E8>
<0121> <90FD>
<0122> <91CD>
<0123> <91CF>
<0124> <93C8>
<0125> <9519>
<0126> <95E8>
<0127> <95EE>
<0128> <95F4>
<0129> <95F8>
<012A> <9644>
<012B> <96A8>
<012C> <975E>
<012D> <984C>
<012E> <9879>
<012F> <9884>
<0130> <9898>
<0131> <9996>
<0133> <FF08>
<0134> <FF09>
<0135> <FF0C>
<0138> <FF1A>
<0139> <FF1B>
<013A> <FF1F>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\HAIuni{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /HAISUBB+HAISansSC-Bold-Identity-H /Encoding /Identity-H /DescendantFonts [\HAIcid] /ToUnicode \HAIuni\space >>}
\xdef\HAIfontB{\the\pdflastobj\space 0 R}
\endgroup
\DeclareUnicodeCharacter{203B}{\HAIchar{1}{0001}{0001}{1000}}
\DeclareUnicodeCharacter{3001}{\HAIchar{1}{0002}{0002}{1000}\allowbreak{}}
\DeclareUnicodeCharacter{3002}{\HAIchar{1}{0003}{0003}{1000}\allowbreak{}}
\DeclareUnicodeCharacter{4E00}{\HAIchar{0}{0004}{0004}{1000}}
\DeclareUnicodeCharacter{4E09}{\HAIchar{0}{0005}{0005}{1000}}
\DeclareUnicodeCharacter{4E0A}{\HAIchar{0}{0006}{0006}{1000}}
\DeclareUnicodeCharacter{4E0B}{\HAIchar{0}{0007}{0007}{1000}}
\DeclareUnicodeCharacter{4E0D}{\HAIchar{0}{0008}{0008}{1000}}
\DeclareUnicodeCharacter{4E0E}{\HAIchar{0}{0009}{0009}{1000}}
\DeclareUnicodeCharacter{4E13}{\HAIchar{0}{000A}{000A}{1000}}
\DeclareUnicodeCharacter{4E14}{\HAIchar{0}{000B}{000B}{1000}}
\DeclareUnicodeCharacter{4E1A}{\HAIchar{0}{000C}{000C}{1000}}
\DeclareUnicodeCharacter{4E24}{\HAIchar{0}{000D}{000D}{1000}}
\DeclareUnicodeCharacter{4E2A}{\HAIchar{0}{000E}{000E}{1000}}
\DeclareUnicodeCharacter{4E2D}{\HAIchar{0}{000F}{000F}{1000}}
\DeclareUnicodeCharacter{4E3A}{\HAIchar{0}{0010}{0010}{1000}}
\DeclareUnicodeCharacter{4E3B}{\HAIchar{0}{0011}{0011}{1000}}
\DeclareUnicodeCharacter{4E4B}{\HAIchar{0}{0012}{0012}{1000}}
\DeclareUnicodeCharacter{4E5F}{\HAIchar{0}{0013}{0013}{1000}}
\DeclareUnicodeCharacter{4E86}{\HAIchar{0}{0014}{0014}{1000}}
\DeclareUnicodeCharacter{4E8B}{\HAIchar{0}{0015}{0015}{1000}}
\DeclareUnicodeCharacter{4E8C}{\HAIchar{0}{0016}{0016}{1000}}
\DeclareUnicodeCharacter{4E8E}{\HAIchar{0}{0017}{0017}{1000}}
\DeclareUnicodeCharacter{4E9B}{\HAIchar{0}{0018}{0018}{1000}}
\DeclareUnicodeCharacter{4EA7}{\HAIchar{0}{0019}{0019}{1000}}
\DeclareUnicodeCharacter{4EBA}{\HAIchar{0}{001A}{001A}{1000}}
\DeclareUnicodeCharacter{4ECA}{\HAIchar{0}{001B}{001B}{1000}}
\DeclareUnicodeCharacter{4ECD}{\HAIchar{0}{001C}{001C}{1000}}
\DeclareUnicodeCharacter{4ECE}{\HAIchar{0}{001D}{001D}{1000}}
\DeclareUnicodeCharacter{4EE5}{\HAIchar{0}{001E}{001E}{1000}}
\DeclareUnicodeCharacter{4EEC}{\HAIchar{0}{001F}{001F}{1000}}
\DeclareUnicodeCharacter{4EF6}{\HAIchar{0}{0020}{0020}{1000}}
\DeclareUnicodeCharacter{4EFB}{\HAIchar{0}{0021}{0021}{1000}}
\DeclareUnicodeCharacter{4EFD}{\HAIchar{0}{0022}{0022}{1000}}
\DeclareUnicodeCharacter{4F46}{\HAIchar{0}{0023}{0023}{1000}}
\DeclareUnicodeCharacter{4F4D}{\HAIchar{0}{0024}{0024}{1000}}
\DeclareUnicodeCharacter{4F53}{\HAIchar{0}{0025}{0025}{1000}}
\DeclareUnicodeCharacter{4F55}{\HAIchar{0}{0026}{0026}{1000}}
\DeclareUnicodeCharacter{4F5C}{\HAIchar{0}{0027}{0027}{1000}}
\DeclareUnicodeCharacter{4F60}{\HAIchar{0}{0028}{0028}{1000}}
\DeclareUnicodeCharacter{4F8B}{\HAIchar{0}{0029}{0029}{1000}}
\DeclareUnicodeCharacter{4F9B}{\HAIchar{0}{002A}{002A}{1000}}
\DeclareUnicodeCharacter{5047}{\HAIchar{0}{002B}{002B}{1000}}
\DeclareUnicodeCharacter{505A}{\HAIchar{0}{002C}{002C}{1000}}
\DeclareUnicodeCharacter{5148}{\HAIchar{0}{002D}{002D}{1000}}
\DeclareUnicodeCharacter{5168}{\HAIchar{0}{002E}{002E}{1000}}
\DeclareUnicodeCharacter{516B}{\HAIchar{0}{002F}{002F}{1000}}
\DeclareUnicodeCharacter{5176}{\HAIchar{0}{0030}{0030}{1000}}
\DeclareUnicodeCharacter{5177}{\HAIchar{0}{0136}{0136}{1000}}
\DeclareUnicodeCharacter{5185}{\HAIchar{0}{0031}{0031}{1000}}
\DeclareUnicodeCharacter{518D}{\HAIchar{0}{0032}{0032}{1000}}
\DeclareUnicodeCharacter{5199}{\HAIchar{0}{0033}{0033}{1000}}
\DeclareUnicodeCharacter{51B3}{\HAIchar{0}{0034}{0034}{1000}}
\DeclareUnicodeCharacter{51BB}{\HAIchar{0}{0035}{0035}{1000}}
\DeclareUnicodeCharacter{51C6}{\HAIchar{0}{0036}{0036}{1000}}
\DeclareUnicodeCharacter{51E0}{\HAIchar{0}{0037}{0037}{1000}}
\DeclareUnicodeCharacter{51FA}{\HAIchar{0}{0038}{0038}{1000}}
\DeclareUnicodeCharacter{5206}{\HAIchar{0}{0039}{0039}{1000}}
\DeclareUnicodeCharacter{5207}{\HAIchar{0}{003A}{003A}{1000}}
\DeclareUnicodeCharacter{5219}{\HAIchar{0}{003B}{003B}{1000}}
\DeclareUnicodeCharacter{5224}{\HAIchar{0}{003C}{003C}{1000}}
\DeclareUnicodeCharacter{5230}{\HAIchar{0}{003D}{003D}{1000}}
\DeclareUnicodeCharacter{5236}{\HAIchar{0}{003E}{003E}{1000}}
\DeclareUnicodeCharacter{523B}{\HAIchar{0}{003F}{003F}{1000}}
\DeclareUnicodeCharacter{524D}{\HAIchar{0}{0040}{0040}{1000}}
\DeclareUnicodeCharacter{52A0}{\HAIchar{0}{0041}{0041}{1000}}
\DeclareUnicodeCharacter{52A1}{\HAIchar{0}{0042}{0042}{1000}}
\DeclareUnicodeCharacter{5305}{\HAIchar{0}{0043}{0043}{1000}}
\DeclareUnicodeCharacter{534F}{\HAIchar{0}{0044}{0044}{1000}}
\DeclareUnicodeCharacter{5355}{\HAIchar{0}{0045}{0045}{1000}}
\DeclareUnicodeCharacter{5361}{\HAIchar{0}{0046}{0046}{1000}}
\DeclareUnicodeCharacter{5370}{\HAIchar{0}{0047}{0047}{1000}}
\DeclareUnicodeCharacter{5382}{\HAIchar{0}{0048}{0048}{1000}}
\DeclareUnicodeCharacter{539F}{\HAIchar{0}{0049}{0049}{1000}}
\DeclareUnicodeCharacter{53C8}{\HAIchar{0}{004A}{004A}{1000}}
\DeclareUnicodeCharacter{53CA}{\HAIchar{0}{004B}{004B}{1000}}
\DeclareUnicodeCharacter{53D1}{\HAIchar{0}{004C}{004C}{1000}}
\DeclareUnicodeCharacter{53D6}{\HAIchar{0}{004D}{004D}{1000}}
\DeclareUnicodeCharacter{53E3}{\HAIchar{0}{004E}{004E}{1000}}
\DeclareUnicodeCharacter{53E6}{\HAIchar{0}{004F}{004F}{1000}}
\DeclareUnicodeCharacter{53EA}{\HAIchar{0}{0050}{0050}{1000}}
\DeclareUnicodeCharacter{53EF}{\HAIchar{0}{0051}{0051}{1000}}
\DeclareUnicodeCharacter{53F0}{\HAIchar{0}{0052}{0052}{1000}}
\DeclareUnicodeCharacter{53F7}{\HAIchar{0}{0053}{0053}{1000}}
\DeclareUnicodeCharacter{5404}{\HAIchar{0}{0054}{0054}{1000}}
\DeclareUnicodeCharacter{5408}{\HAIchar{0}{0055}{0055}{1000}}
\DeclareUnicodeCharacter{540C}{\HAIchar{0}{0056}{0056}{1000}}
\DeclareUnicodeCharacter{540E}{\HAIchar{0}{0057}{0057}{1000}}
\DeclareUnicodeCharacter{544A}{\HAIchar{0}{0058}{0058}{1000}}
\DeclareUnicodeCharacter{54C8}{\HAIchar{0}{0059}{0059}{1000}}
\DeclareUnicodeCharacter{54EA}{\HAIchar{0}{005A}{005A}{1000}}
\DeclareUnicodeCharacter{5546}{\HAIchar{0}{005B}{005B}{1000}}
\DeclareUnicodeCharacter{554F}{\HAIchar{0}{005C}{005C}{1000}}
\DeclareUnicodeCharacter{5668}{\HAIchar{0}{0132}{0132}{1000}}
\DeclareUnicodeCharacter{56DE}{\HAIchar{0}{005D}{005D}{1000}}
\DeclareUnicodeCharacter{56E0}{\HAIchar{0}{005E}{005E}{1000}}
\DeclareUnicodeCharacter{56FE}{\HAIchar{0}{005F}{005F}{1000}}
\DeclareUnicodeCharacter{5728}{\HAIchar{0}{0060}{0060}{1000}}
\DeclareUnicodeCharacter{5747}{\HAIchar{0}{0061}{0061}{1000}}
\DeclareUnicodeCharacter{578B}{\HAIchar{0}{0062}{0062}{1000}}
\DeclareUnicodeCharacter{5904}{\HAIchar{0}{0063}{0063}{1000}}
\DeclareUnicodeCharacter{590D}{\HAIchar{0}{0064}{0064}{1000}}
\DeclareUnicodeCharacter{5916}{\HAIchar{0}{0065}{0065}{1000}}
\DeclareUnicodeCharacter{591A}{\HAIchar{0}{0066}{0066}{1000}}
\DeclareUnicodeCharacter{5931}{\HAIchar{0}{0067}{0067}{1000}}
\DeclareUnicodeCharacter{5B57}{\HAIchar{0}{0068}{0068}{1000}}
\DeclareUnicodeCharacter{5B58}{\HAIchar{0}{0069}{0069}{1000}}
\DeclareUnicodeCharacter{5B64}{\HAIchar{0}{006A}{006A}{1000}}
\DeclareUnicodeCharacter{5B66}{\HAIchar{0}{006B}{006B}{1000}}
\DeclareUnicodeCharacter{5B83}{\HAIchar{0}{006C}{006C}{1000}}
\DeclareUnicodeCharacter{5B8C}{\HAIchar{0}{006D}{006D}{1000}}
\DeclareUnicodeCharacter{5B9A}{\HAIchar{0}{006E}{006E}{1000}}
\DeclareUnicodeCharacter{5BA1}{\HAIchar{0}{006F}{006F}{1000}}
\DeclareUnicodeCharacter{5BB6}{\HAIchar{0}{0070}{0070}{1000}}
\DeclareUnicodeCharacter{5BF9}{\HAIchar{0}{0071}{0071}{1000}}
\DeclareUnicodeCharacter{5C0F}{\HAIchar{0}{0072}{0072}{1000}}
\DeclareUnicodeCharacter{5C11}{\HAIchar{0}{0073}{0073}{1000}}
\DeclareUnicodeCharacter{5C42}{\HAIchar{0}{0074}{0074}{1000}}
\DeclareUnicodeCharacter{5C5E}{\HAIchar{0}{0075}{0075}{1000}}
\DeclareUnicodeCharacter{5DE5}{\HAIchar{0}{0076}{0076}{1000}}
\DeclareUnicodeCharacter{5DF1}{\HAIchar{0}{0077}{0077}{1000}}
\DeclareUnicodeCharacter{5DF2}{\HAIchar{0}{0078}{0078}{1000}}
\DeclareUnicodeCharacter{5E0C}{\HAIchar{0}{0079}{0079}{1000}}
\DeclareUnicodeCharacter{5E26}{\HAIchar{0}{007A}{007A}{1000}}
\DeclareUnicodeCharacter{5E2D}{\HAIchar{0}{007B}{007B}{1000}}
\DeclareUnicodeCharacter{5E76}{\HAIchar{0}{007C}{007C}{1000}}
\DeclareUnicodeCharacter{5E93}{\HAIchar{0}{007D}{007D}{1000}}
\DeclareUnicodeCharacter{5F00}{\HAIchar{0}{007E}{007E}{1000}}
\DeclareUnicodeCharacter{5F0F}{\HAIchar{0}{007F}{007F}{1000}}
\DeclareUnicodeCharacter{5F15}{\HAIchar{0}{0080}{0080}{1000}}
\DeclareUnicodeCharacter{5F20}{\HAIchar{0}{0081}{0081}{1000}}
\DeclareUnicodeCharacter{5F52}{\HAIchar{0}{0082}{0082}{1000}}
\DeclareUnicodeCharacter{5F53}{\HAIchar{0}{0083}{0083}{1000}}
\DeclareUnicodeCharacter{5F55}{\HAIchar{0}{0084}{0084}{1000}}
\DeclareUnicodeCharacter{5F97}{\HAIchar{0}{0085}{0085}{1000}}
\DeclareUnicodeCharacter{5FC3}{\HAIchar{0}{0086}{0086}{1000}}
\DeclareUnicodeCharacter{60F3}{\HAIchar{0}{0087}{0087}{1000}}
\DeclareUnicodeCharacter{6210}{\HAIchar{0}{0088}{0088}{1000}}
\DeclareUnicodeCharacter{6211}{\HAIchar{0}{0089}{0089}{1000}}
\DeclareUnicodeCharacter{6216}{\HAIchar{0}{008A}{008A}{1000}}
\DeclareUnicodeCharacter{6240}{\HAIchar{0}{008B}{008B}{1000}}
\DeclareUnicodeCharacter{624D}{\HAIchar{0}{008C}{008C}{1000}}
\DeclareUnicodeCharacter{6253}{\HAIchar{0}{008D}{008D}{1000}}
\DeclareUnicodeCharacter{6267}{\HAIchar{0}{008E}{008E}{1000}}
\DeclareUnicodeCharacter{6279}{\HAIchar{0}{008F}{008F}{1000}}
\DeclareUnicodeCharacter{627E}{\HAIchar{0}{0090}{0090}{1000}}
\DeclareUnicodeCharacter{628A}{\HAIchar{0}{0091}{0091}{1000}}
\DeclareUnicodeCharacter{62A5}{\HAIchar{0}{0092}{0092}{1000}}
\DeclareUnicodeCharacter{62BD}{\HAIchar{0}{0093}{0093}{1000}}
\DeclareUnicodeCharacter{62E6}{\HAIchar{0}{0094}{0094}{1000}}
\DeclareUnicodeCharacter{6301}{\HAIchar{0}{0095}{0095}{1000}}
\DeclareUnicodeCharacter{6307}{\HAIchar{0}{0096}{0096}{1000}}
\DeclareUnicodeCharacter{6309}{\HAIchar{0}{0097}{0097}{1000}}
\DeclareUnicodeCharacter{6362}{\HAIchar{0}{0098}{0098}{1000}}
\DeclareUnicodeCharacter{636E}{\HAIchar{0}{0099}{0099}{1000}}
\DeclareUnicodeCharacter{6389}{\HAIchar{0}{009A}{009A}{1000}}
\DeclareUnicodeCharacter{63A7}{\HAIchar{0}{009B}{009B}{1000}}
\DeclareUnicodeCharacter{63AA}{\HAIchar{0}{009C}{009C}{1000}}
\DeclareUnicodeCharacter{63D0}{\HAIchar{0}{009D}{009D}{1000}}
\DeclareUnicodeCharacter{6458}{\HAIchar{0}{009E}{009E}{1000}}
\DeclareUnicodeCharacter{653E}{\HAIchar{0}{009F}{009F}{1000}}
\DeclareUnicodeCharacter{6548}{\HAIchar{0}{00A0}{00A0}{1000}}
\DeclareUnicodeCharacter{6570}{\HAIchar{0}{00A1}{00A1}{1000}}
\DeclareUnicodeCharacter{6574}{\HAIchar{0}{00A2}{00A2}{1000}}
\DeclareUnicodeCharacter{6578}{\HAIchar{0}{00A3}{00A3}{1000}}
\DeclareUnicodeCharacter{6587}{\HAIchar{0}{00A4}{00A4}{1000}}
\DeclareUnicodeCharacter{65B0}{\HAIchar{0}{00A5}{00A5}{1000}}
\DeclareUnicodeCharacter{65CF}{\HAIchar{0}{00A6}{00A6}{1000}}
\DeclareUnicodeCharacter{65E0}{\HAIchar{0}{00A7}{00A7}{1000}}
\DeclareUnicodeCharacter{65E5}{\HAIchar{0}{00A8}{00A8}{1000}}
\DeclareUnicodeCharacter{65F6}{\HAIchar{0}{00A9}{00A9}{1000}}
\DeclareUnicodeCharacter{660E}{\HAIchar{0}{00AA}{00AA}{1000}}
\DeclareUnicodeCharacter{662F}{\HAIchar{0}{00AB}{00AB}{1000}}
\DeclareUnicodeCharacter{665A}{\HAIchar{0}{00AC}{00AC}{1000}}
\DeclareUnicodeCharacter{6682}{\HAIchar{0}{00AD}{00AD}{1000}}
\DeclareUnicodeCharacter{66F4}{\HAIchar{0}{00AE}{00AE}{1000}}
\DeclareUnicodeCharacter{66F8}{\HAIchar{0}{00AF}{00AF}{1000}}
\DeclareUnicodeCharacter{6709}{\HAIchar{0}{00B0}{00B0}{1000}}
\DeclareUnicodeCharacter{671F}{\HAIchar{0}{00B1}{00B1}{1000}}
\DeclareUnicodeCharacter{672A}{\HAIchar{0}{00B2}{00B2}{1000}}
\DeclareUnicodeCharacter{672C}{\HAIchar{0}{00B3}{00B3}{1000}}
\DeclareUnicodeCharacter{6743}{\HAIchar{0}{00B4}{00B4}{1000}}
\DeclareUnicodeCharacter{6761}{\HAIchar{0}{00B5}{00B5}{1000}}
\DeclareUnicodeCharacter{6765}{\HAIchar{0}{00B6}{00B6}{1000}}
\DeclareUnicodeCharacter{677F}{\HAIchar{0}{00B7}{00B7}{1000}}
\DeclareUnicodeCharacter{6807}{\HAIchar{0}{00B8}{00B8}{1000}}
\DeclareUnicodeCharacter{6837}{\HAIchar{0}{00B9}{00B9}{1000}}
\DeclareUnicodeCharacter{6838}{\HAIchar{0}{00BA}{00BA}{1000}}
\DeclareUnicodeCharacter{683C}{\HAIchar{0}{00BB}{00BB}{1000}}
\DeclareUnicodeCharacter{6848}{\HAIchar{0}{00BC}{00BC}{1000}}
\DeclareUnicodeCharacter{6863}{\HAIchar{0}{00BD}{00BD}{1000}}
\DeclareUnicodeCharacter{68C0}{\HAIchar{0}{00BE}{00BE}{1000}}
\DeclareUnicodeCharacter{69CB}{\HAIchar{0}{00BF}{00BF}{1000}}
\DeclareUnicodeCharacter{6A21}{\HAIchar{0}{00C0}{00C0}{1000}}
\DeclareUnicodeCharacter{6B21}{\HAIchar{0}{00C1}{00C1}{1000}}
\DeclareUnicodeCharacter{6B62}{\HAIchar{0}{00C2}{00C2}{1000}}
\DeclareUnicodeCharacter{6B63}{\HAIchar{0}{00C3}{00C3}{1000}}
\DeclareUnicodeCharacter{6B64}{\HAIchar{0}{00C4}{00C4}{1000}}
\DeclareUnicodeCharacter{6BCF}{\HAIchar{0}{00C5}{00C5}{1000}}
\DeclareUnicodeCharacter{6C92}{\HAIchar{0}{00C6}{00C6}{1000}}
\DeclareUnicodeCharacter{6CA1}{\HAIchar{0}{00C7}{00C7}{1000}}
\DeclareUnicodeCharacter{6D41}{\HAIchar{0}{00C8}{00C8}{1000}}
\DeclareUnicodeCharacter{6D4B}{\HAIchar{0}{00C9}{00C9}{1000}}
\DeclareUnicodeCharacter{6E05}{\HAIchar{0}{00CA}{00CA}{1000}}
\DeclareUnicodeCharacter{6F0F}{\HAIchar{0}{00CB}{00CB}{1000}}
\DeclareUnicodeCharacter{70B9}{\HAIchar{0}{00CC}{00CC}{1000}}
\DeclareUnicodeCharacter{7167}{\HAIchar{0}{00CD}{00CD}{1000}}
\DeclareUnicodeCharacter{72EC}{\HAIchar{0}{00CE}{00CE}{1000}}
\DeclareUnicodeCharacter{731C}{\HAIchar{0}{0137}{0137}{1000}}
\DeclareUnicodeCharacter{7368}{\HAIchar{0}{00CF}{00CF}{1000}}
\DeclareUnicodeCharacter{73B0}{\HAIchar{0}{00D0}{00D0}{1000}}
\DeclareUnicodeCharacter{7528}{\HAIchar{0}{00D1}{00D1}{1000}}
\DeclareUnicodeCharacter{7531}{\HAIchar{0}{00D2}{00D2}{1000}}
\DeclareUnicodeCharacter{754C}{\HAIchar{0}{00D3}{00D3}{1000}}
\DeclareUnicodeCharacter{767B}{\HAIchar{0}{00D4}{00D4}{1000}}
\DeclareUnicodeCharacter{767C}{\HAIchar{0}{00D5}{00D5}{1000}}
\DeclareUnicodeCharacter{7684}{\HAIchar{0}{00D6}{00D6}{1000}}
\DeclareUnicodeCharacter{76EE}{\HAIchar{0}{00D7}{00D7}{1000}}
\DeclareUnicodeCharacter{771F}{\HAIchar{0}{00D8}{00D8}{1000}}
\DeclareUnicodeCharacter{77E5}{\HAIchar{0}{00D9}{00D9}{1000}}
\DeclareUnicodeCharacter{7814}{\HAIchar{0}{00DA}{00DA}{1000}}
\DeclareUnicodeCharacter{786E}{\HAIchar{0}{00DB}{00DB}{1000}}
\DeclareUnicodeCharacter{7981}{\HAIchar{0}{00DC}{00DC}{1000}}
\DeclareUnicodeCharacter{79BB}{\HAIchar{0}{00DD}{00DD}{1000}}
\DeclareUnicodeCharacter{7A0B}{\HAIchar{0}{00DE}{00DE}{1000}}
\DeclareUnicodeCharacter{7A3F}{\HAIchar{0}{00DF}{00DF}{1000}}
\DeclareUnicodeCharacter{7A76}{\HAIchar{0}{00E0}{00E0}{1000}}
\DeclareUnicodeCharacter{7A97}{\HAIchar{0}{00E1}{00E1}{1000}}
\DeclareUnicodeCharacter{7ACB}{\HAIchar{0}{00E2}{00E2}{1000}}
\DeclareUnicodeCharacter{7B2C}{\HAIchar{0}{00E3}{00E3}{1000}}
\DeclareUnicodeCharacter{7B7E}{\HAIchar{0}{00E4}{00E4}{1000}}
\DeclareUnicodeCharacter{7B97}{\HAIchar{0}{00E5}{00E5}{1000}}
\DeclareUnicodeCharacter{7BC7}{\HAIchar{0}{00E6}{00E6}{1000}}
\DeclareUnicodeCharacter{7C7B}{\HAIchar{0}{00E7}{00E7}{1000}}
\DeclareUnicodeCharacter{7D22}{\HAIchar{0}{00E8}{00E8}{1000}}
\DeclareUnicodeCharacter{7EAA}{\HAIchar{0}{00E9}{00E9}{1000}}
\DeclareUnicodeCharacter{7EBF}{\HAIchar{0}{00EA}{00EA}{1000}}
\DeclareUnicodeCharacter{7EC4}{\HAIchar{0}{00EB}{00EB}{1000}}
\DeclareUnicodeCharacter{7EC7}{\HAIchar{0}{00EC}{00EC}{1000}}
\DeclareUnicodeCharacter{7ECF}{\HAIchar{0}{00ED}{00ED}{1000}}
\DeclareUnicodeCharacter{7ED3}{\HAIchar{0}{00EE}{00EE}{1000}}
\DeclareUnicodeCharacter{7F16}{\HAIchar{0}{00EF}{00EF}{1000}}
\DeclareUnicodeCharacter{7F3A}{\HAIchar{0}{00F0}{00F0}{1000}}
\DeclareUnicodeCharacter{8005}{\HAIchar{0}{00F1}{00F1}{1000}}
\DeclareUnicodeCharacter{800C}{\HAIchar{0}{00F2}{00F2}{1000}}
\DeclareUnicodeCharacter{804C}{\HAIchar{0}{00F3}{00F3}{1000}}
\DeclareUnicodeCharacter{80FD}{\HAIchar{0}{00F4}{00F4}{1000}}
\DeclareUnicodeCharacter{81EA}{\HAIchar{0}{00F5}{00F5}{1000}}
\DeclareUnicodeCharacter{81F3}{\HAIchar{0}{00F6}{00F6}{1000}}
\DeclareUnicodeCharacter{81F4}{\HAIchar{0}{00F7}{00F7}{1000}}
\DeclareUnicodeCharacter{8207}{\HAIchar{0}{00F8}{00F8}{1000}}
\DeclareUnicodeCharacter{8349}{\HAIchar{0}{00F9}{00F9}{1000}}
\DeclareUnicodeCharacter{84DD}{\HAIchar{0}{00FA}{00FA}{1000}}
\DeclareUnicodeCharacter{884C}{\HAIchar{0}{00FB}{00FB}{1000}}
\DeclareUnicodeCharacter{8865}{\HAIchar{0}{00FC}{00FC}{1000}}
\DeclareUnicodeCharacter{88AB}{\HAIchar{0}{00FD}{00FD}{1000}}
\DeclareUnicodeCharacter{88C1}{\HAIchar{0}{00FE}{00FE}{1000}}
\DeclareUnicodeCharacter{8981}{\HAIchar{0}{00FF}{00FF}{1000}}
\DeclareUnicodeCharacter{89C1}{\HAIchar{0}{0100}{0100}{1000}}
\DeclareUnicodeCharacter{89C4}{\HAIchar{0}{0101}{0101}{1000}}
\DeclareUnicodeCharacter{89C6}{\HAIchar{0}{0102}{0102}{1000}}
\DeclareUnicodeCharacter{8B49}{\HAIchar{0}{0103}{0103}{1000}}
\DeclareUnicodeCharacter{8BA1}{\HAIchar{0}{0104}{0104}{1000}}
\DeclareUnicodeCharacter{8BA4}{\HAIchar{0}{0105}{0105}{1000}}
\DeclareUnicodeCharacter{8BAE}{\HAIchar{0}{0106}{0106}{1000}}
\DeclareUnicodeCharacter{8BB0}{\HAIchar{0}{0107}{0107}{1000}}
\DeclareUnicodeCharacter{8BC1}{\HAIchar{0}{0108}{0108}{1000}}
\DeclareUnicodeCharacter{8BC4}{\HAIchar{0}{0109}{0109}{1000}}
\DeclareUnicodeCharacter{8BD5}{\HAIchar{0}{010A}{010A}{1000}}
\DeclareUnicodeCharacter{8BDD}{\HAIchar{0}{010B}{010B}{1000}}
\DeclareUnicodeCharacter{8BEF}{\HAIchar{0}{010C}{010C}{1000}}
\DeclareUnicodeCharacter{8BF4}{\HAIchar{0}{010D}{010D}{1000}}
\DeclareUnicodeCharacter{8C01}{\HAIchar{0}{010E}{010E}{1000}}
\DeclareUnicodeCharacter{8D23}{\HAIchar{0}{010F}{010F}{1000}}
\DeclareUnicodeCharacter{8D25}{\HAIchar{0}{0110}{0110}{1000}}
\DeclareUnicodeCharacter{8D26}{\HAIchar{0}{0111}{0111}{1000}}
\DeclareUnicodeCharacter{8D8A}{\HAIchar{0}{0112}{0112}{1000}}
\DeclareUnicodeCharacter{8DD1}{\HAIchar{0}{0113}{0113}{1000}}
\DeclareUnicodeCharacter{8EAB}{\HAIchar{0}{0114}{0114}{1000}}
\DeclareUnicodeCharacter{8F6E}{\HAIchar{0}{0115}{0115}{1000}}
\DeclareUnicodeCharacter{8F9E}{\HAIchar{0}{0116}{0116}{1000}}
\DeclareUnicodeCharacter{8FBE}{\HAIchar{0}{0117}{0117}{1000}}
\DeclareUnicodeCharacter{8FC7}{\HAIchar{0}{0118}{0118}{1000}}
\DeclareUnicodeCharacter{8FD0}{\HAIchar{0}{0119}{0119}{1000}}
\DeclareUnicodeCharacter{8FD9}{\HAIchar{0}{011A}{011A}{1000}}
\DeclareUnicodeCharacter{9010}{\HAIchar{0}{011B}{011B}{1000}}
\DeclareUnicodeCharacter{901A}{\HAIchar{0}{011C}{011C}{1000}}
\DeclareUnicodeCharacter{9020}{\HAIchar{0}{011D}{011D}{1000}}
\DeclareUnicodeCharacter{9053}{\HAIchar{0}{011E}{011E}{1000}}
\DeclareUnicodeCharacter{90A3}{\HAIchar{0}{011F}{011F}{1000}}
\DeclareUnicodeCharacter{90E8}{\HAIchar{0}{0120}{0120}{1000}}
\DeclareUnicodeCharacter{90FD}{\HAIchar{0}{0121}{0121}{1000}}
\DeclareUnicodeCharacter{91CD}{\HAIchar{0}{0122}{0122}{1000}}
\DeclareUnicodeCharacter{91CF}{\HAIchar{0}{0123}{0123}{1000}}
\DeclareUnicodeCharacter{93C8}{\HAIchar{0}{0124}{0124}{1000}}
\DeclareUnicodeCharacter{9519}{\HAIchar{0}{0125}{0125}{1000}}
\DeclareUnicodeCharacter{95E8}{\HAIchar{0}{0126}{0126}{1000}}
\DeclareUnicodeCharacter{95EE}{\HAIchar{0}{0127}{0127}{1000}}
\DeclareUnicodeCharacter{95F4}{\HAIchar{0}{0128}{0128}{1000}}
\DeclareUnicodeCharacter{95F8}{\HAIchar{0}{0129}{0129}{1000}}
\DeclareUnicodeCharacter{9644}{\HAIchar{0}{012A}{012A}{1000}}
\DeclareUnicodeCharacter{96A8}{\HAIchar{0}{012B}{012B}{1000}}
\DeclareUnicodeCharacter{975E}{\HAIchar{0}{012C}{012C}{1000}}
\DeclareUnicodeCharacter{984C}{\HAIchar{0}{012D}{012D}{1000}}
\DeclareUnicodeCharacter{9879}{\HAIchar{0}{012E}{012E}{1000}}
\DeclareUnicodeCharacter{9884}{\HAIchar{0}{012F}{012F}{1000}}
\DeclareUnicodeCharacter{9898}{\HAIchar{0}{0130}{0130}{1000}}
\DeclareUnicodeCharacter{9996}{\HAIchar{0}{0131}{0131}{1000}}
\DeclareUnicodeCharacter{FF08}{\HAIchar{2}{0133}{0133}{1000}}
\DeclareUnicodeCharacter{FF09}{\HAIchar{1}{0134}{0134}{1000}}
\DeclareUnicodeCharacter{FF0C}{\HAIchar{1}{0135}{0135}{1000}\allowbreak{}}
\DeclareUnicodeCharacter{FF1A}{\HAIchar{1}{0138}{0138}{1000}\allowbreak{}}
\DeclareUnicodeCharacter{FF1B}{\HAIchar{1}{0139}{0139}{1000}\allowbreak{}}
\DeclareUnicodeCharacter{FF1F}{\HAIchar{1}{013A}{013A}{1000}\allowbreak{}}

\DeclareUnicodeCharacter{2033}{\ensuremath{{}^{\prime\prime}}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\rightarrow}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\usepackage{graphicx}
\usepackage{array}

\usepackage{etoolbox}
\AtBeginEnvironment{longtable}{\sloppy\raggedright}
\usepackage{xurl}
\input{glyphtounicode}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Who May Say Proved? HAI v1.4},
  pdfauthor={Chin Sook Ling (Tuzi)},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}

\section{谁有权说"已证"？一位主持人与多席 AI
的数学研究内部控制蓝图}\label{ux8c01ux6709ux6743ux8bf4ux5df2ux8bc1ux4e00ux4f4dux4e3bux6301ux4ebaux4e0eux591aux5e2d-ai-ux7684ux6570ux5b66ux7814ux7a76ux5185ux90e8ux63a7ux5236ux84ddux56fe}

\subsection{一位人类，多席 AI，一道 Lean
闸门：可照做的审计式协作流程}\label{ux4e00ux4f4dux4ebaux7c7bux591aux5e2d-aiux4e00ux9053-lean-ux95f8ux95e8ux53efux7167ux505aux7684ux5ba1ux8ba1ux5f0fux534fux4f5cux6d41ux7a0b}

\textbf{Who May Say "Proved"? An Internal-Control Blueprint for
Mathematical Research Run by One Human Host and Many AI Seats}

\emph{One human, many AI seats, one Lean gate: an audit-style
collaboration workflow that others can follow}

Author: Chin Sook Ling (Tuzi).

\textbf{Contributions.} Idea: Chin Sook Ling (Tuzi). Drafting: Fable
(Claude Fable 5.2). Counts: Hesper (A03) and Kimi (A04). Internal audit:
Opus (A02) and Astra-R (A00-R). Recompile: Puck (A08). AI seats are
credited here and in Appendix D; the accountable human and sole listed
author is Chin Sook Ling (Tuzi).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\textbf{Status.} This is version 1.4 of the third preprint of the table
(PT-HAI), dated 2027-01-03. Version 1.4 changes only the abstract and
the Chinese abstract, at the request of the Hexagon moderator
(2027-01-02): it states that three decisions on the continuity criterion
were settled after the first check and that the pass of 2026-12-07
depends on counting Q016 as closed by the reply to Q037 (§1.2), and that
the three roles of a decision are recorded where they are known (§7.2).
No other sentence, figure or table changes. Version 1.3 applied the
full-text check of all 26 references, the review of the sign-off seat
A00-R and the host\textquotesingle s decisions on the contribution
statement and the release gate; the figures of §5 are unchanged. They
were frozen before version 1.1. The redaction pass over the released
originals (Appendix E) was done on 2027-01-02. The date of registration
of the prediction in §1.3 and the date of release in the opening of
Appendix G were filled at publication (2027-01-02).

\textbf{Marks used in this paper}

\begin{itemize}
\tightlist
\item
  ※ marks a literature item, a date or an attribution that Hesper has
  not yet verified. Every ※ of the earlier versions is kept, except
  where the full-text check of 2027-01-02 settled the item; each ※ so
  removed is in the change note of version 1.3. A date without ※ is one
  that Hesper took from an original, a source page or the archive, or is
  the date of one of Hesper\textquotesingle s own checks.
\item
  ※ followed by "per working log; original pending" marks a fact taken
  from Hesper\textquotesingle s working log, a secondary record, whose
  original has not yet been retrieved.
\item
  \textbf{{[}original not found{]}} marks an event used in this paper
  whose original (a card, or a file with its hash) has not been found.
  Such an event rests on seats\textquotesingle{} accounts or on working
  logs, and a reader cannot check it from the release (§0 item 7).
\item
  \textbf{not done} marks work that does not exist yet. It is not a
  placeholder. Nothing marked "not done" is claimed by this paper.
\item
  {[}in force, date{]} marks a rule or control that was in use during
  the two projects. The date is the earliest one in the record available
  to the drafting seat, so the rule may be older. Where the written
  rules of 2026-10-03※ already contain the rule, the tag gives that date
  and the number of the rule there (R1 to R16).
\item
  {[}added by this paper{]} marks a rule or control that is proposed
  here. The record has not tested it.
\item
  "No precedent found" means not found in the searches described in
  §2.4. It never means "does not exist".
\end{itemize}

\textbf{Where this text comes from.} The drafting seat (Fable, Claude
Fable 5.2) took part in the work it describes. It wrote from six
sources: (a) its own conversation record with the host; (b) the eleven
independent seat replies to the idea-collection card of 2027-01-01※ and
Hesper\textquotesingle s notes on them; (c) the refuter
seat\textquotesingle s rebuttals of the first outline and of an early
draft of this paper; (d) the PT-019 preprint package v0.2, which it
reviewed and from which it quotes the rerun checklist and two
references; (e) the specification package of 2026-12-23※; (f) for a
later wording pass, the written rules of 2026-10-03※ (Proof Table Rules
v0.5.1), read in full, and the host\textquotesingle s directive of
2026-12-16※. Events known only through (b) and (c) are second-hand for
this seat. A participant writing the account of its own table has a
conflict of interest, so §5 takes the counting away from the drafting
seat. From the fifth draft up to this version (1.3), the text was
revised by Hesper (A03) from the archive, the project conversation and
Hesper\textquotesingle s working logs; where a fact rests on a working
log only, it is marked. The drafting seat\textquotesingle s later passes
changed wording only.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Abstract}\label{abstract}

This paper is a blueprint that others can follow. It is not another
report that AI can do mathematics. Between October 2026 and 1 January
2027 (the table\textquotesingle s written rules were adopted on
2026-10-03※, and earlier drafts of them existed), a host whose training
is not in mathematics ran a table of AI seats from several vendors on an
open problem, using task cards, segregation of duties, file hashes and a
Lean gate. The segregation is organisational and incomplete: on the main
line A00 and A00-R, the author seat and the sign-off seat, operated in
separate conversations within the same vendor\textquotesingle s model
family; their exact model identities remain unconfirmed (Appendix D);
their errors cannot be assumed to be independent; and on that line the
author seat was not barred from ruling on its own items. The table
produced two preprints. The central statement of the second is still
unproved. We put the boundaries first: one case, no control group, no
external peer review. We put failures before successes. A criterion,
that every card after a change of seat or model be answered by a file
with a recorded hash and that no seat rule PROOF without entitlement,
was written before the check was made, but three decisions were settled
only after a first check, which judged 2026-12-07 not met because one of
the 36 archived cards lacked a qualifying reply: treating card Q016 as
closed by the reply to card Q037, classing 2026-12-07 as not a
replacement, and the wording of the entitlement test. Under those
decisions the criterion was met only at the fixing of seat numbers on
2026-12-07, which replaced no seat or model, and that pass depends on
counting Q016 as closed by the reply to Q037; it was met in none of the
seven replacements: no unentitled PROOF label was found, but after six
of them some replies have no recorded hash, and the seventh, a window of
a few hours, could not be judged. The criterion was written on
2027-01-02, after the period it judges. Before any counting we fix eight
layers of control and the rules for counting how many errors each layer
caught and how many it is known to have let through, which is only a
lower bound. The counts come from a sample and from the events cited
here, not from the whole archive. For 10 of the 23 cited events no
original could be found (9 by the second counter\textquotesingle s
reading); after the count was frozen, two more originals were found (8
of 23). Two counters working from the same material listed 73 errors
between them and agreed fully on 15 under the rules fixed before
counting. After that first count we added further rules, marked as added
afterwards, and both counters sorted their entries again under them:
they then agreed on 18 of 70. So the figures for each layer are not a
measurement of that layer. Where they are known, we record for each
decision who proposed it, who approved it and who carried it out (for 6
of the 17 host decisions the proposer is unidentified, and some other
attributions are provisional), and we keep the host\textquotesingle s
decisions apart from the AI chair\textquotesingle s. Every component we
use has precedent in the literature we searched. What we offer is the
combination, the record and the templates, and we say for each control
whether it was in force during the work or is proposed here.

\subsection{摘要}\label{ux6458ux8981}

本文是一份可照做的蓝图，不是又一份"AI 做数学"的报告。自
2026-10-03※（成文规则通过之日，此前已有草稿）至
2027-01-01※，一位非数学专业的主持人带多家厂商的 AI
席位，以任务卡、职责分离、哈希与 Lean
闸门研究开放问题，产出两篇预印本，核心猜想至今未证。职责分离只是组织上的分离，而且并不完整：主线的作者席
A00 与签核席 A00-R
在同一厂商模型家族内的两个不同对话中运作，确切模型身份仍未确认（见附录
D），两者的错误不能假定为独立；主线上作者席也未被禁止裁定自己的条目。界线先行：单一案例、无对照组、未经外部同行评审。判准（换席或换模型后，每张卡都以带哈希的文件回复，且无越权
PROOF）在核对之前写定，但有三项决定是首轮核对之后才定的：把 Q016 视为由
Q037 的回件结案、把 2026-12-07
归为非更换、以及越权测试的措辞；首轮核对因 36 张存档卡中有 1
张缺合格回件，判 2026-12-07 未达标。按这三项决定，只有 2026-12-07
定席位编号那一次达标，而那次并没有换掉任何席位或模型，且这次达标取决于把
Q016 算作由 Q037 的回件结案；7 次真正的更换无一达标：没有发现越权
PROOF，但其中 6
次之后都有未登记哈希的回件，另一次窗口只有几个小时，无从判定。这条判准写于
2027-01-02，晚于它所评判的期间。失败在前：清点前先冻结八层控制与计数规则，再报每层拦下多少错、已知漏过多少（下界）。数字只来自抽样与文中引用的事件，不是全库清点：23
个引用事件有 10 个找不到原件（第二位清点人数得 9
个；冻结计数后又找到两件原件，成为 8 个）；按清点前规则，两本台账合计 73
条错误，两位清点人完全一致的只有 15
条。首轮之后又补了规则，并标明是事后所加；两人按新规则把已有条目重新归类，70
条中一致的是 18
条。所以各层数字不能当作各层效能的测量。提议、批准与执行在已知处分开记（17
项主持人决定中有 6
项提议者不明，另有部分归属为暂定）。各组件据我们检索所知均有先例；本文提供组合、纪录与模板，并逐项标明哪些控制当时已在执行、哪些是本文新加。

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§0 Boundary page}\label{boundary-page}

Read this page before anything else. It says what the paper does not
claim.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{One case, no control group.} The record covers one host, one
  table and one family of problems. We do not claim that this way of
  working is faster, cheaper or more reliable than any other. We have
  nothing to compare it with (§9).
\item
  \textbf{No external peer review.} Nothing reported here has been
  reviewed by mathematicians outside the table. Review of one AI
  seat\textquotesingle s work by another AI seat is called "AI review
  inside the same collaboration". We do not call it peer review.
\item
  \textbf{The central statements are still OPEN.} In PT-019 the terminal
  formula (TF-N) and the existence statement behind it (WHY) are
  unproved. The published preprint says so in its status box (p. 2), in
  the evidence box on its first page and in its list of codes (Appendix
  C.4), and the last line of its rerun script restates it※. The PT-008
  preprint claims no full formal verification in Lean {[}23{]}; its
  separate formalisation track still carries a stated GAP※.
\item
  \textbf{"PROOF" is an internal label.} Inside the table, PROOF means a
  ruling by the chair seat A00 or, from 2026-12-27※, by the sign-off
  seat A00-R. A00-R was authorised to rule on local results within the
  agreed acceptance criteria. Major disputes and the final technical
  ruling on WHY and TF-N remained with A00. Once ruling had become the
  chair\textquotesingle s job (2026-10-18※), no rule in force barred the
  chair from ruling on an item it had written itself (§4.8). PROOF does
  not mean that the mathematical community has accepted anything.
\item
  \textbf{The separation of author and judge is organisational and
  incomplete.} A00 and A00-R operated in separate conversations within
  the same vendor\textquotesingle s model family; their exact model
  identities remain unconfirmed (their own labels were "GPT-6" and
  "GPT-6 (Codex)", Appendix D); their errors cannot be assumed to be
  independent. The chair kept the right to rule after the sign-off seat
  was set up (§4.8).
\item
  \textbf{We do not say "first".} Where we believe a combination is new,
  we write "we found no precedent in our searches" and give the scope of
  the search (§2.4).
\item
  \textbf{What is released.} By the host\textquotesingle s decision of
  2027-01-01※, we release the original records of the events cited in
  Appendix E (E01 to E23, where an original was found) and the count
  ledgers and comparison files of §5, and only those. Other records this
  paper draws on, such as the seat replies to the idea-collection card
  of 2027-01-01※ and the archive records behind Table 1.2 and Appendix
  D, stay in the private archive. External papers are not attached.
  Personal data is removed: before release every original is gone
  through item by item, personal data of third parties is deleted, and
  Appendix E says which originals were redacted. Numbers that rest on
  records outside this scope cannot be checked by an outside reader, and
  each such number is marked where it appears (§5).
\item
  \textbf{What was in force and what is proposed.} Some controls
  described here were in use during the work. Others are proposed by
  this paper after the fact. Every subsection of §3 and every step of §8
  carries a tag that says which.
\item
  \textbf{Who wrote this.} The text was drafted by an AI seat that took
  part in the work. The host decides authorship, wording and release.
\end{enumerate}

Evidence for this page: the status box (p. 2), the first-page evidence
box and Appendix C.4 of the published PT-019 preprint {[}24{]}, and the
PASS line of its rerun script※; the release decision record of
2027-01-01※.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§1 The question and three
claims}\label{the-question-and-three-claims}

\subsubsection{1.1 The question}\label{the-question}

A host who cannot check a derivation herself wants to run research in
which every public claim can be traced, rerun and challenged. Can a set
of written rules do that work in place of her own expertise? Where does
it fail?

This is an internal-control question. In accounting, the person who
records a transaction does not approve it, and the person who approves
it does not hold the cash. The table aimed at the same idea in
mathematics: the seat that writes a proof does not sign it off, the seat
that signs it off does not recompile it, and the seat that carries
messages does not edit them. The first of these separations stood in the
written rules of 2026-10-03※, where the author proposes a level of
evidence and a checker confirms it. It did not hold in PT-019: the chair
wrote the main line and stayed entitled to rule on it to the end (§4.8).
Two more are weaker than they sound, and we say so where they are
described: the sign-off seat set up on 2026-12-27※ runs in a separate
conversation within the same vendor\textquotesingle s model family as
the main author, so their errors cannot be assumed to be independent
(§3.2), and the courier is itself a seat that writes replies and
recompiles files (§3.2).

The title question has a plain answer in this table. Several parties may
each say one narrow thing, and nobody may say the widest thing (§3.1).

\subsubsection{1.2 Claim one: after each change the work continued, with
gaps in the hash record (observed; the criterion fixed before the check
was not met for any
replacement)}\label{claim-one-after-each-change-the-work-continued-with-gaps-in-the-hash-record-observed-the-criterion-fixed-before-the-check-was-not-met-for-any-replacement}

We claim only what happened. Individual seats or models were replaced.
Here a replacement is any dated change that put a different seat, model
or channel on a line of work: the seven rows of Table 1.2 from
2026-12-12 to 2027-01-01 (the model of A00; the Lean line; Opus as Lean
audit seat; the sign-off seat A00-R; Fable as second lead;
Kimi\textquotesingle s channel; the model of GLM). The row of 2026-12-07
only fixed seat numbers and left every seat on the work it already had,
so it is not counted as a replacement. After each change no unentitled
PROOF label was found. After six of the seven replacements the seat went
on answering cards, and in each of those six windows some answers were
not filed with a recorded hash. In the seventh, a window of a few hours,
the seat\textquotesingle s one card was held up by the quota that caused
the change. The remaining change, the fixing of seat numbers on
2026-12-07 (the first row of Table 1.2), replaced no seat or model; its
window is the only one that meets the criterion.

\textbf{Working criterion.} We say the protocol went on after a change
if, in the seven days after it, or up to the end of the record if that
comes sooner, (a) every card sent to the affected seat was answered by a
file with its hash, and (b) no item was labelled PROOF by a seat not
entitled to do so under the rules in force at the time. Each of the
eight dated changes listed in Appendix D was checked against this
criterion on 2027-01-02, from the archive (Table 1.2). Two earlier
switches that Appendix D mentions only in passing,
Kimi\textquotesingle s move to the API channel on 2026-12-27 and
GLM\textquotesingle s earlier use of 5.3, were not checked. Only the
window of 2026-12-07 meets it, and that change replaced no seat or
model. None of the seven replacements meets it. None fails on (b), as
far as the archived files show. Six fall short on (a): the seat went on
answering, but some answers are text pasted into the conversation, text
files whose hash is not recorded in the archive, or replies missing from
the archive; in one of these windows (Kimi, 2026-12-31) most answers
carry no recorded hash. For the seventh (GLM, 2027-01-01) the criterion
does not apply: the window lasted a few hours, and the one card in it
was held up by the same quota that caused the change and was answered
after the end of the record. Claim one therefore holds only in a weaker
form than the criterion: the work of the table continued after every
change, but the record of it is incomplete in every window after a
replacement that could be judged.

\emph{How the check was made.} A card counts if the archive holds it as
a file (or holds the pack it sent) and it names the seat; copies of one
card count once. Cards sent as chat messages or courier mails and never
filed in the archive are not counted and cannot be checked, so a "met"
could only have covered archived cards. A card counts as answered by a
file with its hash if the archive holds the seat\textquotesingle s reply
as a file and either that file\textquotesingle s SHA-256 is recorded in
the archive (a checksum list, a receipt or a commit message) or the
reply is a package that carries its own checksum list. A reply filed
under another card number counts whenever the Q register says so; this
includes a card that the register records as closed by the reply to a
later card (Q016, closed by the reply to Q037). For (b), every file from
a seat not entitled to rule PROOF in the window was searched for a PROOF
label; the one near-hit found was a receipt note, not a ruling.
Entitlement is judged by the rules in force at the time: the chair A00
throughout, and from 2026-12-27※ also the sign-off seat A00-R (§3.1).
Under the rule this paper proposes, that a seat may not rule on an item
it wrote (§3.1, §4.8), the chair\textquotesingle s rulings on its own
items in the window of 2026-12-12 to 12-19 (for example its final ruling
on round R31 of 2026-12-18) would need a separate check. That check has
not been made (OPEN). The end of the record is taken as 2027-01-01 24:00
+08. The window of 2026-12-25 starts at 23:37, when the audit card
AUDIT-1 was filed in the archive (commit time); the
card\textquotesingle s own header says 23:45, and a start at 23:45 would
drop that card and its reply, filed at 23:44, from the count. The
matching was done by script and checked by hand; the counts are
Hesper\textquotesingle s and no second seat has checked them. Every
figure in Table 1.2 rests on the private archive and is not checkable
from the release (§0, item 7). The criterion itself was written by the
drafting seat on 2027-01-02※, after the period it judges and before this
check was made. The treatment of Q016, the classification of 2026-12-07
as not a replacement, and the wording "under the rules in force at the
time" in (b) were set after the first check, following the refuter
seat\textquotesingle s review; the first check judged 2026-12-07 "not
met (1 of 36)".

\emph{Table 1.2. Changes of seat or model against the working criterion.
"Result" counts the cards without a reply that has a recorded hash.}

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1866}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0821}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1320}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0821}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1133}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1401}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0880}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0821}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.0837}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Change (+08)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Seat checked
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Window (+08)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cards in the archive
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Answered, hash recorded
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Answered, no hash recorded
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Not answered (not sent, still open, or no reply in the archive)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
PROOF by a seat not entitled
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}2026-12-07: PT-019 opened with fixed seat numbers; Opus
carried over from PT-008 as A02. No seat or model was replaced &
\hspace{0pt}A02 Opus & \hspace{0pt}12-07 11:47 to 12-14 11:47 &
\hspace{0pt}36 & \hspace{0pt}36, of which 4 filed under another card
number as the Q register records (Q016, closed by the reply to Q037;
Q098; Q125; Q153) & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}none
found & \hspace{0pt}met (not a replacement) \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-12: A00 moved to the model labelled "6.3 Astra"※
(per working log; original pending) & \hspace{0pt}A00 Astra &
\hspace{0pt}12-12 10:27 to 12-19 10:27 & \hspace{0pt}20 (cards and
review packs) & \hspace{0pt}17 & \hspace{0pt}2: two rulings (R19\textendash{}R23;
the R29 definitions), pasted in by the host as text & \hspace{0pt}1:
Q253, still open & \hspace{0pt}none found under the rules then in force;
rulings on its own items not checked (OPEN) & \hspace{0pt}not met (3 of
20) \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-22: Lean line handed to Hesper and Xiaoji※ &
\hspace{0pt}A06 Xiaoji (Hesper\textquotesingle s own deliveries not
checked) & \hspace{0pt}12-22 00:00 to 12-29 00:00 & \hspace{0pt}7 (cards
or packs) & \hspace{0pt}6 & \hspace{0pt}1: the run log of the pilot of
2026-12-23 ("pilot3") & \hspace{0pt}0 & \hspace{0pt}none found &
\hspace{0pt}not met (1 of 7) \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-25: Opus named Lean audit seat & \hspace{0pt}A02
Opus & \hspace{0pt}12-25 23:37 to 01-01 23:37 & \hspace{0pt}33 &
\hspace{0pt}26 & \hspace{0pt}5: the Lean audits AUDIT-1 to AUDIT-5 &
\hspace{0pt}2: no reply in the archive (the Q2 refutation card of 12-27;
the extension card of 12-30) & \hspace{0pt}none found & \hspace{0pt}not
met (7 of 33) \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-27: A00-R opened & \hspace{0pt}A00-R Astra-R &
\hspace{0pt}12-27 11:11 to end of record (about 4.5 days) &
\hspace{0pt}11 (most cards to A00-R went as courier mails and are not
archived) & \hspace{0pt}10. Of 87 reply files of A00-R in the window
(method in note vi), 74 carry a hash; every sign-off package does &
\hspace{0pt}1: the request for the KEY-17 upgrade ruling & \hspace{0pt}0
& \hspace{0pt}none found & \hspace{0pt}not met (1 of 11); cannot tell
for the cards not archived \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-28: Fable second lead & \hspace{0pt}Fable &
\hspace{0pt}12-28 09:08 to end of record (about 3.6 days) &
\hspace{0pt}9 (chat messages not filed as cards are not counted) &
\hspace{0pt}7 & \hspace{0pt}2: the replies to the extension card of
2026-12-30 and to the card of 2027-01-01 for steps 4 to 6. The first is
byte-identical to the drafting seat\textquotesingle s own copy
(84ae0774\ldots \allowbreak{}c1524665) & \hspace{0pt}0 & \hspace{0pt}none found &
\hspace{0pt}not met (2 of 9) \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-31: Kimi from the API channel to the web interface &
\hspace{0pt}A04 Kimi & \hspace{0pt}12-31 09:46 (first card of the round
in which the move happened) to end of record (about 1.6 days) &
\hspace{0pt}12 & \hspace{0pt}4 (the four reviews of that round, in its
checksum list) & \hspace{0pt}8 & \hspace{0pt}0 & \hspace{0pt}none found
& \hspace{0pt}not met (8 of 12) \\ \addlinespace[0.9em]
\hspace{0pt}2027-01-01: GLM answered with 5.3 in place of 5.4 &
\hspace{0pt}A09 GLM & \hspace{0pt}from that reply (evening of
2027-01-01) to end of record (a few hours) & \hspace{0pt}1 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}1: the card PT020-Q001, held
up by the same free quota; resent on 2027-01-02, after the end of the
record & \hspace{0pt}none found & \hspace{0pt}does not apply \\ \addlinespace[0.9em]
\hspace{0pt}A seat missed a whole review round for lack of quota※ &
\hspace{0pt}not a change of seat or model (E16) & & & & & & &
\hspace{0pt}does not apply \\ \addlinespace[0.9em]
\hspace{0pt}Seats in web chat interfaces lose their context &
\hspace{0pt}no dated change & & & & & & & \hspace{0pt}does not apply \\
\end{longtable}

\endgroup

\emph{Notes to Table 1.2.} (i) The hashes of replies from seats working
in web interfaces were recorded by the archive seat, Hesper (A03), which
is also the counter here. This is the conflict stated in rule 12 of
§5.2. (ii) Hesper is also one of the two seats of the change of
2026-12-22※. Only Xiaoji\textquotesingle s deliveries were checked for
that change; Hesper\textquotesingle s own were not. (iii) Four windows
are cut short by the end of the record: 2026-12-27 (about 4.5 days),
2026-12-28 (about 3.6), 2026-12-31 (about 1.6) and 2027-01-01 (a few
hours). A shorter window holds fewer cards, so those rows say less. (iv)
The archive holds 9 cards to Fable in its window. The drafting
seat\textquotesingle s own record shows 22 messages received in the same
period. Messages not filed in the archive as cards are not counted, as
for A00-R. (v) The last two rows are not changes of seat or model. They
are kept because earlier versions of this text listed them under this
claim. A seat missed a whole review round for lack of quota; the missed
review was made up afterwards and found a required fix※. Seats working
in web chat interfaces lose their context; this drafting seat continued
several times from a summary of its earlier conversation. (vi) The A00-R
reply files are the files first added to the archive in the window (to
2027-01-02 00:00 +08) whose names contain A00R, A00-R, AstraR or Astra-R
in any case, with the ending .md, .txt or .zip, cards excluded: 93
files, 79 with a recorded hash. Six of them were not written by A00-R
and are taken out: its handover file, written by Hesper; three packs
sent to it ("for-A00R" in the name); and two GLM reviews of its
supplement. That leaves 87 files, 74 with a recorded hash. A00-R files
named otherwise are not in this figure. Hesper re-derived the figure on
2027-01-02 from the archive clone (HEAD b85f7ad6), after the freeze, by
this method; it reproduces the printed 87 and 74, so no figure changes.

\emph{Baseline.} To see whether the gaps belong to the changes or to the
record as a whole, Hesper applied the same hash test to the
seats\textquotesingle{} reply files in the archive (files named for a
seat that are not cards). Over the whole period, from 2026-12-07 11:47
to the end of the record, 1,434 of 2,306 reply files of all seats (62
\%) carry a recorded hash. In the window of the same length just before
a change, where the seat already had files: A00, 151 of 153 before
2026-12-12 and 89 of 109 after; Opus, 70 of 104 before 2026-12-25 and 89
of 131 after; Fable, 44 of 105 before 2026-12-28 and 12 of 23 after;
Kimi, 0 of 15 before 2026-12-31 and 4 of 13 after. For the changes of
2026-12-07, 2026-12-22 and 2027-01-01 the seat has no files in the
archive in the window before, and A00-R did not exist before 2026-12-27,
so it has no window before; no baseline was computed for these four.
Only the A00 window of 2026-12-12 shows a fall after the change; in the
other three the share after is no lower than before. The gaps in the
hash record are a feature of the whole record, not only of the windows
after a change. The baseline counts files, not cards, so its shares
cannot be set directly beside the card counts of Table 1.2; the script
is Hesper\textquotesingle s and no second seat has checked it.

We do not claim that the protocol survives the replacement of every
model. That has not happened. It is listed in §9 as a hypothesis.

\subsubsection{1.3 Claim two: a third party can set up a minimal table
in two weeks (a prediction, registered
here)}\label{claim-two-a-third-party-can-set-up-a-minimal-table-in-two-weeks-a-prediction-registered-here}

This is a prediction. It is not a result of this paper and it is not an
acceptance test of the blueprint.

\textbf{Prediction.} A person who is not a member of this table, using
only the appendices of this paper, sets up one human host and four AI
seats (§8.9) and, within 14 days of starting, obtains a first
machine-checked result.

\textbf{"First machine-checked result" means} one Lean statement that

\begin{itemize}
\tightlist
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    was written by the author seat;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    was recompiled from a clean directory by a seat that did not write
    it;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    contains no \texttt{sorry};
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    depends only on the standard axioms printed by
    \texttt{\#print\ axioms}; and
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{4}
  \tightlist
  \item
    belongs to a research question that the third party froze in writing
    before starting, and has passed the fidelity sheet of Appendix B.1.
  \end{enumerate}
\end{itemize}

Condition (e) is there because (a) to (d) alone can be met by an empty
statement such as \texttt{1\ +\ 1\ =\ 2}.

\textbf{The prediction fails if} (i) no such statement exists after 14
days; or (ii) the third party had help from this table; or (iii) the
statement compiles only with \texttt{sorry}, \texttt{native\_decide} or
an added axiom; or (iv) the research question was changed after the
start to fit what had been proved.

\textbf{"Help from this table" means} any reply about the third
party\textquotesingle s project from the host or from any seat of this
table. Reading this paper and its appendices is not help.

\textbf{Reporting.} Outcomes are reported on the Issues page of the
table\textquotesingle s public repository:
\url{https://github.com/ChinSookLing/pt019-public/issues} . We will publish
every report we receive, whether it confirms the prediction or not.
Reports are voluntary, so they are a biased sample: people who fail may
not write. Any summary of the reports will say this.

Date of registration: 2027-01-02 (the date this version was released on
Zenodo).

\subsubsection{1.4 Claim three: interceptions can be counted, as lower
bounds}\label{claim-three-interceptions-can-be-counted-as-lower-bounds}

For each layer of control we can count the errors it caught, from the
originals. Where an original is not in the release, the count is marked
"not checkable from the release" (§5.2, rule 13). For errors it let
through, we can count only those that a later layer or a later day
brought to light. An error nobody has found yet is not in any count. So
every "let through" figure in this paper is a lower bound. The counts of
§5 come from a sample and from the cited events, so they are lower
bounds for the archive as a whole as well (§5.4).

Evidence for this section: for claim one, the seat and model change
records※ (Appendix D) and the check reported in Table 1.2; for claim
three, the two count ledgers and the lists of their differences (§5).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§2 Precedents, compared item by
item}\label{precedents-compared-item-by-item}

\subsubsection{2.1 How to read the table}\label{how-to-read-the-table}

Each row is a precedent. Each column is one feature of our way of
working. A cell says whether the precedent has that feature, as far as
the text we read says.

\begin{itemize}
\tightlist
\item
  H: the human in charge is a domain expert.
\item
  V: models from more than one vendor take part.
\item
  R: there is a standing adversarial reviewer.
\item
  L: a proof assistant is the gate for acceptance.
\item
  F: failures are published.
\item
  D: the human\textquotesingle s decisions are logged.
\item
  I: the work states how it kept itself independent of existing answers.
\item
  P: a claim was registered before its outcome was known.
\end{itemize}

Cell values: Y (yes), N (no), part (partly), n/s (not stated in what we
read).

\textbf{The standard for a Y.} A cell is Y only if the text of the
reference, as read by the seats named in the last column, says so. Every
cell was first filled from the abstract or first page; then all 26
references were read in full on 2027-01-02 (by three Hesper subagents),
and their metadata were independently re-checked by Puck (A08) for
{[}14a{]}\textendash{}{[}24{]} and by Hesper for {[}1{]}\textendash{}{[}13{]}. The notes below
give sections or pages of the full text where a cell rests on them. A
cell that rests on another seat\textquotesingle s report, or on general
knowledge, is n/s with a note. One item that was read is kept out of the
table for the reason given in §2.3.

\subsubsection{2.2 Main table}\label{main-table}

\textbf{Full-text check.} Every cell of this table was first filled from
the abstract or the first page. Then all 26 references were read in full
on 2027-01-02 (by three Hesper subagents), and their metadata were
independently re-checked by Puck (A08) for {[}14a{]}\textendash{}{[}24{]} and by
Hesper for {[}1{]}\textendash{}{[}13{]}. Read by: Hesper, full text (2027-01-02),
for every row. The check changed 23 cells and brought two items,
{[}10{]} and {[}13{]}, into the table. Item 6 of the pre-release
checklist (§8.5) asks that each sentence about the literature match the
content of the reference; this table now meets it against the full
texts, and Appendix G records it that way.

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1846}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1436}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0511}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.3040}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Precedent
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
H
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
V
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
R
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
L
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
F
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
D
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
I
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
P
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Read by
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Polymath (Gowers and Nielsen 2009) {[}1{]} & \hspace{0pt}Y &
\hspace{0pt}no AI & \hspace{0pt}n/s & \hspace{0pt}N & \hspace{0pt}part &
\hspace{0pt}n/s & \hspace{0pt}n/s & \hspace{0pt}n/s &
\hspace{0pt}drafting seat, abstract page; Hesper, full text
(2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Equational Theories Project (Bolan et al. 2025) {[}2{]} &
\hspace{0pt}Y & \hspace{0pt}part & \hspace{0pt}n/s & \hspace{0pt}Y &
\hspace{0pt}part & \hspace{0pt}part & \hspace{0pt}n/s & \hspace{0pt}n/s
& \hspace{0pt}drafting seat, abstract; Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Virtual Lab (Swanson et al. 2025) {[}3{]} & \hspace{0pt}n/s
& \hspace{0pt}N & \hspace{0pt}Y & \hspace{0pt}N & \hspace{0pt}part &
\hspace{0pt}part & \hspace{0pt}n/s & \hspace{0pt}n/s &
\hspace{0pt}drafting seat, abstract; Bill; Hesper, full text
(2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}AI co-scientist (Gottweis et al. 2025) {[}4{]} &
\hspace{0pt}Y & \hspace{0pt}N & \hspace{0pt}part & \hspace{0pt}N &
\hspace{0pt}part & \hspace{0pt}n/s & \hspace{0pt}n/s & \hspace{0pt}n/s &
\hspace{0pt}drafting seat, abstract; Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Ilin 2026 {[}5{]} & \hspace{0pt}Y & \hspace{0pt}Y &
\hspace{0pt}part & \hspace{0pt}Y & \hspace{0pt}Y & \hspace{0pt}part &
\hspace{0pt}n/s & \hspace{0pt}n/s & \hspace{0pt}drafting seat, abstract
(p. 1); Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Anderson 2026 {[}6{]} & \hspace{0pt}Y & \hspace{0pt}Y &
\hspace{0pt}part & \hspace{0pt}N & \hspace{0pt}Y & \hspace{0pt}n/s &
\hspace{0pt}n/s & \hspace{0pt}n/s & \hspace{0pt}drafting seat, abstract;
Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Weinhold 2026 {[}7{]} & \hspace{0pt}N & \hspace{0pt}Y &
\hspace{0pt}part & \hspace{0pt}N & \hspace{0pt}Y & \hspace{0pt}n/s &
\hspace{0pt}n/s & \hspace{0pt}n/s & \hspace{0pt}drafting seat, first
page; Sol; Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Xia et al. 2026 {[}8{]} & \hspace{0pt}n/s & \hspace{0pt}part
& \hspace{0pt}part & \hspace{0pt}part & \hspace{0pt}Y & \hspace{0pt}part
& \hspace{0pt}n/s & \hspace{0pt}n/s & \hspace{0pt}drafting seat,
abstract; Sol; Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Eigner et al. 2026 {[}10{]} & \hspace{0pt}Y & \hspace{0pt}N
& \hspace{0pt}part & \hspace{0pt}part & \hspace{0pt}part & \hspace{0pt}Y
& \hspace{0pt}n/s & \hspace{0pt}Y & \hspace{0pt}Hesper, full text
(2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Euler (Chen et al. 2026) {[}11{]} & \hspace{0pt}n/s &
\hspace{0pt}part & \hspace{0pt}part & \hspace{0pt}part & \hspace{0pt}Y &
\hspace{0pt}part & \hspace{0pt}n/s & \hspace{0pt}n/s &
\hspace{0pt}drafting seat, abstract; Astra, Sol; Hesper, full text
(2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Collins et al. 2026 {[}12{]} & \hspace{0pt}a study of users,
not a research workflow & & & & & & & & \hspace{0pt}drafting seat,
abstract; Kimi, Neon; Hesper, full text (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}Kapłański 2026 {[}13{]} & \hspace{0pt}part & \hspace{0pt}Y &
\hspace{0pt}Y & \hspace{0pt}Y & \hspace{0pt}part & \hspace{0pt}n/s &
\hspace{0pt}n/s & \hspace{0pt}N & \hspace{0pt}Hesper, full text
(2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}\textbf{This table (PT-008, PT-019)} &
\hspace{0pt}\textbf{N} & \hspace{0pt}\textbf{Y} & \hspace{0pt}\textbf{Y}
& \hspace{0pt}\textbf{part} & \hspace{0pt}\textbf{Y} &
\hspace{0pt}\textbf{Y} & \hspace{0pt}\textbf{part} &
\hspace{0pt}\textbf{part} & \\
\end{longtable}

\endgroup

Notes on single cells.

\begin{itemize}
\tightlist
\item
  ETP {[}2{]}. §4.8 reports a daily activity log kept by the organiser
  during the busiest phase (D, part).
\item
  Virtual Lab {[}3{]}. The human researcher gives high-level feedback;
  the paper does not say what that person\textquotesingle s field is (H
  n/s). The agents all run on one model, GPT-4o (V = N; Methods). The
  Scientific Critic is a defined role, but optional in each meeting (R).
  Limitations and ablations are reported (F, part; p. 722, Supplementary
  Notes 3\textendash{}4), and the full agent discussions, with the
  human\textquotesingle s agendas, are public (D, part).
\item
  AI co-scientist {[}4{]}. A multi-agent system built on Gemini 2.0
  alone (V = N; abstract); §5 lists its limitations (F, part).
\item
  Ilin {[}5{]}. The paper names a reasoning model, a coding tool and a
  prover from three vendors (V; §3), Lean as the checker (L), a public
  archive of all prompts and commits (D, part), reported failure modes
  (F) and adversarial self-review by the same agent (R, part; §4.5). H
  is Y: the abstract says a single mathematician supervised the process,
  and §4.2 says that mathematician checked the natural-language proof by
  hand.
\item
  Anderson {[}6{]}. The author is the domain expert and the final
  approver of every mathematical claim (H = Y; §3.2). Before delivery
  the assistant reads the finished paper as a referee (R, part:
  self-review by the same assistant; §3.7). Five refuted assertions of
  sibling preprints and a failure-mode table are reported (F = Y; §4). A
  Lean 4 script formalises the arithmetic core (§4.11), but acceptance
  rests on scripts and compilation, so L is N.
\item
  Weinhold {[}7{]}. Read in the author\textquotesingle s version of 16
  April 2026; a later SSRN revision may differ in places. The first page
  says the host is an applied economist with no training in formal
  mathematics (H = N) and names ChatGPT Pro, Claude Opus and Gemini Pro
  (V = Y). The abstract says the third AI entered later as a hostile
  auditor (§3, §4.6\textendash{}4.7). It was not present from the start, so R is
  "part". No proof assistant is used; "formal proof" in {[}7{]} means a
  written proof (L = N). A registry of ten dead ends, an error taxonomy
  and two hostile audits that broke the proofs are reported (F = Y).
\item
  Xia et al. {[}8{]}. Read in v2. The abstract speaks of human strategic
  direction and of a reconstruction from interaction logs (D, part). The
  agent is Claude Opus 4.5, and four frontier models, whose vendors are
  not named, were consulted in parallel (V, part; §2, §3.4); these
  reviews were called when needed, not held by a standing reviewer (R,
  part). The abstract (v2) and §4.3 say the main bound was verified in
  Lean 4 (L, part: the bound, not every claim). Two errors and a
  confidently wrong claim are reported (F = Y; §3.4).
\item
  Eigner et al. {[}10{]}. The human owns the research domain, the
  questions and the claims (H = Y; §3.1). One model writes the
  formulations, the back-translations and the audit (V = N; R, part: an
  auditor role filled by the same model; §7, §9). Lean is one of three
  tools, and a Lean result counts only with standard axioms and no
  \texttt{sorry} (L, part; §7.1). Failed calls stay on record (F, part).
  A dialog report and a correction ledger record which decisions came
  from whom (D = Y; §6), and the list of claims is frozen before any
  tool runs (P = Y; §3.2).
\item
  Euler {[}11{]}. It supports several vendors\textquotesingle{} agents
  (pp. 4, 11), but the case studies do not say which were used (V,
  part). A Lean kernel check is one kind of evidence among others, set
  per obligation (L, part; §3.4, §4.4); a separate LLM proof-review
  service gives verdicts, a gate rather than a standing adversarial seat
  (R, part); pause and resume requests are kept in the research history
  (D, part; §5.2). The three case studies are archived records from
  earlier workflows, including human guidance (p. 15); they show how
  Euler displays research, not a run by Euler alone.
\item
  Kapłański {[}13{]}. The human sets the target and the admissible
  assumptions and adjudicates, but the person\textquotesingle s field is
  not stated (H, part; p. 8). Claude Code writes the Lean and
  GPT-5.5-Pro adversarially reviews the design (V, R = Y; p. 3), under a
  CI-enforced axiom budget with no \texttt{sorry} (L = Y; pp. 3, 11).
  Failure modes are reported, including that the reviewer is sometimes
  wrong in both directions (F, part; p. 8, §5). The
  formaliser\textquotesingle s calls were not logged and no replayable
  transcript is claimed (D n/s; p. 11). A pre-registered study is named
  as future work (P = N; pp. 12, 19).
\item
  Our own row. L: PT-019 uses Lean as the gate for final acceptance
  {[}24{]}; the PT-008 preprint claims no full formal verification in
  Lean {[}23{]}. PT-019 also holds paper-level items that carry the
  internal PROOF label without a Lean file, and the paper says which is
  which (§3.5). I: the mathematics was done with web search off; the
  literature cards had web search on. P: only claim two is registered in
  advance; claims one and three were written after the fact.
\end{itemize}

\subsubsection{2.3 What each precedent already
did}\label{what-each-precedent-already-did}

We state plainly what is not ours.

\begin{itemize}
\tightlist
\item
  \textbf{Open, public collaboration of many people on one problem} (27
  contributors in the first project, which its organisers say fell short
  of the mass collaboration they had envisaged). Polymath {[}1{]}.
\item
  \textbf{People, automated provers and Lean at scale, with a report on
  the organisational problems.} The Equational Theories Project {[}2{]}.
\item
  \textbf{A human giving high-level direction to a team of role-playing
  agents that includes a critic.} Virtual Lab {[}3{]}; AI co-scientist
  {[}4{]}. Neither is applied to a mathematical problem in its
  validations (the co-scientist\textquotesingle s compute-scaling
  analysis includes a few mathematics goals {[}4, §4.2{]}), and neither
  uses a proof assistant.
\item
  \textbf{One supervisor, tools from more than one vendor, the Lean
  kernel as judge, all prompts and commits public, failure modes
  reported.} Ilin {[}5{]}.
\item
  \textbf{One author, several assistants, written rules, one status
  label per claim, rerunnable scripts, exact rational arithmetic, final
  approval by the human.} Anderson {[}6{]}. Its first version was posted
  on 2026-12-18 and the version we cite (v2) on 2026-12-21, both during
  our own work. Of everything we read, its discipline is the closest to
  ours.
\item
  \textbf{A host who is not a theorist, two language models, and a third
  AI brought in later.} Weinhold {[}7{]}. Of everything we read, its
  organisation is the closest to ours.
\item
  \textbf{Human strategic direction, an AI agent, symbolic tools, and a
  reconstruction of the discovery from interaction logs.} Xia et al.
  {[}8{]}.
\item
  \textbf{Checking AI-produced results with tools resting on different
  grounds of trust, a fidelity audit, four fixed decision points for the
  human and a dialog report of who decided what.} Eigner et al. {[}10{]}
  (read in full by Hesper, 2027-01-02). Its fidelity audit asks whether
  each check addressed the claim as stated, and is the closest published
  counterpart of our §3.4.
\item
  \textbf{A research system that stores assumptions, dependencies,
  failed attempts and verification evidence in one structure.} Euler
  {[}11{]}.
\item
  \textbf{An empirical study of how people keep control when they
  formalise proofs with AI.} Collins et al. {[}12{]}.
\item
  \textbf{A human-directed loop in which one model writes Lean and
  another vendor\textquotesingle s model adversarially reviews the
  design, with an axiom-budget audit, a vacuity lint and a hypothesis
  ledger.} Kapłański {[}13{]} (read in full by Hesper, 2027-01-02). The
  writer is Claude Code and the reviewer GPT-5.5-Pro. The human sets
  scope and premises and adjudicates, including whether a statement
  faithfully captures the intended claim (§3.4, p. 8). It is reported as
  a single-team case study (p. 1) and keeps no replayable transcript of
  the loop (p. 11).
\end{itemize}

\textbf{Read, but kept out of the main table.} Three items were named by
seats before anyone had read them. All three were read in full on
2027-01-02. Two of them, {[}10{]} and {[}13{]}, are now in the main
table and in the list above. The third stays out:

\begin{itemize}
\tightlist
\item
  Quanxi Ju {[}9{]}. Read in full on 2027-01-02 (Hesper). It is a
  mathematics paper on a sieve in number theory; the workflow is stated
  only in its AI-disclosure section (§7): the author directed the work
  and coordinated multi-round cross-model review; the tools were Gemini
  4 Neon (Google) and GPT-6.2 Sol and GPT-6.3 Astra (OpenAI); 88
  headline declarations are kernel-checked in Lean 4, with Python checks
  of finite instances; the text has not been checked line by line by a
  human mathematician. It gives no failure ledger or decision log, so it
  stays out of the main table as a disclosure-level item. Its declared
  tools carry the same model labels as three of our seats (Neon, Sol,
  6.3 Astra); the seat that proposed it is one of them. No link between
  the conversations is known.
\end{itemize}

\textbf{Extension list※} (named by the seats; kept out of the main table
because this paper is a blueprint, not a survey): Feng et al. {[}14a{]}
and its case study {[}14b{]}; Prove2Me {[}15{]}; Du et al. {[}16{]}; Lu
et al. {[}17{]}; Bonfioli {[}18a{]}; Silver {[}18b{]}; Bubeck et al.
{[}19{]}; LeanMarathon {[}20{]}; Numina-Lean-Agent {[}21{]}; Xu and
Odersky {[}22{]}. Four of these matter for later sections. Lu et al.
{[}17{]} and Feng et al. {[}14a{]} are our reference points when §7
speculates about "an AI hosting itself" (§7.4). Items {[}18a{]} and
{[}18b{]} are results on the same conjecture as ours: {[}18a{]} is a
Lean-kernel-checked proof for eight and nine runners; {[}18b{]} gives
computer-assisted proofs up to 18 runners, of which the cases up to
eight runners are checked in the Lean kernel without conditions and the
rest take externally checked certificates as inputs. The PT-019 preprint
already cites both, and this paper should be read beside them.

\subsubsection{2.4 What we found no precedent for, and how far we
looked}\label{what-we-found-no-precedent-for-and-how-far-we-looked}

In the texts we read we found no precedent that combines all of the
following: a host who approves scope and release but does not judge
whether a mathematical statement is true; named seats from several
vendors kept for months; a standing refuter; recompilation by a seat
that is not the author; a Lean gate; and a published failure ledger
together with a decision log that separates proposer, approver and
executor.

The nearest is Kapłański {[}13{]}, which has a human-directed loop with
models from two vendors, an adversarial reviewer, a Lean gate and an
axiom audit. There the human adjudicates whether a formal statement is
faithful, the report is a single-team case study, and no transcript or
decision log is kept (pp. 1, 8, 11). Eigner et al. {[}10{]} come nearest
on attribution, with a dialog report of who decided what.

This sentence is only as strong as the search behind it.

\begin{itemize}
\tightlist
\item
  On 2027-01-01※ eleven seats searched independently, with web access
  granted for that card only. Hesper spot-checked twelve arXiv
  identifiers from their replies. Eleven were real and one was a wrong
  number, since corrected※. Items outside arXiv were not verified※.
\item
  The drafting seat ran 14 queries and opened 8 pages on 2027-01-01※. On
  2027-01-02※ it ran 9 more queries, limited to items already on our
  lists. These confirmed title and authors for {[}7{]}, {[}8{]} and
  {[}11{]}, and found a title discrepancy for {[}12{]}, since settled
  (reference list). They did not find {[}9{]}.
\item
  The drafting seat ran no further search. On 2027-01-02 Hesper checked
  online, against the source pages, all 16 arXiv entries of the
  reference list, the author\textquotesingle s PDF of {[}13{]}, and the
  Zenodo records of {[}18a{]} and {[}18b{]}; after the corrections noted
  in the reference list, all agree on title and authors
  (HAI-v05-REFCHECK.tsv). Hesper also checked the identifiers of the
  table\textquotesingle s own preprints, {[}23{]} and {[}24{]}, and read
  the AI-authorship rules of two venues (Appendix G, item 11). These
  checks cover titles, authors, dates and identifiers, not content. The
  content was checked separately: all 26 references were read in full on
  2027-01-02 (by three Hesper subagents), and their metadata were
  independently re-checked by Puck (A08) for {[}14a{]}\textendash{}{[}24{]} and by
  Hesper for {[}1{]}\textendash{}{[}13{]} (check files fulltext/refs-a.md,
  refs-b.md and refs-c.md).
\item
  Until 2027-01-02 most items had been read at the level of the abstract
  only. On that day all 26 references were read in full. The reading
  changed 23 cells of §2.2, brought {[}10{]} and {[}13{]} into it, and
  corrected sentences in §0, §2.3, §3.4, §4.4, §6, §7.4 and §8.7 (change
  note of version 1.3). No source contradicted the paper. The search
  itself was not widened: items that no seat named are still unsearched.
\end{itemize}

"Not found" is not "does not exist".

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§3 The system: internal control moved into mathematical
research}\label{the-system-internal-control-moved-into-mathematical-research}

Each subsection says in its first line whether the control was in force
during the two projects or is added by this paper.

\subsubsection{3.1 Who may say what}\label{who-may-say-what}

\emph{Tag: the table is this paper\textquotesingle s summary. The status
of each row is in its last column.}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2198}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2175}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1699}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3827}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Sentence
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Who may say it
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
On what evidence
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}"These two files are the same file." & \hspace{0pt}Anyone
who ran SHA-256 on both & \hspace{0pt}The two hash values &
\hspace{0pt}{[}in force, 2026-10-03※: read records and rerun records
carry a SHA-256 (R12, R16){]} \\ \addlinespace[0.9em]
\hspace{0pt}"This is an idea", "this was tested on these inputs", "here
is a gap", "here is a counterexample" & \hspace{0pt}Any seat &
\hspace{0pt}IDEA, TEST, GAP, COUNTEREXAMPLE with the exact inputs &
\hspace{0pt}{[}in force, 2026-12-20※ for these four words; an earlier
ladder of evidence levels dates from 2026-10-03※ (R5){]} \\ \addlinespace[0.9em]
\hspace{0pt}"This Lean file compiles without \texttt{sorry} and uses
only these axioms." & \hspace{0pt}A seat that did not write the file &
\hspace{0pt}Build log from a clean directory and the output of
\texttt{\#print\ axioms} & \hspace{0pt}{[}in force, 2026-10-03※: a rerun
on a second machine by a seat that never writes the file (R5, R15,
R16){]} \\ \addlinespace[0.9em]
\hspace{0pt}"The Lean statement says what the paper says." &
\hspace{0pt}The refuter seat, by checklist (§3.4). In force: the
sign-off seat A00-R, during sign-off & \hspace{0pt}The filled fidelity
sheet; in force, the sign-off record & \hspace{0pt}The comparison at
sign-off is {[}in force, 2026-12-27: A00-R handover v1, section 2{]}.
The sheet and the refuter seat\textquotesingle s role are {[}added by
this paper{]} \\ \addlinespace[0.9em]
\hspace{0pt}"PROOF" (internal label) & \hspace{0pt}In force: the chair
seat A00 and, from 2026-12-27※, also the sign-off seat A00-R. Proposed
here: only the designated sign-off seat, provided it did not author the
item & \hspace{0pt}The ruling record & \hspace{0pt}"PROOF only by A00"
{[}in force, 2026-12-21※{]}. "A00 or A00-R" {[}in force, 2026-12-27※:
the internal protocol of that date, and the cards of 2026-12-28※,
2026-12-29※ and 2027-01-01※{]}. The bar on ruling one\textquotesingle s
own item is {[}added by this paper{]} \\ \addlinespace[0.9em]
\hspace{0pt}"This may be released, with this status line." &
\hspace{0pt}The host, and nobody else & \hspace{0pt}The release record &
\hspace{0pt}{[}in force, throughout{]} \\ \addlinespace[0.9em]
\hspace{0pt}"This is proved", in the sense the mathematical community
uses & \hspace{0pt}Nobody in this table & \hspace{0pt}Needs review from
outside, which we do not have & \hspace{0pt}{[}in force, 2027-01-01※:
stated in the PT-019 preprint{]} \\
\end{longtable}

\endgroup

Under the rule this paper adds, a seat that writes "PROOF" on its own
work breaks the rule, whatever the quality of the work. Under the rules
in force in PT-019, the chair was entitled to do exactly that.

The record therefore fails this paper\textquotesingle s rule in its most
important row. Until 2026-12-27※ the chair wrote the main line and was
the only seat that ruled PROOF. After that date a second conversation
could rule as well, and the chair kept the right (§4.8). A00-R was
authorised to rule on local results within the agreed acceptance
criteria. Major disputes and the final technical ruling on WHY and TF-N
remained with A00. (A00-R handover v1, section 2.) The earliest written
rules had pointed the other way: on 2026-10-03※ they said that no one
rules on mathematics, and that a disputed step stays OPEN until it is
checked (R10).

\subsubsection{3.2 Segregation of duties}\label{segregation-of-duties}

\emph{Tag: {[}in force, in stages{]}. The date each function was first
held separately is in the last column.}

Six functions are kept in different hands (this framing is
Astra\textquotesingle s).

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1085}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1374}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.3299}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2237}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1904}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Function
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Held by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
May
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
May not
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Since
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Host & \hspace{0pt}Tuzi & \hspace{0pt}Ask the question; set
the rules; open and stop lines; approve a change of definition,
threshold or scope that a seat proposes; approve release &
\hspace{0pt}Judge whether a mathematical statement is true &
\hspace{0pt}throughout \\ \addlinespace[0.9em]
\hspace{0pt}Author & \hspace{0pt}A00 Astra (main line); Fable (second
line, 2026-12-28 to 12-29※); other seats on their own cards &
\hspace{0pt}Propose, derive, write Lean & \hspace{0pt}Sign off its own
work. This bar is {[}added by this paper{]}. In PT-019 it was not in
force for the chair (§4.8) & \hspace{0pt}not in force in PT-019 \\ \addlinespace[0.9em]
\hspace{0pt}Refuter & \hspace{0pt}A02 Opus & \hspace{0pt}Look for
counterexamples, overclaiming and loose wording; propose a new
mechanism; review fidelity & \hspace{0pt}Edit the text it attacks &
\hspace{0pt}2026-12-26※; fidelity review {[}added by this paper{]} \\ \addlinespace[0.9em]
\hspace{0pt}Sign-off & \hspace{0pt}A00-R & \hspace{0pt}Rule PROOF on
local results within the agreed acceptance criteria, or send back;
compare each Lean statement with the mathematical claim &
\hspace{0pt}Author the item it rules on; give the final ruling on WHY or
TF-N & \hspace{0pt}2026-12-27※ \\ \addlinespace[0.9em]
\hspace{0pt}Recompile and archive & \hspace{0pt}A03 Hesper; A08 Puck for
non-author recompiles & \hspace{0pt}Compile, rerun, compare hashes, file
& \hspace{0pt}Change the mathematics & \hspace{0pt}2026-10-03※ as a
rerun-only seat (R15); for the Lean packages of PT-019, 2026-12-23※ \\ \addlinespace[0.9em]
\hspace{0pt}Courier & \hspace{0pt}A08 Puck & \hspace{0pt}Carry cards and
replies word for word between isolated chats & \hspace{0pt}Edit,
summarise or reorder what it carries & \hspace{0pt}2026-12-25※ for this
drafting seat; every PT-019 handover from 2027-01-01※ \\
\end{longtable}

\endgroup

Other seats (Neon A01, Sol, Kimi A04, DeepSeek A05, Xiaoji A06, GLM A09,
Qwen A10, Bill) answer cards independently and review in two groups
(§3.7). The Grok Lean seat, Grok (Lean), wrote the Lean sources of the
CUT packages of 2026-12-26 (§5.4). Models and vendors are listed in
Appendix D.

\textbf{The refuter proposes and does not repair.} Since 2026-12-22※ a
seat that recommends stopping a line must bring a new mechanism with it
(§7.2). That rule and the bar on repairing fit together this way: the
refuter may propose a mechanism of its own, as a separate item under its
own name. It may not edit the author\textquotesingle s text.

\textbf{One model family sits in two chairs.} A00 and A00-R operated in
separate conversations within the same vendor\textquotesingle s model
family; their exact model identities remain unconfirmed; their errors
cannot be assumed to be independent. On the main line the separation of
author and sign-off is therefore organisational. It takes the
author\textquotesingle s own context and stake out of the ruling. It
does not take out a blind spot the two may share. The
table\textquotesingle s own written rules had said as much on
2026-10-03※, about two testing chats of one model: two chats of the same
model are only partly independent, and independence of ideas needs a
different model to write or to review.

\textbf{The courier is also a seat.} Puck carries cards. It also writes
replies of its own and recompiles other seats\textquotesingle{} Lean
files. Its neutrality as a carrier does not rest on its having no stake.
It rests on two checks that any receiver can run: the hash prefix
printed on the card, and a comparison of the first and last lines. A
receiver that finds a mismatch reports it before answering. The courier
also computes the full SHA-256 of every attachment and reply on receipt
and again on return, compares it with the hash printed on the card or
stated in the reply, and keeps a local copy (the
courier\textquotesingle s account, 2027-01-02※). From 2027-01-02 it also
returns each result only to the project seat that issued the card.

\subsubsection{3.3 The audit trail}\label{the-audit-trail}

\emph{Tag: {[}in force{]}. Nothing is deleted; every record has begin
and end lines and a time; one ledger with versions; SHA-256 on read
records and rerun records: 2026-10-03※ (R3, R6, R7, R12, R16). One
archive per round with a checksum list: 2026-12-11※. Cards that name
files by hash prefix: 2026-12-21※. The rule on foreign material below is
this drafting seat\textquotesingle s own practice. The
table\textquotesingle s rule is narrower: code is read by a named reader
before it runs on a personal machine (R12, 2026-10-03※).}

Nothing is changed silently (this discipline is Puck\textquotesingle s).

\begin{itemize}
\tightlist
\item
  \textbf{Cards.} Every task is a card with an identifier, a time, its
  route (issuer, courier, receiver), the SHA-256 of its own text
  (computed over the card with the hash line left out, Appendix A.1), a
  network switch, the status words allowed, a length limit and a fixed
  footer.
\item
  \textbf{Deliverables.} The rule is that every reply is a file. It was
  not always followed: §1.2 counts replies pasted in as text or filed
  without a recorded hash. The reply gives the SHA-256 of each file. A
  round with code ships as one archive with a checksum list and a replay
  script.
\item
  \textbf{Versions.} A released or reviewed text is never edited in
  place. A change makes a new version, and the difference file is kept.
\item
  \textbf{Foreign material.} An archive from another seat is unpacked
  into an empty directory and read. Its code is not run by the reader
  unless the host asks.
\end{itemize}

\subsubsection{3.4 Three assurances that must not be
confused}\label{three-assurances-that-must-not-be-confused}

\emph{Tag: the distinction is {[}in force, 2027-01-01※{]}: the PT-019
preprint says that SHA-256 checks file content and cannot replace a
mathematical argument (§8.1 of {[}24{]}), and its rerun checklist says
that a rerun result is not by itself a sign-off. That a checksum says
nothing about authorship is {[}added by this paper{]}. Comparing each
Lean statement with the mathematical claim was the sign-off
seat\textquotesingle s duty during sign-off {[}in force, 2026-12-27:
A00-R handover v1, section 2{]}. The six-part fidelity sheet and its
assignment to the refuter seat are {[}added by this paper{]}.}

The same distinction between a passing Lean check and a faithful
statement, and an audit role that owns it, are set out by Eigner et al.
{[}10, §2 and §4{]}. Our sheet differs in who fills it: a refuter seat
from another vendor, where {[}10{]} has the audit written by the same
model that wrote the artefacts (their §9, limitation 2). "Added by this
paper" means added to the two projects, not new to the literature.

\begin{itemize}
\tightlist
\item
  \textbf{SHA-256} shows that two files have the same bytes. It says
  nothing about whether the content is right.
\item
  \textbf{Lean.} A proof accepted by Lean\textquotesingle s kernel
  establishes the formal statement relative to its actual axiom
  dependencies, as printed by \texttt{\#print\ axioms}; successful
  compilation alone is not sufficient. It says nothing about whether
  that statement is the one we meant.
\item
  \textbf{Fidelity review} asks whether the statement written is the
  statement meant. No machine in our setup answers that.
\end{itemize}

A fourth thing is often mistaken for the second: a finite test. A
non-exhaustive test establishes only the cases checked. An exhaustive
verification establishes its stated finite domain only if the
completeness and correctness of the check are justified; it does not
establish an unrestricted universal claim.

\textbf{Who does the fidelity review.} Under this
paper\textquotesingle s proposal the refuter seat owns it. The recompile
seat prints each Lean statement that the paper cites, exactly as it
stands in the source. The refuter seat compares each one with the
sentence in the paper and fills a sheet with six headings: quantifiers;
domain of each variable; equality cases; hidden premises; vacuity; and
the match between the Lean name and the paper\textquotesingle s label.
The host does not judge the answers. She checks that the sheet is
complete.

No standard fidelity sheet was in use. From 2026-12-27, A00-R was
explicitly responsible for comparing Lean statements with the
corresponding mathematical claims during sign-off (A00-R handover v1,
section 2). The six-part sheet and its assignment to the refuter seat
are proposed here. Two examples from the record: the sign-off seat found
the FB-9 error by reading the Lean statement instead of the
author\textquotesingle s prose (§4.3), and a reviewer of the PT-019
preprint compared the quoted Lean statements with the source files word
by word before release.

\subsubsection{3.5 One vocabulary for
evidence}\label{one-vocabulary-for-evidence}

\emph{Tag: the status words are {[}in force, 2026-12-20※{]}. The three
levels are {[}in force, 2027-01-01※{]}, from the PT-019 preprint. The
two questions are {[}in force, 2026-12-27※{]}. An earlier ladder of
evidence levels is {[}in force, 2026-10-03※ (R5){]}: proved in Lean with
a rerun on a second machine; code checked by a rerun; checked by hand;
run once; open. The same rule says that agreement between seats is never
a check by itself.}

Three levels of evidence, never mixed in one sentence (the wording comes
from the PT-019 preprint, Astra※):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Lean-compiled;
\item
  paper derivation;
\item
  finite test.
\end{enumerate}

Six status words: IDEA, TEST, GAP, COUNTEREXAMPLE, OPEN, PROOF. A
seat\textquotesingle s output may carry the first four. OPEN belongs to
the status line. PROOF belongs to the sign-off.

Each round\textquotesingle s deliverable must also answer two questions
in one sentence each: which unproven assumption did this item remove,
and is the key step only the original problem under another name?

\subsubsection{3.6 Four kinds of decision that stay with the
human}\label{four-kinds-of-decision-that-stay-with-the-human}

\emph{Tag: that the host has the last word, and approves every change of
the rules, is {[}in force, 2026-10-03※ (R10, R14){]}. The list of four
was written down on 2027-01-01※ by GLM.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Choosing the topic, and stopping a line.
\item
  Approving a change of definition, threshold or scope. A seat proposes
  the change and supplies the mathematics. The host decides whether the
  project takes it on. She does not decide whether it is true.
\item
  Authorship and citation.
\item
  Release.
\end{enumerate}

\subsubsection{3.7 Rules that keep seats
independent}\label{rules-that-keep-seats-independent}

\emph{Tag: answering alone is {[}in force, 2026-10-03※ (R2: on key
questions seats answer separately, and the courier holds the answers
until all are in){]}. The closed book is {[}in force{]}: for PT-008 from
2026-10-25※; for PT-019 by 2026-12-16※ at the latest, since the footer
of the host\textquotesingle s directive of that day carries it, and its
first day there is to be taken from the record※. Two review groups in
sequence are {[}in force, 2026-12-31※{]}.}

\begin{itemize}
\tightlist
\item
  \textbf{Answer alone.} A card that collects ideas carries no draft,
  and a seat does not see other seats\textquotesingle{} answers before
  it has sent its own.
\item
  \textbf{Closed book for the mathematics.} Web search is off for
  mathematical work. A card may open it for literature only, and says so
  on its face.
\item
  \textbf{Two review groups in sequence.} One group reviews first; the
  text is revised; then the other group reviews※.
\end{itemize}

\subsubsection{3.8 Handover cards}\label{handover-cards}

\emph{Tag: {[}added by this paper{]}. No handover card in this form was
used during the two projects.}

Seats in web chat interfaces have no long-term memory, and a long
conversation is compressed into a summary. A seat that takes over a
line, or resumes one, needs a handover card that stands on its own:
definitions and notation; what is PROOF, TEST, GAP and OPEN, with file
names and hashes; obligations still open; rules in force, with dates;
and what the previous holder did not read or did not check (template in
Appendix A).

Evidence for this section: two written documents serve as the seat
charter. (1) "Together · Proof Table · Rules v0.5.1", adopted by the
host on 2026-10-03 for every Proof Table from PT004 on (file
PROOF-TABLE-RULES-v0.5.1.md). (2) "PT-019 Verification Protocol v0.1",
dated 2026-12-27, drafted by A03 Hesper on the host\textquotesingle s
instruction of that day. It is an internal document and is not published
in this version: its own header marks it private and not to be uploaded
to any public platform, on the host\textquotesingle s instruction of
2026-12-27※. Its key points: a founding principle quoting the
host\textquotesingle s directive of 2026-12-16※; the purpose; a table of
roles; fixed meanings for the status words; the pipeline that each
delivery of the chair went through; rules for recording, communication
and sharing; a list of red flags; known limits; and one worked example
from a round of that day. It describes the process then in use, not an
ideal one. Other rules are stated in the cards themselves; card samples
(Appendix A); the status-word definitions.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§4 The failure ledger (before the
successes)}\label{the-failure-ledger-before-the-successes}

This section is longer than the section on successes, by design. Each
entry says what failed, who caught it, and what rule changed.

\subsubsection{4.1 Going in circles}\label{going-in-circles}

\textbf{R58\textendash{}R62.} Five rounds in a row died of the same cause: each
assumed one choice fixed in advance (a sub-moment, an auxiliary speed, a
direction of translation) that works for every row at once. Each round
produced new formulas. None moved the core problem. The pattern kept
returning under new names.

\textbf{KEY-45.} A notion introduced as a "qualified centre" turned out
to be the strict solution of the parent table under another name. The
refuter seat pointed it out※.

\emph{Rule that came of it.} Every deliverable must say whether its key
step is the original problem renamed, and a reviewer may reject an item
on that ground alone.

\subsubsection{4.2 A slipped quantifier}\label{a-slipped-quantifier}

\textbf{KEY-55, the table called third″.} The argument needed one
sub-table that serves all pairs. What had been shown was that each pair
has a sub-table of its own. The refuter seat constructed a twelve-runner
table, third″, on which each of the 36 distinct odd-speed pairs admits a
smaller sub-table, yet no single smaller sub-table protects every pair
under conditions I\textendash{}III. The conditional transfer theorem remains valid.
The parent table itself has a certified safe time. The chair rewrote the
routing, and the published preprint states the difference between the
two quantifier orders as a Lean-checked item※.

\emph{Rule that came of it.} The hard table became a permanent
regression case (§6).

\subsubsection{4.3 Those who write and those who review both make
mistakes}\label{those-who-write-and-those-who-review-both-make-mistakes}

\begin{itemize}
\tightlist
\item
  \textbf{A reviewer\textquotesingle s error, corrected by another
  seat.} In round R67 (2026-12-22※) Kimi computed a constant as 3 and
  ruled COUNTEREXAMPLE. Hesper showed that the value is strictly below
  3. Kimi withdrew the ruling, redid the work and ruled PASS※.
\item
  \textbf{The chair\textquotesingle s error, caught in review.} A
  counting argument in scene 311 of the debate series (author: Astra,
  A00) was overturned by the review seats on 2026-12-31※. Two later
  scenes were ruled COUNTEREXAMPLE, the general claim was withdrawn, and
  what remained was the exclusion of fixed tables and some method
  lemmas※.
\item
  \textbf{The second line\textquotesingle s error, caught at sign-off.}
  In round FB-9 (2026-12-29※) this drafting seat wired a paper theorem
  to a Lean lemma that needed a stronger input than the theorem gives:
  the analysis bounded a union, and the lemma asked for a sum row by
  row. The sign-off seat found the mismatch, gave an exact
  counterexample and supplied a lemma in the correct form. The drafting
  seat withdrew two sentences. The theorem stayed at paper level, marked
  TEST.
\item
  \textbf{The refuter\textquotesingle s errors.} The refuter seat once
  named the wrong source file for a definition, which Hesper caught, and
  once overstated the direction of an implication, which the chair
  corrected※.
\item
  \textbf{A card copied wrongly.} On 2026-12-22※ a review card misquoted
  the text under review. The reviewer\textquotesingle s objection turned
  out to be against the card. The text itself was right.
\item
  \textbf{A statement that lived less than a day.} On 2026-12-23※ the
  drafting seat wrote a statement and marked it as open to refutation.
  Hesper refuted it the same evening with an eight-runner table,
  confirmed exactly on 288 tables (A03\textquotesingle s note, committed
  to the archive at 22:33 +08 that evening and fixed by that commit and
  by its SHA-256; the checksum list of its folder covers the delivery it
  refutes, not the note).
\end{itemize}

\emph{Rule that came of it.} A claim that a time or a table passes must
come with the exact integers that were checked.

\subsubsection{4.4 The price of working with the web
off}\label{the-price-of-working-with-the-web-off}

\begin{itemize}
\tightlist
\item
  \textbf{An unchecked bibliography.} Version 0.1 of the PT-019 preprint
  carried a reference list filled in without any online check, and said
  so itself. The first review group ruled this fatal※. Version 0.2
  repaired it. A reviewer working offline on v0.2 could still only mark
  five entries as "cannot be verified offline".
\item
  \textbf{A stale baseline.} For most of the work the table took "proved
  up to seven runners" as the state of knowledge. When the bibliography
  was finally checked, computer-assisted and machine-checked results for
  larger numbers of runners had been published outside the table※ (see
  {[}18a{]}, {[}18b{]} and the reference list of the PT-019 preprint
  {[}24{]}).
\item
  \textbf{Citations added on request.} PT-008 received a request to add
  citations after release※, and a later version was a citation-only
  revision that acknowledges earlier work※ {[}the request itself was not
  found in the sources searched. The revision is public: v1.2 of
  {[}23{]} (2026-12-28) says it was made at the Hexagon
  moderator\textquotesingle s request, after submission, and adds
  citations to Marshall and Davis, who had proved the six-speed
  classification of its Corollary 4.4 earlier; no mathematics, data or
  code changed{]}.
\end{itemize}

\emph{Rule proposed.} Keep two phases apart: a closed-book phase for
derivation, and an open-book phase for literature before any release
(the proposal is Astra\textquotesingle s).

\subsubsection{4.5 Channel and
attribution}\label{channel-and-attribution}

\begin{itemize}
\tightlist
\item
  \textbf{Lost messages.} When a handover was typed by keyboard, each
  line break could go out as a separate message. A page refreshed before
  a reply began lost a message already sent (2026-12-07※). The courier
  once overlooked a letter in the shared mailbox※ {[}original not found,
  for both events{]}.
\item
  \textbf{Wrong names.} The contribution table of PT-019 listed one seat
  under a wrong label ("GPT-C"). The host caught it on 2027-01-01※.
  Earlier she had an author line changed from her own name back to the
  seat that drafted the text (2026-12-06※) {[}original not found{]}.
\item
  \textbf{Wrong branch.} On 2027-01-01※ a go-live order pointed at a
  branch that was not the one the public site follows. Carrying it out
  literally would have overwritten pages already published. The build
  seat stopped, rebuilt on the right branch under new numbers, and the
  host confirmed again before anything went live※ {[}original not found:
  only working-log summaries{]}.
\item
  \textbf{Lost data (date uncertain, original not seen).} One
  seat\textquotesingle s account places the loss of a PT-008 data set on
  2026-11-21※. Hesper\textquotesingle s working log of that day records
  an outage of an office machine, not a loss of data※ (per working log;
  original pending), and no original of the event has been found
  {[}original not found{]}. The item is kept only as a lead, and nothing
  in this paper rests on it.
\end{itemize}

\emph{Rules that came of it.} Hand over by pasting the whole text once
and checking the first and last lines. Do not refresh a page before the
reply has visibly started. Re-pull the shared mailbox before writing to
Opus, the refuter seat. Check a public number against the highest number
already in use. Ask the host again when the path differs from the one
she approved.

\subsubsection{4.6 The record itself is
incomplete}\label{the-record-itself-is-incomplete}

\begin{itemize}
\tightlist
\item
  After a long conversation is compressed, a seat keeps only a summary
  of its own earlier work.
\item
  From 2026-12-28※ the shared project space was full. Deliverables went
  out as attachments and the record is now spread over many
  conversations.
\item
  A figure of 1,238 earlier sign-offs could not be classified item by
  item and was taken out of the counts. It rests on secondary records
  only: the sign-off letters give per-batch increments, and no itemised
  list exists (§5.3).
\item
  One seat could not receive the figures of a PDF and reviewed from
  extracted text※.
\item
  The isolation of the second line from the main line was broken twice,
  each time by assignment: once for a re-reading of the project maps,
  once for the preprint review.
\end{itemize}

This is why §5 reports a missing-record rate before it reports anything
else.

\subsubsection{4.7 Defects found on the day of
release}\label{defects-found-on-the-day-of-release}

The PT-019 preprint was reviewed and released on the same day
(2027-01-01※). The second review group found, in v0.2: a page header and
an appendix sentence that still called the text an internal draft;
placeholders left in place of identifiers and links; internal code names
that a reader cannot resolve; and a sentence about the literature that
did not match the title of the reference it cited. After release, a
make-up review found a definition left hanging, and further versions
followed within the day※.

\subsubsection{4.8 Author and judge in one
seat}\label{author-and-judge-in-one-seat}

The written rules of 2026-10-03※ said that no one rules on mathematics:
the author proposes a level of evidence, a checker confirms it, and a
disputed step stays OPEN until it is checked (R5, R10). They also said
that two chats of one model are only partly independent. Later practice
left both behind.

On 2026-10-18※ promotion to PROVED became the chair\textquotesingle s
job (§7.2). In PT-019 the cards said that PROOF is ruled only by A00
(2026-12-21※). The chair A00 also wrote the main line. It therefore
ruled on items of its own※. This is the plainest departure from
segregation in the record, and it lasted for most of the work.

On 2026-12-27※ the host agreed to a sign-off seat, A00-R. The repair is
partial in two ways. First, the chair kept the right to rule. The
internal protocol of that date and the cards of 2026-12-28※, 2026-12-29※
and 2027-01-01※ all name A00 beside A00-R, and no rule in force barred
the chair from ruling on an item of its own. Whether it did so after
2026-12-27※ has to be read from the ruling records. §5.4 counts the
ruling units of layer 3 from that date: of 33, 32 are
A00-R\textquotesingle s and one is the chair\textquotesingle s, a ruling
on the acceptance items for WHY, relayed by the host at 01:13 +08 on
2026-12-27※ and filed before A00-R\textquotesingle s first sign-off
letter (filed 11:32 +08 the same day). Among the units counted,
therefore, none shows the chair ruling after A00-R began work; rulings
outside those units were not read item by item, so this does not show
that it never did. Second, A00 and A00-R operated in separate
conversations within the same vendor\textquotesingle s model family;
their exact model identities remain unconfirmed; their errors cannot be
assumed to be independent. The author\textquotesingle s context and
stake are gone from A00-R\textquotesingle s rulings. A blind spot the
two share is not.

\emph{Rules proposed.} No seat rules on a text it wrote, and sign-off
sits on a different model wherever one is available (§8.9). Both are
{[}added by this paper{]}. Neither was in force in PT-019. The first
restates, for rulings, what the written rules of 2026-10-03※ asked of
every claim of status: the author proposes and someone else confirms.

\subsubsection{4.9 The largest entry}\label{the-largest-entry}

WHY is not proved. After the numbered rounds of the main line, 349
scenes of the debate series and ten rounds of the second line, the table
has a decision procedure with certificates, a list of necessary
conditions for a minimal counterexample, and no argument that a legal
input can never be rejected. After scene 349 the chair itself wrote that
it had studied many ways in which permanent accompaniment fails and had
no principle for why it must fail※. The second line\textquotesingle s
last target, an explicit upper bound, was left as an unproved idea when
that line stopped on 2026-12-29※.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§5 How many errors each layer
caught}\label{how-many-errors-each-layer-caught}

\emph{Tag: the eight layers, their definitions and the counting rules
are {[}added by this paper{]}. The layers and rules 1 to 13 were fixed
on 2027-01-02※, before any counting. Rules R14 to R22 were added after
the first count and are marked so (§5.4).}

The drafting seat is a participant and did not count. The figures are
filled from two ledgers (rule 11).

\subsubsection{5.1 The eight layers, frozen before
counting}\label{the-eight-layers-frozen-before-counting}

The layers follow the duties of §3.2, with the author\textquotesingle s
own checking and the review groups added.

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.0331}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1303}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1924}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1569}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.4774}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Layer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What it reads
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Held by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What counts as a catch
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 & \hspace{0pt}Author self-check & \hspace{0pt}Its own
draft, before delivery & \hspace{0pt}The author seat of the item &
\hspace{0pt}An error in the author\textquotesingle s own draft that the
author found and put on record in the delivered item or its notes.
Errors the author fixed without a trace cannot be counted \\ \addlinespace[0.9em]
\hspace{0pt}2 & \hspace{0pt}Refuter & \hspace{0pt}The argument as
written, after delivery & \hspace{0pt}A02 Opus; any seat answering a
refutation card & \hspace{0pt}A counterexample, an overclaim or a
circular step, reported before sign-off \\ \addlinespace[0.9em]
\hspace{0pt}3 & \hspace{0pt}Sign-off & \hspace{0pt}The Lean statement
and the request for a ruling & \hspace{0pt}A00 throughout; A00-R from
2026-12-27※ & \hspace{0pt}A mismatch between what is claimed and what
the formal statement or the derivation gives, found while ruling \\ \addlinespace[0.9em]
\hspace{0pt}4 & \hspace{0pt}Non-author recompile & \hspace{0pt}The
delivered files, rebuilt from a clean directory & \hspace{0pt}A03
Hesper; A08 Puck & \hspace{0pt}A file that does not build as delivered,
a hash that does not match, \texttt{sorryAx} or another escape hatch in
the output \\ \addlinespace[0.9em]
\hspace{0pt}5 & \hspace{0pt}Lean & \hspace{0pt}The formal text &
\hspace{0pt}The compiler and the axiom audit & \hspace{0pt}A statement
or proof that the compiler rejected, where the rejection showed that the
statement had been written wrongly \\ \addlinespace[0.9em]
\hspace{0pt}6 & \hspace{0pt}Review groups & \hspace{0pt}A text before
release & \hspace{0pt}The seats of both review groups & \hspace{0pt}Any
defect found in review before release: references, placeholders,
internal code names, overclaiming, a mathematical statement \\ \addlinespace[0.9em]
\hspace{0pt}7 & \hspace{0pt}Courier & \hspace{0pt}A card or reply in
transit & \hspace{0pt}A08 Puck; the receiver & \hspace{0pt}A damaged,
truncated, duplicated or misrouted item, found by hash prefix or by
comparing first and last lines \\ \addlinespace[0.9em]
\hspace{0pt}8 & \hspace{0pt}Attribution and scope & \hspace{0pt}Who is
said to have written what, and what a text says it is & \hspace{0pt}The
host & \hspace{0pt}A wrong attribution, a wrong seat label, or a wrong
statement of what a text is \\
\end{longtable}

\endgroup

Layer 8 was called "human" in an early outline of this paper. The host
does not check mathematics. What she caught were errors of attribution
and of scope, so the layer is named for that and is not added to the
mathematical layers.

\subsubsection{5.2 Rules fixed before
counting}\label{rules-fixed-before-counting}

\emph{These rules were revised on 2027-01-02※, after the refuter
seat\textquotesingle s review of an earlier draft and before any
counting.}

\textbf{Scope, period and unit.}

\begin{itemize}
\tightlist
\item
  \textbf{S1. Two scopes.} The missing-record rate (§5.3) covers every
  cited event, of PT-008 and of PT-019 alike, and marks which events
  belong to PT-008. The layer table (§5.4) covers PT-019 only.
\item
  \textbf{S2. When PT-019 began.} PT-019 began on 2026-12-07※: its
  archive repository was created and its first worklist filed that day,
  and the card of its first meeting went out at 17:39 +08 (commit
  history of the archive). The date 2026-10-03 is the day the written
  rules were adopted for PT004 and every later table; it is not the
  start of PT-019.
\item
  \textbf{S3. Effective counting period.} A checksum list for every
  round was required from 2026-12-11※ (§3.3). The effective counting
  period is therefore essentially from 2026-12-11※. Deliveries of
  2026-12-07 to 2026-12-10 are counted, but most of them carry no hash
  (rule 7).
\item
  \textbf{S4. Cited event.} A cited event is a row of Appendix E. The
  closing row "each other row of §7.2 and §7.3" and the paragraph of
  further events are not cited events.
\end{itemize}

\textbf{Rules.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{One error.} A statement delivered with the status TEST or
  higher, or delivered in a factual voice, that was later overturned or
  shown to over-claim. The same wrong statement repeated in several
  files of one delivery is one error. An IDEA, or a statement delivered
  as open to refutation, that was later refuted is not an error. It is
  recorded in a separate column, "rejected ideas", and never counted as
  a catch.
\item
  \textbf{First catch.} Each error has exactly one first-catch layer:
  the layer that put it on record first.
\item
  \textbf{Catches in the same round.} When two seats or two layers catch
  the same error in the same round, the earlier timestamp of the card
  reply decides. If the timestamps are equal, the catch goes to the
  layer that was first assigned the work, and the entry is marked "tie".
  Every catch is also marked either "caught independently" or "seen
  after being told".
\item
  \textbf{Let through.} A layer let an error through if the item passed
  that layer before the first catch and the layer did not record the
  error. One error gives one "let through" to each such layer and none
  to the first-catch layer. Errors nobody has found are in no count, so
  this column is a lower bound.
\item
  \textbf{Re-catch.} A layer after the first catch that finds the same
  error again, without having been told. Re-catches are recorded apart
  and added to no total.
\item
  \textbf{Errors made by the layer\textquotesingle s holders.} For each
  layer, the number of errors in deliveries made by the seats that hold
  that layer, whichever layer caught them. A layer that catches many
  errors and also makes many is shown as both.
\item
  \textbf{Exposure.} For each layer, the number of delivered items that
  passed through it in the period. A delivery without a hash is not
  dropped: it is counted in a separate column, "unhashed deliveries".
  For the sign-off layer, exposure is split at 2026-12-27※: before that
  date the chair ruled alone; from that date A00-R ruled as well. The
  1,238 historical sign-offs (§4.6) are not deliveries of the sign-off
  layer and are not counted.
\item
  \textbf{Merge key.} Two reports describe the same error only if they
  name the same delivery, by its identifier, and the same statement or
  step within it. Both counters publish their merge decisions. A merge
  on which they disagree is not made: both entries stay, and the pair is
  listed among the disagreements.
\item
  \textbf{Layers that cannot be counted.} Errors an author fixed without
  leaving a trace (layer 1), and handovers the courier kept only in
  e-mail (layer 7), cannot be counted from the originals. For these the
  table says "not countable", with an estimated share and how it was
  estimated. It never says 0.
\item
  \textbf{Missing records first.} Before any count, report the share of
  cited events (S4) whose original, a card or a file with its hash,
  cannot be found.
\item
  \textbf{Two counters, one body of material.} Hesper counts from the
  originals. Kimi, a seat working in a web interface that cannot read
  the private archive, the working logs or the mailbox directly,
  receives these rules and the same material, without
  Hesper\textquotesingle s ledger. Kimi\textquotesingle s ledger is
  therefore an independent re-check of the same material, not an
  independent count. Both ledgers are published, with a list of the
  items on which they differ.
\item
  \textbf{Two stated conflicts.} Hesper holds layer 4 and keeps the
  archive. Kimi is a member of layer 6. Each counter therefore counts
  one layer it belongs to. The other counter\textquotesingle s figure
  for that layer is shown beside it.
\item
  \textbf{What an outsider can check.} Only the originals of events
  discussed in this paper are released (§0). A count that rests on other
  records is marked "not checkable from the release".
\end{enumerate}

\subsubsection{5.3 Missing-record rate}\label{missing-record-rate}

The cited events are the 23 rows of Appendix E (S4). They are numbered
E01 to E23 here, in the order of those rows. Three of them belong to
PT-008 (E10, E14, E21).

An event counts as found only if a card, or a file with its hash, exists
for every part of it. An original that has been located but not yet
exported counts as not found.

Hesper\textquotesingle s count: for 10 of the 23 events the original
could not be found (E10, E11, E12, E13, E14, E15, E19, E20, E21, E23).
Rate: 10/23 = 43.5 \%. By project: PT-008 3/3; PT-019 7/20 = 35.0 \%.
E12 has two parts; only its author-line part is missing, and the whole
event is counted as missing. E15 is the figure of 1,238 earlier
sign-offs. The sign-off letters give only the increment of each batch,
and later documents repeat the running total. There is no itemised list,
so the event is counted as missing. An earlier draft of this paper
counted it as found. The change is a correction of the count, not an
effect of the rules added later.

After the count was frozen, two more originals were exported and
confirmed: E20 (the FB-10 delivery of 2026-12-29, confirmed by its
author on 2027-01-02) and E23 (the directive of 2026-12-16, exported on
2027-01-02). With them, 8 of 23 events lack an original: 34.8 \% (PT-019
5/20 = 25.0 \%). The frozen figure of 10/23 is kept above because it is
the one both counters worked from; no figure of §5.4 depends on it.

\textbf{Post-freeze note (version 1.3).} The full-text check of
2027-01-02 found that the public outcomes of two PT-008 events are on
record. The citation-only revision of E10 is v1.2 of {[}23{]}
(2026-12-28, doi:10.5281/zenodo.25703905), which says it was made at the
Hexagon moderator\textquotesingle s request. The correction of E21 is
v1.1 of {[}23{]} (2026-12-17, doi:10.5281/zenodo.25310792). The internal
originals, the request itself and the correction files, are still not
found. Both events therefore stay counted as missing, and no figure of
this section changes. Whether a public version should count as the
original of an event is not re-decided here, because the figures are
frozen.

The re-checking counter (rule 11) finds 9 of 23 = 39.1 \%. Its nine are
Hesper\textquotesingle s ten without E12, which it counts as found. It
could not split the events by project, because the material did not say
which rows belong to PT-008.

\subsubsection{5.4 The table}\label{the-table}

\emph{Rules R14 to R22 were {[}added after first count, 2027-01-02※{]}:
both ledgers existed before they were written. Both counters
re-classified their first-count entries under R14 to R22 without
re-reading the material. The recount is therefore a second sorting of
the first count, not a second count. Only Hesper recounted exposure in
the unit of R19; Kimi left that column open. For R16, Kimi gave only "at
least 1 (B30)" in layer 2 and left the other cells open. One figure
comes from a new check: the re-catch of layer 2 in
Hesper\textquotesingle s table. The tables below report the recount. The
first-count figures (rules 1 to 13) are given beside each total and in
the ledger files released with this paper, which are the annex referred
to below. Neither set replaces the other.}

The rules added after the first count (summary; full text released with
the ledgers):

\begin{itemize}
\tightlist
\item
  \textbf{R14.} A reviewer\textquotesingle s reply is a delivery. Its
  errors are made by the layer the reply served, and are first caught by
  whichever layer actually caught them.
\item
  \textbf{R15.} A statement that falls without further argument once a
  root statement is withdrawn is "derived" and is listed apart, not as
  an error.
\item
  \textbf{R16.} A layer let an error through only if the kind of wrong
  statement lies within that layer\textquotesingle s "What it reads"
  column (§5.1). The literal count of rule 4 goes to an annex.
\item
  \textbf{R17.} A catch made by a seat outside its
  layer\textquotesingle s function (for example A03 checking
  mathematics) is recorded as "caught outside function" and is not added
  to the seat\textquotesingle s layer.
\item
  \textbf{R18.} A rejected idea belongs to the layer that rejected it.
\item
  \textbf{R19.} One exposure unit: one seat\textquotesingle s replies or
  deliveries within a round. The old units go to an annex.
\item
  \textbf{R20.} Two ledger entries match only with the same delivery
  identifier and the same statement or step. No match is made by
  judgement.
\item
  \textbf{R21.} A bare TEST endorsement of another
  seat\textquotesingle s wrong statement is not a new error.
\item
  \textbf{R22.} Each difference between the ledgers is given one cause:
  not read; same delivery read at different depth; rule-1 threshold;
  layer assignment; merge. A sixth cause, evidence level (the item rests
  on a secondary record only), was added after the first classification
  {[}added after first count, 2027-01-02※{]}.
\end{itemize}

How to read both tables:

\begin{itemize}
\tightlist
\item
  \textbf{Columns cover different ground.} Items handled are counted
  mechanically over the whole archive. Catches, let-throughs, errors
  made and rejected ideas come from a systematic sample of 10 of the 287
  rounds with seat replies plus the cited events. Of
  Hesper\textquotesingle s 35 errors, 31 come from the cited events and
  4 from the sample (ideas: 3 and 5), so the table is mostly a
  tabulation of the events this paper chose to discuss. Layers 6 and 8
  are a full count of the texts that went to a review group and of the
  four public versions. In Hesper\textquotesingle s table no figure in
  columns 4 to 9 may be divided by a figure in column 3.
  Kimi\textquotesingle s table has no exposure column. In neither table
  may a figure be extended to the whole archive.
\item
  \textbf{"Lower bound" has two reasons.} An error nobody has found is
  in no count (§1.4). Rounds outside the sample were not read.
\item
  \textbf{"Errors made" cannot be added across layers.} In
  Hesper\textquotesingle s table the column is counted by seat (rule 6),
  in the recount as in the first count. The count by role that R14 asks
  for is given under that table. A seat holding several layers appears
  under each. In Hesper\textquotesingle s table the eight errors of
  layer 2 and the eight of layer 6 are the same eight, and layer
  3\textquotesingle s 22 are all writing errors of A00 as author;
  A00-R\textquotesingle s sign-off errors are 0.
\end{itemize}

Every figure in both tables rests on the private archive, or on material
drawn from it for the second counter, and is not checkable from the
release (rule 13), except where the event is one released in Appendix E.
This sentence is that mark for both tables.

\textbf{Hesper\textquotesingle s recount (A03).} 35 errors (first count:
36), 1 derived, 8 rejected ideas (8).

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0235}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0584}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1250}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0850}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0675}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0850}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0546}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0833}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0675}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.3403}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Layer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Items handled, in the unit of R19 (hashed / unhashed)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
First catches (independent / after being told)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Caught outside function
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Let through within the layer\textquotesingle s reading (lower bound)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Re-catches
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Errors made by this layer\textquotesingle s holders (not additive)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Rejected ideas (by rejecting layer)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
One event that shows the layer at work
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 & \hspace{0pt}Author self-check & \hspace{0pt}437 / 329 &
\hspace{0pt}0 / 0; fixes without a trace: not countable (no basis for an
estimate) & \hspace{0pt}0 & \hspace{0pt}35 & \hspace{0pt}0 &
\hspace{0pt}34 & \hspace{0pt}4 & \hspace{0pt}A conjecture killed by its
author\textquotesingle s own search before it was sent out (2026-12-29※;
original found after the freeze, not in the counts) \\ \addlinespace[0.9em]
\hspace{0pt}2 & \hspace{0pt}Refuter & \hspace{0pt}159 / 334 &
\hspace{0pt}4 / 0 & \hspace{0pt}1 & \hspace{0pt}3 & \hspace{0pt}1 &
\hspace{0pt}8 & \hspace{0pt}2 & \hspace{0pt}The twelve-runner table
third″ (§4.2) \\ \addlinespace[0.9em]
\hspace{0pt}3 & \hspace{0pt}Sign-off & \hspace{0pt}before 2026-12-27: 44
/ 13; from 2026-12-27: 30 / 3 & \hspace{0pt}7 / 0 & \hspace{0pt}0 &
\hspace{0pt}1 & \hspace{0pt}0 & \hspace{0pt}22 (A00 as author 22; A00-R
sign-off 0) & \hspace{0pt}1 & \hspace{0pt}The FB-9 wiring error, found
by reading the Lean statement (§4.3) \\ \addlinespace[0.9em]
\hspace{0pt}4 & \hspace{0pt}Non-author recompile & \hspace{0pt}44 / 132
& \hspace{0pt}5 / 0 & \hspace{0pt}3 & \hspace{0pt}0 (1 if a Lean comment
counts as formal text) & \hspace{0pt}0 & \hspace{0pt}2 & \hspace{0pt}0 &
\hspace{0pt}Build reports that showed \texttt{sorryAx} in delivered
files※ \\ \addlinespace[0.9em]
\hspace{0pt}5 & \hspace{0pt}Lean & \hspace{0pt}75 / 23 & \hspace{0pt}0 /
0 & \hspace{0pt}0 & \hspace{0pt}0 (1, as for layer 4) & \hspace{0pt}0 &
\hspace{0pt}does not apply & \hspace{0pt}0 & \hspace{0pt}In the sampled
rounds and the cited events, no compile failure showed a wrongly written
statement; those found were proof-step or package failures (KEY-18 to
KEY-20 line 49; the CUT packages of 2026-12-26) \\ \addlinespace[0.9em]
\hspace{0pt}6 & \hspace{0pt}Review groups & \hspace{0pt}0 / 8 &
\hspace{0pt}13 / 0 & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}8 & \hspace{0pt}0 & \hspace{0pt}The first
group\textquotesingle s ruling on the unchecked reference list (§4.4);
the second group\textquotesingle s release-day findings (§4.7) \\ \addlinespace[0.9em]
\hspace{0pt}7 & \hspace{0pt}Courier & \hspace{0pt}20 / 45; handovers
kept outside the archive (e-mail, Hark chat, the
courier\textquotesingle s own computer): not countable (about 86 \% of
via-courier folders hold no transit record) & \hspace{0pt}0 / 0 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}On 2026-12-30 (16:07 +08) the courier
reported that a standalone copy of a PDF sent with a reply of A00-R did
not match the checksum list of that delivery; the copy inside the
archive was taken as the original※ (per working log; not in the
counts) \\ \addlinespace[0.9em]
\hspace{0pt}8 & \hspace{0pt}Attribution and scope & \hspace{0pt}4 / 0 &
\hspace{0pt}2 / 0 & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}The wrong seat label in the
contribution table (§4.5) \\
\end{longtable}

\endgroup

Notes on Hesper\textquotesingle s table:

\begin{itemize}
\tightlist
\item
  \textbf{Caught outside function.} A03 caught a
  reviewer\textquotesingle s miscalculation (R67), a
  reviewer\textquotesingle s misreading (AB349) and wrong pages in a
  reference of the PT-019 preprint (corrected in its v1.2);
  Sol\textquotesingle s collection line caught a wrong run total (Q141).
  One rejected idea (E08) was refuted by A03 outside its function.
\item
  \textbf{Derived.} The derived item is the abstract of draft v0.1 of
  the PT-019 preprint, which falls with the
  author\textquotesingle s-note box of the same draft.
\item
  \textbf{Re-catch.} The re-catch is Fable\textquotesingle s flag of the
  R66 card, made without having seen the chair\textquotesingle s final
  ruling. That ruling carries the stamp 09:40 +08 on 2026-12-22※. The
  flag has no time of its own in the archive. Fable\textquotesingle s
  own record places it between 09:38 and 09:53 +08, the arrival of the
  seat package it answered and of the acknowledgement※; that interval
  contains 09:40, so the order of the flag and the final ruling is
  undetermined. On the timestamps available, the first catch stays with
  layer 3. Whether the chair had been told first is OPEN.
\item
  \textbf{Unit of column 3.} The unit of column 3 is one
  seat\textquotesingle s replies or deliveries within one round (R19).
  For layer 6 it is one review reply, and for layer 8 one check by the
  host for each released version. Those two rows are not comparable with
  the others.
\item
  \textbf{Literal let-through.} The literal let-through counts of rule 4
  (first count: L1 36, L2 3, L3 1, L4 22, L5 22, L7 2, L8 1) are in the
  annex.
\item
  \textbf{Errors made, by role.} Under R14, errors made by role add up:
  28 in author deliveries, 6 in review replies, 1 with its maker not
  established.
\item
  \textbf{Rulings of layer 3.} Of the seven first catches of layer 3,
  three are A00-R\textquotesingle s and four are rulings by the chair
  alone; all four of the chair\textquotesingle s are dated before
  2026-12-27※. Of the 33 ruling units of layer 3 from 2026-12-27※, 32
  are A00-R\textquotesingle s and one is the chair\textquotesingle s
  (§4.8; in the old unit, 67 of 68).
\end{itemize}

\textbf{Kimi\textquotesingle s recount (A04; rule 11: a re-check of the
same material, without Hesper\textquotesingle s ledger).} 62 root errors
(first count: 65), 2 derived, 23 rejected ideas (23), one error and one
idea resting on a secondary record only. Kimi did not recount exposure
in the R19 unit, because that needs a reply-by-reply inventory it could
not make from the material; its old round-level proxies are in the
annex.

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.0660}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1642}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1900}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1900}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1900}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1900}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Layer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
First catches (independent / after being told)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Let through within the layer\textquotesingle s reading (lower bound)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Errors made by this layer\textquotesingle s holders (not additive)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Rejected ideas (by rejecting layer)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 & \hspace{0pt}Author self-check & \hspace{0pt}0 / 0 &
\hspace{0pt}left open & \hspace{0pt}37 (1 secondary) & \hspace{0pt}7 (1
secondary) \\ \addlinespace[0.9em]
\hspace{0pt}2 & \hspace{0pt}Refuter & \hspace{0pt}10 / 0 &
\hspace{0pt}at least 1 & \hspace{0pt}25 & \hspace{0pt}8 \\ \addlinespace[0.9em]
\hspace{0pt}3 & \hspace{0pt}Sign-off & \hspace{0pt}26 / 0 &
\hspace{0pt}left open & \hspace{0pt}11 & \hspace{0pt}6 \\ \addlinespace[0.9em]
\hspace{0pt}4 & \hspace{0pt}Non-author recompile & \hspace{0pt}6 / 0 &
\hspace{0pt}left open & \hspace{0pt}5 (and 1 secondary) &
\hspace{0pt}0 \\ \addlinespace[0.9em]
\hspace{0pt}5 & \hspace{0pt}Lean & \hspace{0pt}0 / 0 & \hspace{0pt}0 in
its ledger & \hspace{0pt}does not apply & \hspace{0pt}0 \\ \addlinespace[0.9em]
\hspace{0pt}6 & \hspace{0pt}Review groups & \hspace{0pt}8 / 0 &
\hspace{0pt}left open & \hspace{0pt}1 & \hspace{0pt}0 \\ \addlinespace[0.9em]
\hspace{0pt}7 & \hspace{0pt}Courier & \hspace{0pt}1 / 0 (and 1
secondary) & \hspace{0pt}0 in its ledger & \hspace{0pt}1 secondary &
\hspace{0pt}0 \\ \addlinespace[0.9em]
\hspace{0pt}8 & \hspace{0pt}Attribution and scope & \hspace{0pt}1 / 0 &
\hspace{0pt}left open & \hspace{0pt}9 & \hspace{0pt}0 \\
\end{longtable}

\endgroup

"Left open" stands for Kimi\textquotesingle s own mark, GAP: it could
not establish the figure from the material it had. It is not the "not
countable" of rule 9, which comes with an estimated share. Kimi records
8 catches outside function (4 by A03, 4 by the collection line), 2 ideas
rejected outside function, and 1 error whose first-catch layer and
independence remain unknown. Its totals check: 52 + 1 secondary + 8 + 1
= 62. Kimi\textquotesingle s layer-8 "errors made" are nine errors in
the texts of the PT-019 preprint. Seven are in the drafts that went to
the review groups (B01 and B02 in v0.1; B03 and B05 to B08 in v0.2) and
two are in released versions (B09 in v1.0, B12 in v1.2).
Kimi\textquotesingle s reply lists them under layer 8 and gives no
reason for assigning them to the host. Hesper assigns the same errors to
the author seat, A00. The cell is therefore not a count of errors the
host wrote.

Rule 12: Hesper holds layer 4 and counts 5 first catches there (first
count 8, of which 3 are now outside function); Kimi counts 6. Kimi is a
member of layer 6 and counts 8 there; Hesper counts 13.

\subsubsection{5.5 Where the two ledgers
differ}\label{where-the-two-ledgers-differ}

\emph{Rule sets in this section: "rules 1 to 13" are the rules fixed
before the first count; "recount rules" are rules 1 to 13 with R14 to
R22. Every figure below names the set it is counted under.}

Under rules 1 to 13, with rule 8 applied strictly (R20), the union of
the two ledgers holds 73 errors. In the union, a disputed merge counts
as one item. 15 are the same error, merged the same way, with the same
first-catch layer; the ledgers differ on 58 of 73 (rules 1 to 13). (An
earlier draft of this paper reported 16 of 72: one pair, from two
different deliveries, had been matched by judgement, which rule 8 does
not allow.)

Under the recount rules, the union holds 70 root errors; 18 agree and 52
differ (recount rules). The 70 are the 73 less one item Hesper now lists
as derived (X16-9) and two Kimi no longer lists as root errors (B04,
derived; B11, a bare endorsement under R21). The 18 are the 15, two
catches that both counters now record outside function (X01/B20 and
X24/B53), and one merge dispute resolved by R15, because Kimi now lists
B24 as derived from B23 (AB315 scenes 317 to 319; first catch layer 2 in
both). The 52 are two layer disagreements, three merge disputes, 11
items only Hesper lists and 36 only Kimi lists. Each item is listed in
the comparison file for the recount rules. Two items that
Hesper\textquotesingle s recount notes record as seen are kept out of
its totals: the R66 Qwen reply (Kimi\textquotesingle s B42) and the
truncated R66 Kimi reply (Kimi\textquotesingle s B45), a transit defect
that arose at Hesper\textquotesingle s own filing step. Had Hesper
counted B42, its recount would hold 36 errors and the agreements would
be 19 of 70 (both ledgers record it as a first catch of layer 3). Had it
counted B42 and B45, it would hold 37, and the agreements would be 20 of
70 (B45 a first catch of layer 7 in both). Both omissions are
Hesper\textquotesingle s, and both lower the agreement figure rather
than raise it.

Hesper\textquotesingle s cause for each difference (R22). Under rules 1
to 13: same delivery read at different depth 31; rule-1 threshold 11;
merge 6; not read 5; layer assignment 4; evidence level (secondary
record) 1. Under the recount rules: depth 30; threshold 10; not read 5;
merge 4; layer assignment 2; evidence level 1. Three causes were
re-classed after an earlier draft. Hesper\textquotesingle s X22 had been
put down as not read; its source, a ruling file of round R49, was in the
material Kimi received and is the file Kimi\textquotesingle s own B61 is
read from, so the cause is depth. Kimi\textquotesingle s B45, a reply
that reached the archive truncated, had been put down as a threshold
difference; both ledgers count build defects as errors under rule 1, so
a transit defect is one too, and Hesper read the delivery and did not
list it, so the cause is depth. The truncation happened when Hesper
filed the reply, so Hesper is classifying its own step (rule 12).
Kimi\textquotesingle s B52 rests on a secondary record only and is given
its own class, evidence level; so is one of Kimi\textquotesingle s
rejected ideas for the same reason. This class is not among the five
that R22 names. It was added when the causes were reviewed.

These causes are Hesper\textquotesingle s classification. At the freeze,
Kimi had not yet given its own cause column, because it had not seen
Hesper\textquotesingle s ledger (its causes, given afterwards, are
reported below). Of the 30 differences put down to depth under the
recount rules, 28 are items only Kimi lists, so the class mostly records
how shallowly Hesper read, and Hesper is classifying its own reading
(rule 12). In Hesper\textquotesingle s classification, material that one
counter did not read accounts for 5 of the 58 differences (rules 1 to
13) and 5 of the 52 (recount rules). At the freeze, before Kimi had
given its causes, this was one counter\textquotesingle s view, not a
finding about what drives the differences (Kimi\textquotesingle s
causes, given afterwards, are reported below). Most differences in that
view come from two counters reading the same deliveries differently: how
deep each read them, and where each drew rule 1\textquotesingle s line
between an error and a gap in a draft. Two of the four layer
disagreements of the first comparison were about where a catch outside a
seat\textquotesingle s function belongs, and R17 settles them. The other
two stay open. For the AB349 misreading, Hesper records a catch by A03
outside its function and Kimi a first catch of layer 2. For the R48-S
counterexample, Hesper records a ruling by the chair and Kimi a catch by
A03 outside its function.

Rejected ideas. Under rules 1 to 13, with rule 8 applied strictly: of 27
in the union, 4 are in both ledgers and 23 differ. Under the recount
rules, where each idea goes to the layer that rejected it (R18), the
figures are the same, 27, 4 and 23: the four shared ideas have the same
rejecting layer in both ledgers (three in layers 1 and 2, one rejected
outside function by A03). Hesper\textquotesingle s causes for the 23,
under both rule sets: not read 9; depth 9; merge 4; evidence level 1.
The four put down to merge are two pairs. In each pair the two ledgers
name what is probably one idea under two document identifiers and, under
the recount rules, give it the same rejecting layer. Rule 8 does not
allow such a match, so the 27 may count two ideas twice. (An earlier
draft of this paper matched them by judgement and reported 6 of 25.)

\textbf{What this means for claim three (§1.4).} Claim three said that
interceptions can be counted, as lower bounds. This section shows less
than that. Two counters, given the same rules and the same material,
agreed fully on 15 of 73 errors under the rules fixed before counting
(rules 1 to 13), and on 18 of 70 under the recount rules (rules 1 to 13
with R14 to R22, added afterwards). The figures of §5.4 are each
counter\textquotesingle s reading of the record. They are not a
measurement of how well a layer works, and neither table should be
quoted without the name of its counter. A count someone else can repeat
needs the depth of reading and the threshold of rule 1 fixed in advance,
with worked examples.

Evidence for this section: the two count ledgers, each under both rule
sets (HAI-COUNT-hesper-v08, and Kimi\textquotesingle s two replies,
HAI-COUNT-Kimi-reply and HAI-COUNT-Kimi-v08-reply);
Kimi\textquotesingle s third reply, its own cause for each difference,
given after the freeze (HAI-Kimi-R22-causes.md, 93c2b523\ldots\allowbreak{}8f7aa1aa,
the copy prepared for release with the session address line removed; as
received, 78886f7a\ldots \allowbreak{}cae424e1); the itemised lists of differences
with Hesper\textquotesingle s causes, one under rules 1 to 13
(HAI-COUNT-compare-v09-oldrules) and one under the recount rules
(HAI-COUNT-compare-v09-newrules); the rules added after the first count
(HAI-COUNT-rules-v08-addendum) and Hesper\textquotesingle s recount
notes (RECOUNT-NOTES.md, 5e166d37\ldots\allowbreak{}9b24a095, the copy prepared for
release with one local path removed; as kept, f82e3afa\ldots\allowbreak{}4781fa1f);
the \texttt{sorryAx} reports※; the non-author rebuild records※; the
review items of both review groups; the sign-off letters of A00-R.

\textbf{Kimi\textquotesingle s own causes (added after the freeze;
source: Kimi\textquotesingle s third reply, listed in the evidence
above).} After the classification was frozen, Kimi was given
Hesper\textquotesingle s ledger and the itemised comparison for the
recount rules and asked to assign its own cause to each of the 75
differing rows (52 errors, 23 ideas) without using
Hesper\textquotesingle s cause column. Its totals: same delivery read at
different depth 37; not read 14; rule-1 threshold 9; merge 8; layer
assignment 2; evidence level 2; and 3 rows it treats as ledger or
pairing corrections rather than causes. Its cause matches
Hesper\textquotesingle s on 69 of the 75 rows. Of the six it differs on,
it reads two items Hesper marked threshold or not read as depth (X17-b,
B12), one as not read (I05), holds that B42 is an agreement Hesper
failed to enter (stated above), and holds that I04 and KI11 are one idea
and should be paired (ideas would then be 26 in the union, 5 agreeing).
The frozen figures are not changed. In both counters\textquotesingle{}
classifications, depth of reading is the largest cause and not reading
the material is a minority.

\textbf{Frozen files.} The classification in this section is frozen at
the following files; any later change is a new version with a change
note. HAI-COUNT-hesper-v08.tsv 9470ec89\ldots \allowbreak{}c1bf6888;
HAI-COUNT-Kimi-reply.md 5b86ad6a\ldots\allowbreak{}2fc8027d;
HAI-COUNT-Kimi-v08-reply.md fc325ef4\ldots\allowbreak{}52ecde09;
HAI-COUNT-compare-v09-oldrules.tsv 7ad9b6d3\ldots\allowbreak{}8e62b986;
HAI-COUNT-compare-v09-newrules.tsv 527400dc\ldots\allowbreak{}31310e20;
HAI-COUNT-rules-v08-addendum.md 34cb08ad\ldots \allowbreak{}c453b1b1 (SHA-256, first
and last eight hex digits; full values in the release manifest).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§6 What worked (kept shorter than
§4)}\label{what-worked-kept-shorter-than-4}

\begin{itemize}
\tightlist
\item
  \textbf{A decision procedure and two kinds of certificate were
  published with the status still OPEN.} The PT-019 preprint gives a
  procedure that returns either a time with an integer certificate or a
  certificate of rejection, 676 cases with Lean-checked certificates※,
  and a control table with one extra row, where rejection really occurs,
  to show that the checker works in both directions※. The status box
  says that rejection of a legal input has not been ruled out.
\item
  \textbf{Counterexamples became the regression set.} The hard tables
  built by the refuter seat are rerun against every new rule. Any
  argument that claims a contradiction must also be shown to fail on the
  control table, where no contradiction exists.
\item
  \textbf{A public correction, with the old version kept.} Version 1.1
  of the PT-008 preprint (2026-12-17) corrected an earlier lemma (Lemma
  4.1b) and disclosed a recursion error in a program, with the input
  that triggers it; the earlier version stays available on the same
  record {[}23{]}.
\item
  \textbf{Unfinished work stayed on the books as unfinished.} On
  2026-12-23※ a non-author seat rebuilt another seat\textquotesingle s
  Lean branch from nothing and reproduced the same hashes. The 24
  \texttt{sorry} in it were booked as GAP and were not counted as
  proved※ {[}original not found{]}.
\end{itemize}

Evidence for this section: the 676 cases and the control table in the
PT-019 release※; the difference files between versions※.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§7 The decision log: proposed, approved, carried
out}\label{the-decision-log-proposed-approved-carried-out}

\subsubsection{7.1 How to read it}\label{how-to-read-it}

Each row is one decision. The proposer, the approver and the executor
are in separate columns, in §7.2 and in §7.3 alike. Where the
seats\textquotesingle{} accounts give different dates, all of them are
shown. A proposer shown only as ※ means the record has to be consulted.
A proposer\textquotesingle s name followed by ※ is the drafting
seat\textquotesingle s reading and has to be checked against the record.
"What an AI host would have done" appears only in §7.4 and is
speculation by the seats.

\subsubsection{7.2 Decisions taken by the
host}\label{decisions-taken-by-the-host}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1340}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2551}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1563}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1228}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1563}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1656}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Date※
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Decision
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proposed by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Approved by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Carried out by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Consequence and cost
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}2026-10-03※ & \hspace{0pt}Written rules for every proof
table (Proof Table Rules v0.5, and v0.5.1 the same day). Among them:
answer separately first; nothing is deleted; structure before brute
force; a ladder of evidence with Lean and a rerun on a second machine;
no one rules on mathematics & \hspace{0pt}Opus, chair at the time, put
the text forward; four seats reviewed it; Puck proposed the testing
seats※ & \hspace{0pt}Tuzi※ & \hspace{0pt}All seats, from table PT004 on
& \hspace{0pt}The controls of §3 start here and not in December. Later
practice left two of these rules behind (§4.8) \\ \addlinespace[0.9em]
\hspace{0pt}2026-10-18※ & \hspace{0pt}Posting to the wall, changing the
ledger and promoting an item to PROVED are the chair\textquotesingle s
job, not the host\textquotesingle s & \hspace{0pt}Tuzi※ &
\hspace{0pt}Tuzi & \hspace{0pt}AI chair, item by item (§7.3) &
\hspace{0pt}The host does not judge truth. Promotions are the AI
chair\textquotesingle s acts. This leaves behind the written rule that
no one rules on mathematics (R10, §4.8) \\ \addlinespace[0.9em]
\hspace{0pt}2026-10-25※ & \hspace{0pt}Web search off for the mathematics
of PT-008. The same rule was in force in PT-019 by 2026-12-16※ at the
latest, since the footer of the directive of that day carries it; its
first day there is to be taken from the record※ & \hspace{0pt}Tuzi※ &
\hspace{0pt}Tuzi & \hspace{0pt}All seats & \hspace{0pt}The table can say
its derivations are its own. Cost: §4.4 \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-07※ & \hspace{0pt}A technical chair, independent
seats and checking of records & \hspace{0pt}※ & \hspace{0pt}Tuzi &
\hspace{0pt}All seats & \hspace{0pt}Work no longer rests on one
model\textquotesingle s judgement \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-16※ & \hspace{0pt}The host\textquotesingle s written
directive to all seats, in force from that day: no more suggestions to
seek verification by humans; final proofs in Lean; the work concentrates
on TF-N. It followed an outside expert\textquotesingle s declining to
review. The reason she wrote: many people use AI without saying so, and
in that setting a demand that the work be verified by humans is unfair
to the team; the team says openly what it does, and will prove its work
in a public, checkable way. Source: the directive itself. The original
directive was exported and archived on 2027-01-02, after the count was
frozen. Appendix E, item E23, records its original checksum and the two
redactions made for release & \hspace{0pt}Tuzi & \hspace{0pt}Tuzi &
\hspace{0pt}Hesper (compilation) & \hspace{0pt}Lean is the only judge of
proofs. Fidelity rests on seats reviewing seats. The preprints must say
"not externally peer reviewed" \\ \addlinespace[0.9em]
\hspace{0pt}2026-10-03※ as a written rule (R4, "structure over brute
force"); the host\textquotesingle s own phrase is later and undated※ &
\hspace{0pt}"Winning by brute-force computation is no victory": look for
readable constructions before enumeration & \hspace{0pt}The rule: see
the first row. The phrase: Tuzi※ & \hspace{0pt}Tuzi & \hspace{0pt}All
seats & \hspace{0pt}One of the factors behind the goal TF-N, together
with the earlier aim of one formula for all (2026-10-23※) and the change
of question (2026-12-23※). The table did not settle eight runners
itself \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-22※ & \hspace{0pt}A line may be stopped only with a
new mechanism and a statement that can be proved or refuted; "unsolved
for sixty years" is not a reason & \hspace{0pt}Tuzi & \hspace{0pt}Tuzi &
\hspace{0pt}All seats & \hspace{0pt}Seats that report bad news must also
bring a candidate. WHY is still unproved \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-22※ & \hspace{0pt}Hesper took on the eight-runner
Lean work, and Xiaoji offered to take the nine-runner modules. From
KEY-23 onward, Astra wrote the main-line Lean sources and Hesper handled
compilation and replay & \hspace{0pt}※ & \hspace{0pt}Tuzi &
\hspace{0pt}Hesper, Xiaoji; from KEY-23, Astra (sources) and Hesper
(compilation, replay) & \hspace{0pt}Claim one (§1.2) \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-23※ & \hspace{0pt}The terminal specification is
frozen as the one completion target & \hspace{0pt}Hesper (A03) drafted
the specification file. Astra (A00) drafted its companion, with the
named program and the cost offer, and the consent page※ &
\hspace{0pt}Every seat in turn, then Tuzi※ & \hspace{0pt}All seats &
\hspace{0pt}All seats attack the same target. Possible bias toward
routes that are easy to program※ \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-27※ & \hspace{0pt}A separate sign-off seat, Astra-R
& \hspace{0pt}※ & \hspace{0pt}Tuzi ("agreed", in Astra\textquotesingle s
account) & \hspace{0pt}A00-R & \hspace{0pt}A second conversation can
rule PROOF. The chair keeps the right to rule, and the two are of one
vendor\textquotesingle s model family: §4.8 \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-27※ & \hspace{0pt}New division of work; from eight
runners on, no attack on one number of runners at a time. This is a rule
of method for this problem, not a control & \hspace{0pt}Tuzi※ &
\hspace{0pt}Tuzi & \hspace{0pt}Hesper (cards) & \hspace{0pt}From eight
runners onward, work on individual runner counts was to continue only
when it yielded a general lemma. Local results retained their stated
scope. No new "number of runners" to report \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-28※ & \hspace{0pt}A second main line, isolated from
the first; "no need to save quota" & \hspace{0pt}※ (the cards were
issued by Hesper) & \hspace{0pt}Tuzi & \hspace{0pt}Fable (ten rounds) &
\hspace{0pt}Duplicate cost. Two upper-bound conjectures refuted; one
error of the second line found by cross-review \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-29※ & \hspace{0pt}Hesper leads the continuation of
the second line & \hspace{0pt}※ & \hspace{0pt}Tuzi & \hspace{0pt}Hesper
(card with a stop rule); Fable & \hspace{0pt}The line stopped the same
day under the stop rule \\ \addlinespace[0.9em]
\hspace{0pt}2026-12-29 to 12-30※ & \hspace{0pt}Open a line that
concentrates on refuting "permanent accompaniment" & \hspace{0pt}Tuzi &
\hspace{0pt}Tuzi & \hspace{0pt}Astra, in the debate series, to scene 349
& \hspace{0pt}The problem was looked at from the other side. No
principle was found (§4.9) \\ \addlinespace[0.9em]
\hspace{0pt}※ & \hspace{0pt}Reviews in sequence: the first group,
revision, then the second group & \hspace{0pt}※ & \hspace{0pt}Tuzi &
\hspace{0pt}Hesper, Puck & \hspace{0pt}§4.4, §4.7 \\ \addlinespace[0.9em]
\hspace{0pt}2027-01-01※ & \hspace{0pt}Stop the permanent-accompaniment
line and release PT-019 with WHY still OPEN & \hspace{0pt}Astra proposed
scene 350; Tuzi proposed to stop and release & \hspace{0pt}Tuzi &
\hspace{0pt}Hesper, Puck & \hspace{0pt}§7.5 \\ \addlinespace[0.9em]
\hspace{0pt}2027-01-01※ & \hspace{0pt}Release scope for this paper: only
the originals of events discussed; no external papers; no personal data
& \hspace{0pt}Tuzi & \hspace{0pt}Tuzi & \hspace{0pt}Hesper &
\hspace{0pt}§0 item 7 \\
\end{longtable}

\endgroup

\textbf{Idea and implementation, kept apart.} The change of question
from "is there a moment?" to "which moment?", and the Magic Cube with
its rule "use the first formula whose moment passes the check"
(FirstValid), are the host\textquotesingle s ideas. The date of the idea
is to be taken from the earliest original. The earliest one the drafting
seat holds is 2026-12-23※: on that morning she described the idea to
this seat as something she had already told the team, and asked it to
write the definition down. Astra dates her "bringing the original
formula back" to 2026-12-28※. 2026-12-31※ is the date of her written
statement and not of the idea; the refuter seat has corrected its own
earlier entry to say so, and Sol\textquotesingle s entry for that date
records the decision to keep the Magic Cube※. The Lean framework that
implements the idea (round KEY-52※) was written by AI seats. The Magic
Cube also relaxed the host\textquotesingle s own earlier aim of one
formula for every input (2026-10-23※).

\subsubsection{7.3 Decisions taken by the AI
chair}\label{decisions-taken-by-the-ai-chair}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1340}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2344}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1451}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2298}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1005}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1463}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Date※
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Decision
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proposed by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Approved by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Carried out by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Consequence and cost
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}e.g. 2026-11-26※ & \hspace{0pt}Each posting to the wall and
each promotion to PROVED & \hspace{0pt}AI chair※ & \hspace{0pt}AI chair,
under the authority the host delegated on 2026-10-18※ & \hspace{0pt}AI
chair & \hspace{0pt}These are not the host\textquotesingle s acts \\ \addlinespace[0.9em]
\hspace{0pt}until 2026-12-27※ & \hspace{0pt}Each PROOF ruling on the
main line, including rulings on items the chair wrote & \hspace{0pt}A00
& \hspace{0pt}A00 & \hspace{0pt}A00 & \hspace{0pt}Author and judge in
one seat (§4.8) \\ \addlinespace[0.9em]
\hspace{0pt}from 2026-12-27※ & \hspace{0pt}Each PROOF ruling &
\hspace{0pt}The author seat of the item, by submitting it &
\hspace{0pt}A00-R or A00: the cards name both. Among the ruling units
counted from that date, all but one are A00-R\textquotesingle s (§4.8,
§5.4); rulings outside those units were not read item by item &
\hspace{0pt}The seat that ruled & \hspace{0pt}One
vendor\textquotesingle s model family in both seats, and no bar on the
chair ruling an item of its own (§4.8) \\ \addlinespace[0.9em]
\hspace{0pt}throughout & \hspace{0pt}The order in which rules are tried
inside the Magic Cube & \hspace{0pt}A00 & \hspace{0pt}A00 &
\hspace{0pt}A00 & \hspace{0pt}Chair\textquotesingle s remit \\ \addlinespace[0.9em]
\hspace{0pt}throughout & \hspace{0pt}Selection of the main-line research
direction for each numbered round (including R58\textendash{}R62) & \hspace{0pt}A00
or contributing seats, depending on the round & \hspace{0pt}A00, within
the host\textquotesingle s delegated remit & \hspace{0pt}A00 and the
assigned seats & \hspace{0pt}§4.1 \\ \addlinespace[0.9em]
\hspace{0pt}2027-01-01※ & \hspace{0pt}Open scene 350 of the debate
series & \hspace{0pt}A00 & \hspace{0pt}Not approved: the host stopped
the line & \hspace{0pt}nobody & \hspace{0pt}§7.5 \\
\end{longtable}

\endgroup

\emph{Scope of A00-R.} A00-R was authorised to rule on local results
within the agreed acceptance criteria. Major disputes and the final
technical ruling on WHY and TF-N remained with A00. (A00-R handover v1,
section 2.)

\subsubsection{7.4 What the seats think an AI host would have done
(speculation)}\label{what-the-seats-think-an-ai-host-would-have-done-speculation}

These are the seats\textquotesingle{} own guesses. No experiment stands
behind them. The nearest published references for a pipeline with no
human host are {[}17{]}, a fully automated pipeline for machine-learning
research that starts from a human-supplied code template, and, in
mathematics, {[}14a{]}, which reports one paper produced by its agent
without human intervention.

\begin{itemize}
\tightlist
\item
  Several seats say they would have searched the literature first, and
  might then not have started.
\item
  Several say they would have gone on to nine and ten runners by
  computation.
\item
  The drafting seat says it would have stopped or narrowed the goal on
  2026-12-20※.
\item
  Several say they would have waited for the full theorem before
  releasing anything, or would have released without a gate.
\end{itemize}

\subsubsection{7.5 The release of 2027-01-01※, with the criticism and
the reason side by
side}\label{the-release-of-2027-01-01-with-the-criticism-and-the-reason-side-by-side}

\textbf{Criticism.} The decision reversed a stated principle within a
day: a card issued early that morning still said the work would be
released only once TF-N was in hand. The second review group received
v0.2 at 02:26 and the release notice followed at 03:41 (+08)※. In that
round the refuter seat\textquotesingle s review listed one fatal item,
an appendix that still called the text an internal draft, and several
required fixes※; another review from the same group listed five required
fixes. The change log of v1.0, the released version, has a row for most
of these items. (Below, W1-1 to W4-4 are the numbered entries of the
refuter seat\textquotesingle s review, A1 to A8 are the rows of that
change log, and bracketed numbers are references of the PT-019 preprint,
not of this paper.) For the refuter seat\textquotesingle s review: the
"internal draft" wording in the page header and appendix C.5, with the
ORCID and Issues placeholders (W4-1), rows A4 and A5; the abstract
(W1-1), row A2; §2.3 (W1-2), row A3; the caption of Figure B (W1-3) and
the remark in Figure B that results are kept private until they are
striking (W4-2), row A7, which moves the figure to the supplementary
package with a note on the historical rule of secrecy and limits the
646,646 count; the missing second-round seats in appendix C.7 (W4-3),
row A6, which adds Sol, Fable and Opus (GLM is not named in the row);
the second-hand bibliographic items (W4-4), row A8 for PT-019 preprint
references {[}19{]} and {[}21{]}, while for PT-019 preprint reference
{[}20{]} no closure record was found. For the second review: the
abstract, row A2; the header and C.5, row A4; the placeholders, row A5;
the unexplained module name and the contradiction between §9.1 and the
reference to eighteen runners, row A8. The reversed condition in
appendix A item 29 found by the rerun seat is row A1. In the released
v1.0 text the words for "internal draft" no longer occur, and the Issues
link is present. Several corrected versions followed※.

\textbf{Reason.} After scene 349 the chair wrote that it had no
principle for why permanent accompaniment must fail, and proposed scene
350. The host judged that one more scene meant sliding back into "it
must be proved before anything counts". She stopped the loss and
released what could already be checked: the constructive decision
procedure and its certificates, with the status line unchanged※.

Both the opening of that line (2026-12-29 to 12-30※) and its stopping
are the host\textquotesingle s decisions.

\subsubsection{7.6 Costs of the host\textquotesingle s
decisions}\label{costs-of-the-hosts-decisions}

\begin{itemize}
\tightlist
\item
  Time targets. On the evening of 2026-12-27※ the host asked for several
  rounds to be finished by a fixed hour※. Targets of this kind focus
  work and also invite early closing. The record does not show a direct
  causal link.
\item
  Web off for too long (§4.4).
\item
  One host, and every handover through one courier, is a bottleneck※.
\item
  The host cannot check mathematics, so an error shared by all seats has
  nobody to catch it.
\end{itemize}

Evidence for this section: the decision events listed by Kimi※; each
seat\textquotesingle s answer to question 6 of the idea-collection card;
Hesper\textquotesingle s notes; the freeze note of the specification
package of 2026-12-23※.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§8 The blueprint}\label{the-blueprint}

This section is what the paper delivers. A reader should be able to run
it with one human and four AI seats. Every step and rule carries a tag.
A reader should not take a control tagged {[}added by this paper{]} as
one the record has tested.

\subsubsection{8.1 Eight steps, and what each must leave
behind}\label{eight-steps-and-what-each-must-leave-behind}

\emph{Tag: the eight-step wording was written for this paper on
2027-01-01※ (Astra). The status of each step is in the last column.}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1085}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1085}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.3532}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1924}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2273}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Step
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Who
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What is done
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What must be left as evidence
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 Fix the question & \hspace{0pt}Host & \hspace{0pt}State
the goal and what counts as success in plain language. A seat may draft
the formal quantifiers and specification; the host approves and freezes
them & \hspace{0pt}A frozen specification, with hash & \hspace{0pt}{[}in
force, 2026-12-23※{]} \\ \addlinespace[0.9em]
\hspace{0pt}2 Work apart & \hspace{0pt}Author seats &
\hspace{0pt}Several seats propose methods without seeing each
other\textquotesingle s answers & \hspace{0pt}Each
seat\textquotesingle s original reply & \hspace{0pt}{[}in force,
2026-10-03※ (R2){]} \\ \addlinespace[0.9em]
\hspace{0pt}3 Merge & \hspace{0pt}Chair seat & \hspace{0pt}Collect the
statements and how they depend on each other & \hspace{0pt}A list of
statements and dependencies & \hspace{0pt}{[}in force{]}※ \\ \addlinespace[0.9em]
\hspace{0pt}4 Attack & \hspace{0pt}Refuter seat & \hspace{0pt}Look for
counterexamples, hidden premises and circular steps first &
\hspace{0pt}A counterexample, or the range that was tested &
\hspace{0pt}{[}in force, 2026-12-26※{]} \\ \addlinespace[0.9em]
\hspace{0pt}5 Formalise & \hspace{0pt}Author seat & \hspace{0pt}Write in
Lean what can be proved & \hspace{0pt}Source files and the list of
axioms used & \hspace{0pt}{[}in force, 2026-10-03※ (R5){]} \\ \addlinespace[0.9em]
\hspace{0pt}6a Recompile & \hspace{0pt}Recompile seat &
\hspace{0pt}Rebuild from a clean directory; rerun; compare hashes &
\hspace{0pt}Build logs, difference report & \hspace{0pt}{[}in force,
2026-10-03※ (R16){]} \\ \addlinespace[0.9em]
\hspace{0pt}6b Fidelity & \hspace{0pt}Refuter seat & \hspace{0pt}Fill
the fidelity sheet (§3.4) & \hspace{0pt}The filled sheet &
\hspace{0pt}{[}added by this paper{]} \\ \addlinespace[0.9em]
\hspace{0pt}7 Rule & \hspace{0pt}Sign-off seat & \hspace{0pt}Record
PROOF, TEST, GAP and OPEN separately; never rule on a text it wrote &
\hspace{0pt}The ruling record & \hspace{0pt}A sign-off seat beside the
chair is {[}in force, 2026-12-27※{]}. "Never on a text it wrote" is
{[}added by this paper{]} and was not in force in PT-019 (§4.8) \\ \addlinespace[0.9em]
\hspace{0pt}8 Release & \hspace{0pt}Host & \hspace{0pt}Decide what is
released and under which status line & \hspace{0pt}Version, SHA-256,
identifier & \hspace{0pt}{[}in force, throughout{]} \\
\end{longtable}

\endgroup

\textbf{When a step fails} {[}added by this paper{]}. If step 4, 6a, 6b
or 7 does not pass (a counterexample, a failed build, \texttt{sorry} in
the output, a failed fidelity sheet, a refused ruling), the item is
recorded as GAP or COUNTEREXAMPLE and goes back to step 2, if the idea
itself failed, or to step 5, if only the formal text failed. It never
goes on to step 8 as PROOF.

\subsubsection{8.2 The same steps against Sol\textquotesingle s
seven}\label{the-same-steps-against-sols-seven}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4499}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5401}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
This paper
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sol\textquotesingle s protocol
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 Fix the question & \hspace{0pt}1 Freeze the
specification \\ \addlinespace[0.9em]
\hspace{0pt}2 Work apart & \hspace{0pt}2 Derive independently \\ \addlinespace[0.9em]
\hspace{0pt}3 Merge & \hspace{0pt}no counterpart \\ \addlinespace[0.9em]
\hspace{0pt}4 Attack & \hspace{0pt}3 Adversarial review \\ \addlinespace[0.9em]
\hspace{0pt}5 Formalise; 6a Recompile; 6b Fidelity & \hspace{0pt}4
Verify the evidence \\ \addlinespace[0.9em]
\hspace{0pt}7 Rule & \hspace{0pt}5 Manage status \\ \addlinespace[0.9em]
\hspace{0pt}8 Release & \hspace{0pt}6 Human governance (which also
covers stopping a line) \\ \addlinespace[0.9em]
\hspace{0pt}the "evidence" column of every step & \hspace{0pt}7
Traceable archive \\
\end{longtable}

\endgroup

\subsubsection{8.3 One page of veto rules: when a demonstration may not
be called a
proof}\label{one-page-of-veto-rules-when-a-demonstration-may-not-be-called-a-proof}

\emph{Tag: the idea of a one-page veto sheet is Bill\textquotesingle s,
and the sheet as a whole is {[}added by this paper{]}. Each rule carries
its own tag.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A passing test, certificate or build changes a sentence from "opinion"
  to "checked". It never changes it to "the conjecture holds". {[}in
  force, 2026-10-03※ (R11: a claimed proof of an open conjecture stays
  open until it is proved in Lean, and the table announces nothing
  before then){]}
\item
  No seat except the sign-off seat writes PROOF, and the sign-off seat
  never rules on a text it wrote. {[}added by this paper. In force in
  PT-019 was a wider rule: PROOF could be written by the chair and, from
  2026-12-27※, by the sign-off seat, with no bar on an item of
  one\textquotesingle s own{]}
\item
  A Lean statement that has not passed the fidelity sheet is described
  as "Lean-compiled, statement not reviewed". {[}added by this paper{]}
\item
  A file with \texttt{sorry}, \texttt{native\_decide} or an added axiom
  is GAP, whatever else it contains. A \texttt{partial\ def} makes an
  item GAP only if a proof depends on it. In a program that no proof
  uses, it does not affect the ruling. {[}in force, 2026-10-03※ for
  \texttt{sorry}, \texttt{native\_decide} and the standard axioms (R5);
  2026-12-28※ for \texttt{partial\ def}{]}
\item
  A finite test is never reported as a statement about all inputs. {[}in
  force, 2026-12-20※{]}
\item
  If a program and a Lean definition are meant to agree and the
  agreement is not proved, the text says which of the two a claim is
  about. {[}added by this paper; raised in the PT-019 review of
  2027-01-01※{]}
\item
  A claim that a time or a table passes or fails gives the exact
  integers that were compared. {[}in force, 2026-12-27※{]}
\item
  A contradiction argument must also be run on a control case where no
  contradiction exists. If it "succeeds" there, it is rejected. {[}added
  by this paper{]}
\item
  When a build fails or a quota runs out, stop. Do not alter the build
  or migration scripts to make the result come out green. {[}in force at
  the build seat, 2027-01-01※{]}
\item
  Every item carries the status line in its footer, and a status line
  changes only through step 7 or step 8. {[}in force{]}※
\end{enumerate}

\subsubsection{8.4 The template pack}\label{the-template-pack}

\emph{Tag: the cards were {[}in force{]}. Collecting them as a pack, the
handover card, the fidelity sheet and the semantic-boundary sheet are
{[}added by this paper{]} (the pack and the self-check sheet are
Neon\textquotesingle s suggestion).}

\begin{itemize}
\tightlist
\item
  \textbf{Idea-collection card.} No draft attached; answer alone; length
  limit; status words allowed.
\item
  \textbf{Integration card.} States which replies were adopted and which
  questions remain.
\item
  \textbf{Graded review card.} Five headings, at most five entries each,
  each entry graded fatal, must fix or suggestion: overclaiming;
  mathematical error; consistency and rerun; must be deleted or added
  before release; whether earlier fixes are adequate.
\item
  \textbf{Handover card} (§3.8).
\item
  \textbf{Fidelity sheet} and \textbf{semantic-boundary sheet} (Appendix
  B).
\end{itemize}

\subsubsection{8.5 Checklist before
release}\label{checklist-before-release}

\emph{Tag: {[}added by this paper{]}. The checklist is
Opus\textquotesingle s, with items added from the PT-019 review. This
paper\textquotesingle s own standing against it is in Appendix G.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  No placeholder is left: identifiers, links, names.
\item
  No sentence still calls the text a draft or an internal version.
\item
  Every internal code name is either removed or in the glossary.
\item
  The list of seats and models is complete.
\item
  Every reference has been checked online by a seat that did not enter
  it.
\item
  Every sentence about the literature matches the title and content of
  the reference it cites.
\item
  The status box names what is Lean-compiled, what is a paper
  derivation, what is a finite test and what is OPEN.
\item
  Every number in the text can be recomputed from the release.
\item
  The rerun was done twice from empty directories and the two logs are
  identical.
\item
  The sentence "not externally peer reviewed" is present.
\item
  The rules of the venue on naming AI systems in the author block have
  been read.
\item
  Personal data of third parties has been removed from every released
  original.
\end{enumerate}

\subsubsection{8.6 Version and attribution
discipline}\label{version-and-attribution-discipline}

\emph{Tag: {[}in force, 2026-10-03※ (R3, R13: nothing is deleted;
corrections stay visible); the sentence quoted below is from
2026-12-27※{]} (this discipline is Puck\textquotesingle s).}

\begin{itemize}
\tightlist
\item
  A reviewed or released text is not edited in place. Ask the host, make
  a new version, keep the difference file.
\item
  "Finding an error in the paper is welcome. Report it. Do not repair it
  silently." (translated from a task card the host approved on
  2026-12-27※)
\item
  Review by AI seats is described as such, never as peer review.
\item
  Cite the identifier of the whole record for a preprint, and a version
  identifier only when a specific version is meant.
\item
  Before anything goes live, report the commit and the changes to the
  host and wait for her confirmation. If the path changes, ask again.
\end{itemize}

\subsubsection{8.7 Packaging the
toolchain}\label{packaging-the-toolchain}

\emph{Tag: {[}added by this paper{]}, and not done.}

The rerun checklist of the PT-019 release asks the reader to provide
Python 3.12, Lean 4.16.0 with Std, and three command-line tools. It says
the author\textquotesingle s own run used one platform and that the
toolchain was not packaged ("沒有打包工具鏈",
PT019-Replay-Checklist-v10.md, in the public repository of {[}24{]}; the
replay README in the Zenodo package says the same: 工具鏈不隨包分發). A
third party would stop there.

The blueprint recommends three things. None of them has been done.

\begin{itemize}
\tightlist
\item
  Install steps with fixed versions. \textbf{Not done.}
\item
  A container recipe that performs the same steps. \textbf{Not done.}
\item
  A dry run by a seat that took no part in writing the instructions, on
  a clean machine, with the time it took. \textbf{Not done.}
\end{itemize}

Appendix C gives what exists today and what a third party should do in
its own project.

\subsubsection{8.8 Glossary}\label{glossary}

\emph{Tag: {[}added by this paper{]}.}

Internal code names such as KEY, AB, Sc and R58 are explained in
Appendix F. A text meant for outsiders uses a code name only if the
glossary has it.

\subsubsection{8.9 Minimum configuration}\label{minimum-configuration}

\emph{Tag: {[}added by this paper{]}. It has not been run by anyone.}

One human and four seats:

\begin{itemize}
\tightlist
\item
  an \textbf{author} seat, which also merges (step 3);
\item
  a \textbf{refuter} seat, which also owns the fidelity sheet;
\item
  a \textbf{sign-off} seat, which rules and never writes;
\item
  a \textbf{recompile} seat, which also keeps the archive.
\end{itemize}

\textbf{Step 2 with one author seat.} Run the author seat in several
isolated conversations that do not see each other\textquotesingle s
answers, or let it propose alone and skip the merge of step 3; say in
the record which was done.

\textbf{The recompile seat needs a machine.} It must be an agent with a
command line and a Lean installation, or a human who runs its commands
on a local machine and pastes back the logs. A seat that only chats in a
web page cannot do step 6a.

The human acts as host and, if there is no fifth seat, as courier. The
host needs no mathematics. She needs to keep the four functions apart
and to refuse any sentence that §8.3 forbids.

With only three seats nobody can rule, so PROOF is not available. A
three-seat table may report TEST, GAP, IDEA and COUNTEREXAMPLE and
nothing more.

\textbf{Put sign-off on a different model if you can.} In our own table
the author and the sign-off seat of the main line operated in separate
conversations within the same vendor\textquotesingle s model family,
with their exact model identities unconfirmed. That separation is
organisational, and the two seats\textquotesingle{} errors cannot be
assumed to be independent (§3.2, §4.8). We could not test what a
different model in the sign-off seat would have caught.

Claim two (§1.3) is a prediction about this configuration. It is not the
test by which the blueprint is accepted.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{§9 Limits and next steps}\label{limits-and-next-steps}

\begin{itemize}
\tightlist
\item
  \textbf{A hypothesis, not a result.} Replace every model and the
  protocol still works (the hypothesis is Sol\textquotesingle s). This
  has not happened. Only single seats and single models were replaced
  (§1.2).
\item
  \textbf{Author and judge share a model family, and the author could
  still judge.} On the main line the sign-off seat ran within the same
  vendor\textquotesingle s model family as the author (exact model
  identities unconfirmed), and the author kept the right to rule (§4.8).
\item
  \textbf{No control group.} Kimi proposes comparing three arms on the
  same task: one AI alone; several AIs with no host; several AIs with a
  human host. Measures: time to the first counterexample, rate of
  corrections across seats, rate of independent reruns, drift of the
  goal, cost, number of human interventions.
\item
  \textbf{No cost account.} Rounds, tokens and human hours were not
  recorded.
\item
  \textbf{Shared errors.} Models from different vendors may share
  training sources and habits of reasoning. Review across models is not
  statistical independence (Astra). Several seats also share a vendor
  (Appendix D): four OpenAI seats, three xAI seats counting the Grok
  Lean seat (whether that seat is a conversation separate from
  Bill\textquotesingle s is OPEN), and two Anthropic seats.
\item
  \textbf{Recollection is not a record.} Several seats could not
  reconstruct dated events and said so. Accounts in this paper are to be
  checked against the ledger, and a seat\textquotesingle s memory counts
  only as a lead (Qwen).
\item
  \textbf{One host.} Her taste fixed the frame ("which moment",
  constructive certificates). A different host would have produced a
  different project.
\item
  \textbf{No outside review.} Lean and AI review do not replace
  judgement from outside about meaning, novelty and scope.
\item
  \textbf{Controls proposed after the fact.} The fidelity sheet, the
  handover card, the pre-release checklist and the toolchain steps are
  proposed here, and the record does not show how they perform. The
  eight layers and the counting rules of §5 are proposed here too. They
  were tried once, and §5.5 reports how far two counters agreed.
\item
  \textbf{Next.} Fix the depth of reading and the threshold of rule 1 in
  advance, and count again (§5.5). Do the three things of §8.7. Record
  the outcome of claim two. The mathematical work continues in a
  follow-up project with a stated time limit※; its status does not
  change anything claimed here.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix A. Card
templates}\label{appendix-a.-card-templates}

\textbf{A.1 Task card}

\begin{verbatim}
[CARD ID] · [project] · [date, time, time zone]
From [issuing seat] → via [courier] → to [seat or seats]
SHA-256 of this card: [first 8 … last 8 hex], computed over the UTF-8 bytes
  of the card with this line left out; full value in the archive checksum list
Network: WEB OFF  |  WEB ON for literature only (this card)
Independence: answer alone; no draft is attached; do not read other seats' answers first
Task: [...]
Deliverable: [file name; length limit; required first line; required last line]
Status words allowed: IDEA / TEST / GAP / COUNTEREXAMPLE   (PROOF only by the sign-off seat)
Any claim that a time or a table passes or fails must give the exact integers compared.
State in one sentence each: which unproven assumption this item removes;
whether its key step is the original problem under another name.
Attachments: [name, SHA-256]
Footer: [status line]
\end{verbatim}

\textbf{A.2 Handover card} {[}added by this paper{]}

\begin{verbatim}
Handover · [seat] · [date]
1 Definitions and notation (must stand alone)
2 State: what is PROOF / TEST / GAP / OPEN, with file names and SHA-256
3 Obligations still open: what is owed, to whom, by when
4 Rules in force, with the date each was set
5 What I did not read and what I did not check
6 Last three deliverables: name, SHA-256
\end{verbatim}

\textbf{A.3 Graded review card}

\begin{verbatim}
[W1 Overclaiming]         section + sentence + proposed wording
[W2 Mathematical error]   section + problem + how to verify
[W3 Consistency and rerun]
[W4 Must be deleted or added before release]
[W5 Are the earlier fixes adequate]
At most five entries per heading, each graded: fatal / must fix / suggestion
[Label] TEST / GAP / IDEA
\end{verbatim}

One real card of each kind that was in force, with its hash (all three
belong to events discussed in this paper): idea-collection card, the
PT-HAI card of 2027-01-01 21:00 +08 (HAI-IDEAS-card-2027-01-01.txt,
SHA-256 6159d377\ldots\allowbreak{}952c3371); integration card, the PT-019 preprint
v0.1 → v0.2 revision card after the first review group
(PT019-V02-AMEND-card.txt, SHA-256 2f7fbed3\ldots \allowbreak{}b15f4cd2); graded
review card, the PT-019 preprint v0.2 card to the second review group
(PT019-PREPRINT-v02-WEST-REVIEW-card.txt, SHA-256
add7a8ee\ldots\allowbreak{}792132a7). None of the three contains an e-mail address, a
telephone number, an account name or the name of a third party (checked
by Hesper on 2027-01-02; the only personal name in them is the
host\textquotesingle s).

\subsection{Appendix B. Fidelity sheet and semantic-boundary
sheet}\label{appendix-b.-fidelity-sheet-and-semantic-boundary-sheet}

Both sheets are {[}added by this paper{]}.

\textbf{B.1 Fidelity sheet.} One row for each Lean statement cited in
the paper.

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.1669}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.8231}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Heading
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Question
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Quantifiers & \hspace{0pt}Same quantifiers, in the same
order, as the sentence in the paper? \\ \addlinespace[0.9em]
\hspace{0pt}Domain & \hspace{0pt}Same type and range for each variable
(integers or naturals; nonzero; lower bounds)? Are all definitions
unfolded to what the paper means by them? \\ \addlinespace[0.9em]
\hspace{0pt}Equality cases & \hspace{0pt}Is "at least" in the paper "≥"
in Lean, and are open and closed intervals the same? \\ \addlinespace[0.9em]
\hspace{0pt}Hidden premises & \hspace{0pt}Does the Lean statement have a
hypothesis the sentence lacks, or the reverse? \\ \addlinespace[0.9em]
\hspace{0pt}Vacuity & \hspace{0pt}Can the hypotheses be satisfied? Is
there a non-trivial instance? Is there a control instance where the
conclusion must fail? \\ \addlinespace[0.9em]
\hspace{0pt}Numbering & \hspace{0pt}Lean name, file and line matched to
the paper\textquotesingle s label? \\
\end{longtable}

\endgroup

\textbf{B.2 Semantic-boundary sheet.} Four checks that a seat or the
host can run without reading a proof: a definition used in two senses; a
premise dropped; a test reported as a universal statement; a program and
a Lean definition assumed equal without proof.

\subsection{Appendix C. Rerun protocol and
toolchain}\label{appendix-c.-rerun-protocol-and-toolchain}

\textbf{C.1 What the PT-019 release asks for} {[}in force,
2027-01-01※{]}

This is the protocol of the release itself, from its rerun checklist and
its README.

\begin{itemize}
\tightlist
\item
  Needed: Python 3.12; Lean 4.16.0 with Std; \texttt{unzip},
  \texttt{sha256sum}, \texttt{cmp}. No network and no Mathlib. The
  toolchain is not packaged.
\item
  Check the outer checksum list.
\item
  Unpack the rerun archive into two empty directories.
\item
  In each directory check the inner checksum list, then run the
  release\textquotesingle s own script with
  \texttt{python3\ -I\ -B\ replay.py} and keep the output as a log. The
  script recompiles the Lean modules itself, from a temporary directory.
\item
  The last line of each log must be the PASS line that the checklist
  prints, which also restates that WHY, TF-N and D12a are OPEN.
\item
  Compare the two logs byte by byte with \texttt{cmp}. They must be
  identical.
\item
  An interrupted run, a run short of resources or a run with a tool
  missing is recorded as "not completed".
\end{itemize}

The formalisation track of PT-008 uses Mathlib※ and is not covered by
this protocol.

\textbf{C.2 What a third party should do in its own project} {[}added by
this paper{]}

\textbf{Not done:} none of the steps below has been run as written. The
install commands, the container recipe and the dry run of §8.7 do not
exist yet.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Pin the Lean version in a \texttt{lean-toolchain} file, and say in the
  release notes which libraries are used beyond those shipped with the
  toolchain.
\item
  If modules import one another, build the whole project with Lake from
  its root (\texttt{lake\ build}; \texttt{lake\ build\ +Module} for one
  module is still Lake), or run the release\textquotesingle s own replay
  script. Do not run bare \texttt{lean} on each file: it fails on
  imports unless every dependency was built first, in the right order,
  with the right search path, which is what Lake does.
\item
  Scan for escape hatches, and explain every hit in the release notes or
  mark the item GAP:

  \begin{itemize}
  \tightlist
  \item
    a declaration that begins with \texttt{axiom}. A search for the bare
    word "axiom" is not enough, because it also matches
    \texttt{\#print\ axioms};
  \item
    \texttt{sorry} in the sources, and \texttt{sorryAx} in the printed
    axioms;
  \item
    \texttt{native\_decide};
  \item
    \texttt{unsafe}, \texttt{implemented\_by}, \texttt{extern};
  \item
    a \texttt{partial\ def} that a proof depends on.
  \end{itemize}
\item
  Rerun twice from two empty directories and check the checksum list in
  each. Check each run\textquotesingle s exit code and the expected PASS
  markers; a log alone does not show a pass. Compare with \texttt{cmp}
  only the PASS lines and the checksum lists. Raw Lake logs carry
  timings, "Built" or "Replayed" depending on the cache, and local
  paths, so two correct builds do not give byte-identical logs; keep
  them apart from the deterministic verification output and do not
  require them to match.
\item
  Run scripts with \texttt{python3\ -I\ -B} from a directory that holds
  no other code. This is how the PT-019 release runs its script; it
  shuts out local modules, so it may not suit another program that
  relies on them.
\item
  Record the time taken and the machine used.
\end{enumerate}

\subsection{Appendix D. Seats and
models}\label{appendix-d.-seats-and-models}

Labels as each seat wrote them in the first line of its reply on
2027-01-01※. They are self-reports. None has been confirmed against the
page of the session (Appendix G, item 4). The vendor family is the
drafting seat\textquotesingle s entry from the label and is ※.

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1025}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2549}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.4580}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1746}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Seat
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Function in this paper
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Model label, self-reported※
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Vendor family※
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}A00 Astra & \hspace{0pt}Chair; author of the main line &
\hspace{0pt}GPT-6 & \hspace{0pt}OpenAI \\ \addlinespace[0.9em]
\hspace{0pt}A00-R Astra-R & \hspace{0pt}Sign-off & \hspace{0pt}A
separate conversation within the same vendor\textquotesingle s model
family as A00; exact model identity unconfirmed (Hesper, 2027-01-02※).
Its own label on 2027-01-01 was "GPT-6 (Codex)", where A00 wrote
"GPT-6"; whether that names another model or another interface is not
resolved (entry for 2026-12-12 below) & \hspace{0pt}OpenAI \\ \addlinespace[0.9em]
\hspace{0pt}A01 Neon & \hspace{0pt}Reviewer; ideas & \hspace{0pt}Gemini
Neon & \hspace{0pt}Google \\ \addlinespace[0.9em]
\hspace{0pt}A02 Opus & \hspace{0pt}Refuter & \hspace{0pt}Claude Opus 5.5
& \hspace{0pt}Anthropic \\ \addlinespace[0.9em]
\hspace{0pt}A03 Hesper & \hspace{0pt}Recompile, archive, card issuer &
\hspace{0pt}Hark (label in the contribution table of the PT-019
preprint, and on the idea-collection card of 2027-01-01). Hark is the
platform; the model behind Hesper is not recorded & \hspace{0pt}unknown;
left out of the vendor count \\ \addlinespace[0.9em]
\hspace{0pt}A04 Kimi & \hspace{0pt}Reviewer; second counter in §5 &
\hspace{0pt}Kimi K3.1 (reply header); K3.1 Pro, High (session page)※ &
\hspace{0pt}Moonshot AI \\ \addlinespace[0.9em]
\hspace{0pt}A05 DeepSeek & \hspace{0pt}Reviewer & \hspace{0pt}DeepSeek
(no version shown) & \hspace{0pt}DeepSeek \\ \addlinespace[0.9em]
\hspace{0pt}A06 Xiaoji & \hspace{0pt}Lean work & \hspace{0pt}ChatGPT
seat with its own compute environment (recorded 2026-12-06; no version
recorded)※ (per working log; original pending) & \hspace{0pt}OpenAI※ \\ \addlinespace[0.9em]
\hspace{0pt}A07 & \hspace{0pt}Not unused: the seat numbering of
2026-12-07 gives A07 to Fable as a reserve seat (reserves A07 to A10).
Fable is listed under its name below & & \\ \addlinespace[0.9em]
\hspace{0pt}A08 Puck & \hspace{0pt}Courier; non-author recompile &
\hspace{0pt}Grok Bot & \hspace{0pt}xAI \\ \addlinespace[0.9em]
\hspace{0pt}A09 GLM & \hspace{0pt}Reviewer & \hspace{0pt}GLM-5.3 (5.4
was selected first; its free quota was used up※) & \hspace{0pt}Zhipu
(z.ai) \\ \addlinespace[0.9em]
\hspace{0pt}A10 Qwen & \hspace{0pt}Reviewer & \hspace{0pt}Qwen (the
session page shows Qwen4-Max※) & \hspace{0pt}Alibaba \\ \addlinespace[0.9em]
\hspace{0pt}Sol & \hspace{0pt}Reviewer; rerun and consistency &
\hspace{0pt}GPT-6.2 & \hspace{0pt}OpenAI \\ \addlinespace[0.9em]
\hspace{0pt}Bill & \hspace{0pt}Build and deployment & \hspace{0pt}Grok &
\hspace{0pt}xAI \\ \addlinespace[0.9em]
\hspace{0pt}Grok (Lean) & \hspace{0pt}Lean author of the CUT packages of
2026-12-26 (§5.4) & \hspace{0pt}"Grok", no seat number, no model version
recorded (card of 2026-12-25, 23:20 +08, via Puck). Whether it is the
same conversation as Bill is OPEN & \hspace{0pt}xAI \\ \addlinespace[0.9em]
\hspace{0pt}Fable & \hspace{0pt}Second main line; reviewer; drafter of
this text & \hspace{0pt}Claude Fable 5.2 & \hspace{0pt}Anthropic \\
\end{longtable}

\endgroup

\textbf{Counting by vendor, not by seat.} Fifteen seats are listed; A07
is Fable\textquotesingle s number and not a further seat. A03 is left
out because the model behind it is unknown. The other fourteen, by the
self-reported labels in the table※, fall into eight vendor families:
OpenAI four (A00, A00-R, Sol and A06, the last per working log※),
Anthropic two (A02, Fable), xAI three (A08, Bill and the Grok Lean seat;
whether the Grok Lean seat is a conversation separate from
Bill\textquotesingle s is OPEN, and if it is not, xAI has two), and one
each for Google (A01), Moonshot AI (A04), DeepSeek (A05), Zhipu (A09)
and Alibaba (A10). No label has yet been confirmed against the session
page. The number of seats overstates the diversity of the table. Where
this paper says "several vendors", it means these eight families and not
fifteen independent voices.

Dates of each change of seat or model, checked by Hesper against the
archive on 2027-01-02. The first entry, 2026-12-07, replaced no seat or
model; it is the opening of PT-019 under fixed seat numbers and is
listed as the starting point. Hashes are SHA-256, first and last eight
hex digits, of the archived file.

\begin{itemize}
\tightlist
\item
  \textbf{2026-12-07.} Seat numbers fixed: A00 GPT (as adviser); A01
  Neon, A02 Opus, A03 Hesper, A04 Kimi, A05 DeepSeek, A06 Xiaoji;
  reserves A07 Fable, A08 Puck, A09 GLM, A10 Qwen. A02 Opus is among the
  numbered first seats, not the reserves. Archive: the lessons note of
  2026-12-07 (12:09), fed46fc4\ldots \allowbreak{}d24f716a.
\item
  \textbf{2026-12-12.} The host moved A00 to the model she labelled "6.3
  Astra". The label and the time (10:27) rest on
  Hesper\textquotesingle s working log※ (per working log; original
  pending); no archived file carries the version "6.3". The first
  archived A00 document of that day, the direction draft (11:58,
  0d9bf2d3\ldots \allowbreak{}f2dd5811), is signed "Astra (A00)", but the name Astra
  was already used for the GPT chair in the written rules of October
  2026 (in a conversation export archived on 2026-12-09), so the name
  does not date the change. On 2027-01-01 A00 reported its model as
  "GPT-6" and A00-R as "GPT-6 (Codex)" (archive, replies to PT020-Q001,
  d813d764\ldots\allowbreak{}61f0231d and 872f9a37\ldots\allowbreak{}29ef53df). The two
  self-reports differ from each other, and neither is "6.3 Astra". Which
  model A00 and A00-R ran on, and when it changed, is not resolved.
\item
  \textbf{2026-12-22.} The Lean line was handed to Hesper and Xiaoji. No
  original of the handover was found in the archive {[}original not
  found{]}. Hesper\textquotesingle s working log records the
  host\textquotesingle s instruction at 08:34 that Hesper does the N = 8
  Lean work, and Xiaoji\textquotesingle s offer at 22:18 to take the N =
  9 Lean modules※ (per working log; original pending). The archive
  agrees on the date: Hesper\textquotesingle s complete N = 8 Lean file
  was committed at 11:48, and the first Lean pack for Xiaoji at 23:11
  (7a6139ee\ldots\allowbreak{}305a6b5d).
\item
  \textbf{2026-12-25.} Opus named the Lean audit seat. Archive: audit
  card AUDIT-1, filed at 23:37 (commit time) and headed 2026-12-25 23:45
  +08, "Tuzi 指定 Opus 为 Lean 审计席", b4a99e8b\ldots \allowbreak{}b2345d4c. The two
  packages it sends for audit were returned by Puck (A08, Grok Bot).
\item
  \textbf{2026-12-27.} A00-R opened as a second conversation in the same
  project. Archive: A00-R handoff v1, committed 11:12, citing the
  host\textquotesingle s authorisation at 11:11, 66733e26\ldots\allowbreak{}6d20249a.
  The conversation name "PT-019 TF-N (Astra-R)" appears in the courier
  mails archived that evening.
\item
  \textbf{2026-12-28.} Fable became the second lead of PT-019. Archive:
  the second-line target note, 09:10, citing the host\textquotesingle s
  instruction at 09:08, e509f1d4\ldots \allowbreak{}fdc4ee11; the Figure A update
  committed at 08:52 already names Fable the second lead.
\item
  \textbf{2026-12-31.} The Kimi seat moved from the API channel to the
  web interface because the API key ran out of balance. Archive:
  Kimi\textquotesingle s review in that day\textquotesingle s round
  (11:11), headed "Kimi web K3.1 Pro (Agora Kimi key suspended:
  insufficient balance)", 0703e283\ldots \allowbreak{}c7cd5e5c. This was a move back:
  the archive shows Kimi in the web interface from 2026-12-16 and
  through the API channel from 2026-12-27.
\item
  \textbf{2027-01-01.} GLM answered with 5.3 because the free quota of
  5.4 was used up. Source: the header of GLM\textquotesingle s reply to
  the idea-collection card of 2027-01-01, c955feba\ldots \allowbreak{}eca51d6a, a
  project file that is not in the archive. GLM had used 5.3 in the web
  interface before (archive, 2026-12-08 and 2026-12-17), and answered
  with 5.4 earlier on 2027-01-01※ (per working log; original pending).
\end{itemize}

\subsection{Appendix E. Timeline, and events to fetch from the
originals}\label{appendix-e.-timeline-and-events-to-fetch-from-the-originals}

The dated timeline with hashes is Table E.1. Dates are +08: the date on
which the originals entered the archive, or the event\textquotesingle s
own date where the original is not in the archive (marked ※ where that
date rests on a working log). Hashes are the SHA-256 of each original
before redaction, first and last eight hex digits, as listed in the
redaction log released with the originals; where an event has more than
three files, three are shown and the rest are in the redaction log.
Where a file has cuts, the released copy has another hash, which the
redaction log gives beside this one; the hash printed here can then be
checked only against the private archive. Sixteen of the 23 events have
originals with hashes (E12 in part); for seven the original was not
found (for E15 a substitute record is released). This agrees with §5.3
(8 of 23 not found) when the author-line part of E12 is counted as not
found. For E10 and E21 the public versions in {[}23{]} are now cited;
the internal originals are still not found, so the count does not change
(post-freeze note, §5.3).

\emph{Table E.1. Dated timeline of the cited events, with hashes}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.0422}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1308}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2284}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.5886}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Date in the archive (+08), or date of the event
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Event
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Original file(s), SHA-256 before redaction (first\ldots last 8 hex)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}E01 & \hspace{0pt}2026-12-21 & \hspace{0pt}R58\textendash{}R62, the
single pre-fixed choice & \hspace{0pt}r58-20261221/SUMMARY.md
614ccf86\ldots\allowbreak{}038a1f17; r59-20261221/SUMMARY.md ce1e4879\ldots\allowbreak{}36e59443;
r60-20261221/SUMMARY.md c8cb8d57\ldots \allowbreak{}e3ffac62; and 3 more in the
redaction log (6 files) \\ \addlinespace[0.9em]
\hspace{0pt}E02 & \hspace{0pt}2026-12-28 & \hspace{0pt}KEY-45, the
renamed centre & \hspace{0pt}a00-KEY43-45/REBUILD-KEY43-45-A08.md
100f7ff7\ldots\allowbreak{}3865c6b5; seats/RV-KEY45-Opus.md 59f52c97\ldots\allowbreak{}9cdbd4a1;
seats/RV-KEY45-glm.md 1f8d4f42\ldots\allowbreak{}77f5d80a; and 4 more in the
redaction log (7 files) \\ \addlinespace[0.9em]
\hspace{0pt}E03 & \hspace{0pt}2026-12-28 & \hspace{0pt}KEY-55, third″
and the quantifier order & \hspace{0pt}seats/RV-KEY55-glm.md
e120e38d\ldots \allowbreak{}b496cff6; seats/RV-KEY55-kimi.md 411ae6df\ldots\allowbreak{}35c1b1e0;
seats/RV2-KEY55-glm.md ee0f1030\ldots \allowbreak{}d5ab9a57; and 14 more in the
redaction log (17 files) \\ \addlinespace[0.9em]
\hspace{0pt}E04 & \hspace{0pt}2026-12-22 & \hspace{0pt}R67, a
reviewer\textquotesingle s ruling withdrawn &
\hspace{0pt}seats/SUMMARY.md 3f1a2faf\ldots\allowbreak{}9eb1381a; seats/kimi-Q4-Q6.md
bb486e56\ldots\allowbreak{}4f1ac673; seats/kimi-Q5-redo.md 92725709\ldots\allowbreak{}352aa598;
and 3 more in the redaction log (6 files) \\ \addlinespace[0.9em]
\hspace{0pt}E05 & \hspace{0pt}2026-12-31 (archived 2027-01-01 00:00) &
\hspace{0pt}Scenes 311 to 319, the counting argument &
\hspace{0pt}2026-12-31-b4/SUMMARY.md e01581ca\ldots \allowbreak{}b89e67ce;
hv/HV-SUMMARY.md bd9fce1a\ldots\allowbreak{}8e4b7286; lean/LEAN-REPORT.md
f92ea815\ldots\allowbreak{}3166c6c0; and 20 more in the redaction log (23 files) \\ \addlinespace[0.9em]
\hspace{0pt}E06 & \hspace{0pt}2026-12-29 & \hspace{0pt}FB-9, the wiring
error and the sign-off letter & \hspace{0pt}fb9/PT019-FB-9-card.txt
e2e7370f\ldots\allowbreak{}1e1700c6; seats/RV-FB9-glm.md 383fbea6\ldots\allowbreak{}6c47b8dd;
seats/RV-FB9-kimi.md ec1ee60f\ldots\allowbreak{}44b3f874; and 9 more in the redaction
log (12 files) \\ \addlinespace[0.9em]
\hspace{0pt}E07 & \hspace{0pt}2026-12-22 & \hspace{0pt}The card copied
wrongly (R66) & \hspace{0pt}seats/SUMMARY.md f14b3f44\ldots\allowbreak{}8c95aadd;
seats/kimi-Q5-6.md 32e6ccc9\ldots\allowbreak{}7c607cbd; seats/qwen-Q1-4.md
db565a92\ldots\allowbreak{}7bed54e3; and 2 more in the redaction log (5 files) \\ \addlinespace[0.9em]
\hspace{0pt}E08 & \hspace{0pt}2026-12-23 & \hspace{0pt}The statement and
its refutation (Q289, Fable-3) & \hspace{0pt}fable-3/A03-CE-note.md
05f6fdcb\ldots \allowbreak{}b16aa61a; fable-3/PT019-Q289-FABLE-3.md
6c99eaca\ldots\allowbreak{}177c5a90; fable-3/SHA256SUMS ef010871\ldots\allowbreak{}357c834f \\ \addlinespace[0.9em]
\hspace{0pt}E09 & \hspace{0pt}2027-01-01 & \hspace{0pt}PT-019 v0.1
reference list; first group\textquotesingle s ruling &
\hspace{0pt}east-review/CONSOLIDATED.md 41d5ed82\ldots \allowbreak{}ad6a5e4b;
east-review/PT019-Preprint-v01.md ed4fa383\ldots\allowbreak{}38747e6e;
east-review/SEND-LOG.md 7816aa40\ldots\allowbreak{}64493588; and 5 more in the
redaction log (8 files) \\ \addlinespace[0.9em]
\hspace{0pt}E10 & \hspace{0pt}not established & \hspace{0pt}PT-008
citation request and citation-only revision & \hspace{0pt}original
request not found; revision public as {[}23{]} v1.2,
doi:10.5281/zenodo.25703905 (post-freeze note, §5.3) \\ \addlinespace[0.9em]
\hspace{0pt}E11 & \hspace{0pt}not established & \hspace{0pt}Lost
messages; mailbox letter overlooked & \hspace{0pt}original not found \\ \addlinespace[0.9em]
\hspace{0pt}E12 & \hspace{0pt}2027-01-01 & \hspace{0pt}The wrong seat
label; the author line changed back & \hspace{0pt}CHANGES-v10-v11.md
0ddea66c\ldots\allowbreak{}065c8b1a; CHANGES-v10-v13.md 0f6b137a\ldots\allowbreak{}22c564b3;
PT019-Preprint-v10.md 1741f78a\ldots \allowbreak{}f7c000ac. Author-line part:
original not found \\ \addlinespace[0.9em]
\hspace{0pt}E13 & \hspace{0pt}not established & \hspace{0pt}The go-live
order and the branch & \hspace{0pt}original not found \\ \addlinespace[0.9em]
\hspace{0pt}E14 & \hspace{0pt}2026-11-21※ & \hspace{0pt}The data loss &
\hspace{0pt}original not found \\ \addlinespace[0.9em]
\hspace{0pt}E15 & \hspace{0pt}2027-01-01 (substitute record) &
\hspace{0pt}The 1,238 earlier sign-offs & \hspace{0pt}original not
found; substitute released: change-log row, PT019-Changes-v02-v10.md
0078024f\ldots\allowbreak{}79250414 \\ \addlinespace[0.9em]
\hspace{0pt}E16 & \hspace{0pt}2027-01-01 & \hspace{0pt}PT-019 v0.2
review items; the make-up review & \hspace{0pt}RV-PREPRINT-v02-Fable.md
9a386881\ldots \allowbreak{}a965d0c3; reply\_Fable.md fdf96413\ldots\allowbreak{}0b185a6a;
reply\_Opus.md 89168953\ldots \allowbreak{}b627892a; and 3 more in the redaction log
(6 files) \\ \addlinespace[0.9em]
\hspace{0pt}E17 & \hspace{0pt}2026-12-25 to 2026-12-27 &
\hspace{0pt}PROOF rulings by the chair on its own items &
\hspace{0pt}sign14-A00/PT019-SWEEP-14-SIGN-A00.md
e670617f\ldots \allowbreak{}d7b60513; sign15-17-A00/PT019-SWEEP-15-17-SIGN-A00.md
079e5600\ldots \allowbreak{}a9bdf9cf; PT019-SWEEP-18-28-SIGN-A00.md
3eb1a2be\ldots\allowbreak{}6f3104a1; and 1 more in the redaction log (4 files) \\ \addlinespace[0.9em]
\hspace{0pt}E18 & \hspace{0pt}2026-12-27 & \hspace{0pt}\texttt{sorryAx}
reports in rounds KEY-22 to KEY-32 & \hspace{0pt}a00-KEY18-22/SUMMARY.md
6bc67fab\ldots \allowbreak{}e3cc7d7e; a00-KEY22-26/SUMMARY.md d36dff03\ldots\allowbreak{}879b8692;
a00-KEY27-32/HESPER-NOTE.md 2ad10b65\ldots\allowbreak{}6b1cf07e; and 1 more in the
redaction log (4 files) \\ \addlinespace[0.9em]
\hspace{0pt}E19 & \hspace{0pt}2026-12-23※ & \hspace{0pt}From-scratch
rebuild of a Lean branch & \hspace{0pt}original not found \\ \addlinespace[0.9em]
\hspace{0pt}E20 & \hspace{0pt}2026-12-29 & \hspace{0pt}The conjecture
killed by its author\textquotesingle s search (FB-10) &
\hspace{0pt}fb10/PT019-FB-10-card.txt 05b25102\ldots \allowbreak{}febfaf21;
FB-10-Fable.md 25421f1f\ldots \allowbreak{}bd7935cd; fb10\_maxn.out
bc6531f5\ldots \allowbreak{}eae063f3; and 4 more in the redaction log (7 files) \\ \addlinespace[0.9em]
\hspace{0pt}E21 & \hspace{0pt}not established & \hspace{0pt}PT-008 v1.1
correction & \hspace{0pt}public: {[}23{]} v1.1,
doi:10.5281/zenodo.25310792; internal correction files not found
(post-freeze note, §5.3) \\ \addlinespace[0.9em]
\hspace{0pt}E22 & \hspace{0pt}2026-12-23 & \hspace{0pt}The specification
package and its freeze note &
\hspace{0pt}v1.0-r1-FROZEN/README-FROZEN.md 07598119\ldots\allowbreak{}5cd93013;
consent/TALLY.md 8048d6b4\ldots\allowbreak{}36f80348; v1.0-r1-FROZEN/SHA256SUMS
ff0c0c77\ldots\allowbreak{}15d8738a \\ \addlinespace[0.9em]
\hspace{0pt}E23 & \hspace{0pt}2026-12-16 (exported 2027-01-02) &
\hspace{0pt}The directive and the reason given &
\hspace{0pt}HAI-1216-original.md 38719ae2\ldots\allowbreak{}4764c1d5 \\
\end{longtable}

\endgroup

The events below are named in this paper or in the
seats\textquotesingle{} replies. For each one the release was meant to
hold the original claim, the first delivery, the evidence against it,
the corrected version, the check log and the ruling. What it does hold
is named in the last column and listed file by file in the redaction
log.

\textbf{Redaction.} Before release every original is gone through item
by item and personal data of third parties is removed (§0 item 7). The
last column records, for each event, whether its originals were
redacted. The pass was done on 2027-01-02: 56 cuts in 11 of the 17
events with released files (chat addresses, account headers, third-party
names, mail identifiers, embedded page images, local paths, and passages
not about the event), each marked in place with its reason and listed in
the redaction log released with the originals. The log names each source
by its path in the archive, or as "not in the archive" for the five
project files kept outside it; every original hash was re-checked
against the archive on 2027-01-02. When the release package was
assembled on 2027-01-02, six further cuts were made in the package
copies of E03, E05, E09 and E18: five local paths and one private
repository name, marked in place as
\texttt{{[}redacted:\ local\ path{]}} and
\texttt{{[}redacted:\ private\ repository\ name{]}}; they are included
in the 56. Two of the files concerned have their hash printed in Table
E.1 (E05 lean/LEAN-REPORT.md and E18 a00-KEY18-22/SUMMARY.md): the
printed hash stays that of the original, and the redaction log gives the
released copy\textquotesingle s hash beside it. The outside expert named
in the correspondence of 2026-12-16※ is named nowhere in the release.
The captured session pages of the seat replies of 2027-01-01※ are not
Appendix E originals; they are not released.

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.4021}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1373}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.0646}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.3860}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Event
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Named by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used in
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Originals redacted?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}R58\textendash{}R62, the single pre-fixed choice & \hspace{0pt}Sol;
drafting seat & \hspace{0pt}§4.1 & \hspace{0pt}Redacted copy released:
E01 (6 files; no cuts needed) \\ \addlinespace[0.9em]
\hspace{0pt}KEY-45, the renamed centre & \hspace{0pt}Opus &
\hspace{0pt}§4.1 & \hspace{0pt}Redacted copy released: E02 (7 files; 1
cut: private repository address) \\ \addlinespace[0.9em]
\hspace{0pt}KEY-55, third″ and the quantifier order & \hspace{0pt}Astra;
Opus & \hspace{0pt}§4.2, §6 & \hspace{0pt}Redacted copy released: E03
(17 files; 2 cuts: local path, private repository name) \\ \addlinespace[0.9em]
\hspace{0pt}R67, a reviewer\textquotesingle s ruling withdrawn &
\hspace{0pt}Kimi & \hspace{0pt}§4.3 & \hspace{0pt}Redacted copy
released: E04 (6 files; 5 cuts: 3 chat URLs, 2 account headers) \\ \addlinespace[0.9em]
\hspace{0pt}Scenes 311 to 319, the counting argument & \hspace{0pt}GLM;
Hesper\textquotesingle s note on authorship & \hspace{0pt}§4.3 &
\hspace{0pt}Redacted copy released: E05 (23 files; 14 cuts: 12 chat
URLs, 1 embedded page image, 1 local path) \\ \addlinespace[0.9em]
\hspace{0pt}FB-9, the wiring error and the sign-off letter &
\hspace{0pt}drafting seat & \hspace{0pt}§4.3, §5 & \hspace{0pt}Redacted
copy released: E06 (12 files; no cuts needed) \\ \addlinespace[0.9em]
\hspace{0pt}The 2026-12-22※ card copied wrongly & \hspace{0pt}drafting
seat & \hspace{0pt}§4.3 & \hspace{0pt}Redacted copy released: E07 (5
files; 6 cuts: 4 chat URLs, 2 local file paths) \\ \addlinespace[0.9em]
\hspace{0pt}The 2026-12-23※ statement and its refutation &
\hspace{0pt}drafting seat & \hspace{0pt}§4.3 & \hspace{0pt}Redacted copy
released: E08 (3 files; no cuts needed) \\ \addlinespace[0.9em]
\hspace{0pt}PT-019 v0.1 reference list; first group\textquotesingle s
ruling & \hspace{0pt}Neon; Opus & \hspace{0pt}§4.4, §5 &
\hspace{0pt}Redacted copy released: E09 (8 files; 14 cuts: 6 chat URLs,
4 third-party names, 2 account headers, 1 embedded page image, 1 local
path) \\ \addlinespace[0.9em]
\hspace{0pt}PT-008 citation request and citation-only revision
{[}original request not found; revision public as {[}23{]} v1.2{]} &
\hspace{0pt}Astra; GLM & \hspace{0pt}§4.4 & \hspace{0pt}Nothing
redacted: original not found; the public revision is cited, not
released \\ \addlinespace[0.9em]
\hspace{0pt}Lost messages; mailbox letter overlooked {[}original not
found{]} & \hspace{0pt}Puck & \hspace{0pt}§4.5 & \hspace{0pt}Nothing
redacted: original not found \\ \addlinespace[0.9em]
\hspace{0pt}The wrong seat label; the author line changed back
{[}original not found for the author line{]} & \hspace{0pt}Puck &
\hspace{0pt}§4.5, §5 & \hspace{0pt}Partly released: E12, seat-label part
(3 files; 4 cuts: 4 passages not about the event). Author-line part:
original not found \\ \addlinespace[0.9em]
\hspace{0pt}The go-live order and the branch {[}original not found:
working-log summaries only{]} & \hspace{0pt}Puck; Bill &
\hspace{0pt}§4.5 & \hspace{0pt}Nothing redacted: original not found \\ \addlinespace[0.9em]
\hspace{0pt}The data loss of 2026-11-21※ (date uncertain; the working
log of that day records a machine outage; original not found) &
\hspace{0pt}Puck & \hspace{0pt}§4.5 & \hspace{0pt}Nothing redacted:
original not found \\ \addlinespace[0.9em]
\hspace{0pt}The 1,238 earlier sign-offs {[}original not found: per-batch
increments in the sign-off letters and the running total repeated in
later documents; no itemised list{]} & \hspace{0pt}Opus; Neon &
\hspace{0pt}§4.6, §5.3 & \hspace{0pt}Original not found (no itemised
list). Released: the change-log row that removed the total, as E15 (1
file; 2 cuts: 2 passages not about the event) \\ \addlinespace[0.9em]
\hspace{0pt}PT-019 v0.2 review items; the make-up review &
\hspace{0pt}drafting seat; Opus; GLM & \hspace{0pt}§4.7, §7.5 &
\hspace{0pt}Redacted copy released: E16 (6 files; 1 cut: chat URL) \\ \addlinespace[0.9em]
\hspace{0pt}PROOF rulings by the chair on its own items, before
2026-12-27※ and, if any, after & \hspace{0pt}Opus; Astra &
\hspace{0pt}§4.8, §7.3 & \hspace{0pt}Redacted copy released: E17 (4
files; no cuts needed) \\ \addlinespace[0.9em]
\hspace{0pt}\texttt{sorryAx} reports in rounds KEY-22 to KEY-32 &
\hspace{0pt}Astra & \hspace{0pt}§5 & \hspace{0pt}Redacted copy released:
E18 (4 files; 5 cuts: 3 mail message identifiers, 2 local paths) \\ \addlinespace[0.9em]
\hspace{0pt}From-scratch rebuild of a Lean branch, 2026-12-23※
{[}original not found{]} & \hspace{0pt}Puck & \hspace{0pt}§6 &
\hspace{0pt}Nothing redacted: original not found \\ \addlinespace[0.9em]
\hspace{0pt}The conjecture killed by its author\textquotesingle s
search, 2026-12-29※ (the statement q* ≤ Nν, refuted by N = 4, speeds
(11, 72, 83), in the FB-10 delivery; confirmed by the drafting seat,
2027-01-02) & \hspace{0pt}drafting seat & \hspace{0pt}§5 &
\hspace{0pt}Redacted copy released: E20, FB-10 of 2026-12-29 (7 files;
no cuts needed) \\ \addlinespace[0.9em]
\hspace{0pt}PT-008 v1.1 correction {[}public: {[}23{]} v1.1,
doi:10.5281/zenodo.25310792; internal correction files not found{]} &
\hspace{0pt}Puck & \hspace{0pt}§6 & \hspace{0pt}Nothing redacted:
original not found; the public version is cited, not released \\ \addlinespace[0.9em]
\hspace{0pt}The specification package of 2026-12-23※ and its freeze note
& \hspace{0pt}drafting seat & \hspace{0pt}§7.2 & \hspace{0pt}Redacted
copy released: E22 (3 files; no cuts needed) \\ \addlinespace[0.9em]
\hspace{0pt}The directive of 2026-12-16※ and the reason given. Original:
export HAI-1216-original.md, SHA-256 38719ae2\ldots\allowbreak{}4764c1d5, first line
"致 PT-019 全体 Affiliates（A00\textendash{}A10）"; the message number differs with
the export method and is not used to locate it. Exported 2027-01-02,
after the count was frozen & \hspace{0pt}Puck; Astra; Sol. Original
message located by the drafting seat in the host\textquotesingle s
conversation with the refuter seat; exported as a file and filed in the
private archive on 2027-01-02, with its checksum line & \hspace{0pt}§7.2
& \hspace{0pt}Redacted copy released: E23 (1 file; 2 cuts: conversation
identifier, third-party name). The third party is named nowhere in the
release \\ \addlinespace[0.9em]
\hspace{0pt}Each other row of §7.2 and §7.3 & \hspace{0pt}as given there
& \hspace{0pt}§7 & \hspace{0pt}Not cited events (S4); their originals
are not released \\
\end{longtable}

\endgroup

Further events that seats named and this paper does not use: the KEY-4
label event (Astra); the KEY-9 window prediction refuted by several
seats (Astra); KEY-12 to KEY-12B, a refuted statement turned into a
working one (Sol); KEY-15 to KEY-16, a wall of explicit counterexamples
(Sol); the formula versions F-v0.1 to v0.4 and the counterexamples to
each (Kimi). They are candidates for §4 and §6 once their originals have
been read.

\subsection{Appendix F. Glossary}\label{appendix-f.-glossary}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.1999}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.7901}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Term
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Table & \hspace{0pt}The working group: one host and the AI
seats \\ \addlinespace[0.9em]
\hspace{0pt}Seat & \hspace{0pt}A named role held by one AI model in its
own conversation (A00 to A10, and named seats) \\ \addlinespace[0.9em]
\hspace{0pt}Host & \hspace{0pt}The human who asks the question, sets the
rules, approves scope and decides release \\ \addlinespace[0.9em]
\hspace{0pt}Chair (A00) & \hspace{0pt}The AI seat that leads the
mathematics of the main line \\ \addlinespace[0.9em]
\hspace{0pt}Sign-off (A00-R) & \hspace{0pt}The AI seat set up on
2026-12-27※ to rule PROOF; a separate conversation within the same
vendor\textquotesingle s model family as the chair, which kept the right
to rule as well; it ruled on local results, and the final ruling on WHY
and TF-N stayed with the chair \\ \addlinespace[0.9em]
\hspace{0pt}Q number & \hspace{0pt}The register number of a task card in
PT-019 (PT019-Q\#\#\#), used to cite a delivery \\ \addlinespace[0.9em]
\hspace{0pt}Collection line & \hspace{0pt}Sol\textquotesingle s standing
task of collecting and totalling run results across rounds; it checks
totals, not arguments \\ \addlinespace[0.9em]
\hspace{0pt}CUT packages & \hspace{0pt}Two Lean packages delivered on
2026-12-26 by the Grok Lean seat for the CUT step; both failed a
non-author build (§5.4) \\ \addlinespace[0.9em]
\hspace{0pt}Agora & \hspace{0pt}The table\textquotesingle s API relay,
through which some seats were reached (for example Kimi from
2026-12-27); named in a reply header quoted in Appendix D \\ \addlinespace[0.9em]
\hspace{0pt}Courier & \hspace{0pt}The seat that carries cards between
isolated conversations without changing them \\ \addlinespace[0.9em]
\hspace{0pt}Card & \hspace{0pt}A task message with identifier, hash,
rules and footer \\ \addlinespace[0.9em]
\hspace{0pt}Wall; ledger & \hspace{0pt}The table\textquotesingle s
public list of accepted results; its internal register. "No wall post,
no ledger change" in a footer means the item alters neither \\ \addlinespace[0.9em]
\hspace{0pt}WEB OFF & \hspace{0pt}No web search and no literature for
mathematical work \\ \addlinespace[0.9em]
\hspace{0pt}First and second review group & \hspace{0pt}The two groups
of seats that review in sequence (called the East and West groups inside
the table) \\ \addlinespace[0.9em]
\hspace{0pt}PT-005 & \hspace{0pt}The brute-force project: exhaustive
computer search over cases of the lonely runner problem \\ \addlinespace[0.9em]
\hspace{0pt}PT-006 & \hspace{0pt}The picture-and-game project:
GeoGarden, where the lonely runner formula is drawn and played \\ \addlinespace[0.9em]
\hspace{0pt}PT-008 & \hspace{0pt}The project that applies the formula;
the first preprint, on six and seven runners {[}23{]} \\ \addlinespace[0.9em]
\hspace{0pt}PT-019 & \hspace{0pt}The pre-TF-N project: 56 formulas
(numbered 01\textendash{}56; Appendix A of {[}24{]}) organised by the Magic Cube
theory. It released the second preprint, a constructive decision
procedure with integer certificates {[}24{]}, and releases this paper \\ \addlinespace[0.9em]
\hspace{0pt}PT004 & \hspace{0pt}The fourth Proof Table; the written
rules of 2026-10-03※ were adopted for it and for every later table \\ \addlinespace[0.9em]
\hspace{0pt}PT-020 & \hspace{0pt}The project the proof of TF-N moved to
on 2027-01-01: the follow-up project with a stated time limit (§9). Its
cards are numbered PT020-Q\#\#\# \\ \addlinespace[0.9em]
\hspace{0pt}PT-HAI & \hspace{0pt}This paper, the third preprint,
released from PT-019 on the collaboration model (HAI) \\ \addlinespace[0.9em]
\hspace{0pt}D3 & \hspace{0pt}The integer check: a/D passes if N·min(r, D
− r) ≥ D for every speed, where r is a·v mod D. Equality passes \\ \addlinespace[0.9em]
\hspace{0pt}WHY & \hspace{0pt}Existence only: for every legal input some
time a/D passes D3. OPEN \\ \addlinespace[0.9em]
\hspace{0pt}TF-N & \hspace{0pt}Delivery of the time according to the
terminal specification frozen on 2026-12-23※: one finite, named,
executable program that, for every legal input and from the prescribed
starting state, outputs a time passing D3 within a proved budget, the
budget being bounded by a polynomial in the bit length for a fixed
number of runners. TF-N asks for more than WHY. OPEN. (This follows the
glossary of the PT-019 preprint. In this paper TF-N always has this
meaning, and the existence statement is always called WHY. A later
internal card used "TF-N" for the existence form※; that use is not
followed here) \\ \addlinespace[0.9em]
\hspace{0pt}D12a & \hspace{0pt}The cost requirement of the specification
for a fixed number of runners. OPEN \\ \addlinespace[0.9em]
\hspace{0pt}Magic Cube; FirstValid & \hspace{0pt}Route each list of
speeds by its features through several formulas and use the first whose
time passes D3 \\ \addlinespace[0.9em]
\hspace{0pt}KEY-n & \hspace{0pt}Numbered rounds of the main line \\ \addlinespace[0.9em]
\hspace{0pt}R-n (research round) & \hspace{0pt}Earlier numbered research
rounds of the main line (for example R58\textendash{}R62, R66, R67) \\ \addlinespace[0.9em]
\hspace{0pt}R1 to R16 (written rule) & \hspace{0pt}The numbered written
rules of 2026-10-03※, cited in the {[}in force{]} tags (for example
R15) \\ \addlinespace[0.9em]
\hspace{0pt}R14 to R22 (counting rule) & \hspace{0pt}The counting rules
added after the first count (§5.4). They continue rules 1 to 13 of §5.2
and keep the numbers used in the released ledger files, so R14 to R16
also name written rules. In §5, R14 to R22 always mean the counting
rules; research rounds there have higher numbers (R49, R66, R67) \\ \addlinespace[0.9em]
\hspace{0pt}AB; Sc n & \hspace{0pt}The debate series in which the chair
argues both sides; scene n of that series \\ \addlinespace[0.9em]
\hspace{0pt}FB-n & \hspace{0pt}Rounds of the second main line,
2026-12-28 to 12-29※ \\ \addlinespace[0.9em]
\hspace{0pt}E01 to E23 & \hspace{0pt}The cited events, numbered in the
order of the rows of Appendix E (§5.3) \\ \addlinespace[0.9em]
\hspace{0pt}L1 to L8 & \hspace{0pt}The eight layers of §5.1 \\ \addlinespace[0.9em]
\hspace{0pt}X-n, B-n; I-n, KI-n & \hspace{0pt}Entry numbers in the two
count ledgers. X and I are Hesper\textquotesingle s errors and rejected
ideas; B and KI are Kimi\textquotesingle s (§5.4, §5.5) \\ \addlinespace[0.9em]
\hspace{0pt}third″; V8 & \hspace{0pt}Two hard tables of speeds kept as
regression cases: twelve runners and eight runners \\ \addlinespace[0.9em]
\hspace{0pt}Control table & \hspace{0pt}A table with one row too many,
where no safe time exists; used to test that a checker or an argument
can fail \\ \addlinespace[0.9em]
\hspace{0pt}PROOF, TEST, GAP, IDEA, COUNTEREXAMPLE, OPEN &
\hspace{0pt}The six status words (§3.5) \\
\end{longtable}

\endgroup

\subsection{Appendix G. This paper against its own
checklist}\label{appendix-g.-this-paper-against-its-own-checklist}

The state of this paper against each item of §8.5. A release needs every
line at "met" or "does not apply", or the host\textquotesingle s
explicit, dated exception. The host released this version on 2027-01-02
with the items marked "not met" or "partly" as stated exceptions.

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.0348}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2182}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.7371}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
State of this paper
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 & \hspace{0pt}No placeholder left &
\hspace{0pt}\textbf{Not met until publication.} The counts of §5 are
filled and every item marked unfinished in earlier versions is closed.
The date of registration (§1.3) and the date of release in the opening
of this appendix were filled at publication (2027-01-02) \\ \addlinespace[0.9em]
\hspace{0pt}2 & \hspace{0pt}No sentence calls the text a draft &
\hspace{0pt}Met: the draft history was removed in version 1.0; version
1.1 adds the host\textquotesingle s project glossary lines and removes
the internal card footer; version 1.2 removes the remaining internal
version names from the body text; version 1.3 adds none \\ \addlinespace[0.9em]
\hspace{0pt}3 & \hspace{0pt}Code names removed or in the glossary &
\hspace{0pt}\textbf{Met for §5} (Q numbers, collection line and CUT
packages are in Appendix F). The rest was checked in the final screening
round by seats that did not write the text (Qwen, GLM, Kimi); the code
names they found unexplained (PT004, PT-020, Agora, the three R series)
are in Appendix F from version 1.2 \\ \addlinespace[0.9em]
\hspace{0pt}4 & \hspace{0pt}List of seats and models complete &
\hspace{0pt}\textbf{Not met.} The model behind A03 is unknown; no label
is confirmed against a session page; the dates of changes are checked
against the archive (Appendix D), but the "6.3 Astra" label rests on a
working log and the A00 self-reports differ \\ \addlinespace[0.9em]
\hspace{0pt}5 & \hspace{0pt}References checked online by a seat that did
not enter them & \hspace{0pt}\textbf{Met.} All 26 references were read
in full on 2027-01-02 (by three Hesper subagents), and their metadata
were independently re-checked by Puck (A08) for {[}14a{]}\textendash{}{[}24{]} and
by Hesper for {[}1{]}\textendash{}{[}13{]}. No reference was entered by the seats
that checked it. After the check, the title of {[}24{]} was set to match
its Zenodo record exactly \\ \addlinespace[0.9em]
\hspace{0pt}6 & \hspace{0pt}Sentences about the literature match the
references & \hspace{0pt}\textbf{Met against the full texts.} Every
sentence and table cell about the literature was checked against the
full text on 2027-01-02 (Hesper; check files fulltext/refs-a.md,
refs-b.md and refs-c.md); every gap found was fixed in version 1.3, and
no source contradicted the paper. {[}7{]} was read in the
author\textquotesingle s version of 16 April 2026; a later SSRN revision
may differ in places \\ \addlinespace[0.9em]
\hspace{0pt}7 & \hspace{0pt}Status box names the level of each claim &
\hspace{0pt}Met in the form that fits a paper without Lean content: §1
says which claim is observed (claim one, in a form weaker than its own
criterion), which is a prediction and which is a lower bound; §3 and §8
carry tags \\ \addlinespace[0.9em]
\hspace{0pt}8 & \hspace{0pt}Every number either recomputable from the
release, or traceable to a named file in the private archive whose
SHA-256 is printed. The private files stay private: the printed hash
shows that the file exists and has not changed since, without disclosing
its contents. This two-level wording was set by the host on 2027-01-02,
after the check; the item as first written asked for every number to be
recomputable from the release, and was not met & \hspace{0pt}\textbf{Met
at the second level.} The figures of §5 rest on the private archive
(§5.2, rule 13); the count ledgers are released (§0, item 7), and every
other number cites a file with its SHA-256 (Appendix E, §5.5). Not met
at the first level \\ \addlinespace[0.9em]
\hspace{0pt}9 & \hspace{0pt}Rerun twice with identical logs &
\hspace{0pt}Does not apply: this paper ships no code. Appendix C.2 is
not done \\ \addlinespace[0.9em]
\hspace{0pt}10 & \hspace{0pt}"Not externally peer reviewed" present &
\hspace{0pt}Met: §0 item 2 \\ \addlinespace[0.9em]
\hspace{0pt}11 & \hspace{0pt}Venue\textquotesingle s rules on naming AI
systems read & \hspace{0pt}\textbf{Partly done.}
Zenodo\textquotesingle s policy for depositors (read 2027-01-02): AI
tools cannot be listed as authors, creators or contributors of a record;
substantive use of AI is to be disclosed in the record\textquotesingle s
description; content must be grounded in research work conducted by its
authors, with AI used as a tool and not as the source of the research.
aiXiv\textquotesingle s submission policy (aixiv.science, last updated
2026-12-29, read 2027-01-02): human, AI and human\textendash{}AI work is accepted;
the authorship type (Human or AI) must be declared honestly, and a
manuscript written mainly by AI must be labelled AI; every submission
names a corresponding human who is accountable. The rules of other
venues, including the separate site aixiv.online, were not read. Which
venue, and how the seats are named there, is the host\textquotesingle s
decision \\ \addlinespace[0.9em]
\hspace{0pt}12 & \hspace{0pt}Third-party personal data removed from
originals & \hspace{0pt}\textbf{Partly done.} An earlier text of this
paper was scanned on 2027-01-02 for e-mail addresses, telephone numbers,
third-party names taken from correspondence, account names and headers,
and personal details of the host. One item was removed: a billing detail
of the host in Appendix D. The text of version 1.3 was scanned again by
Hesper on 2027-01-02, by script, for e-mail addresses, telephone
numbers, session identifiers and web addresses: none of the first three
was found, and the only web addresses are the Issues link of §1.3 and
the address of the author\textquotesingle s PDF in reference {[}13{]}.
Kept on purpose: the name of the host in the byline, her public GitHub
account name in the reporting link of §1.3, and the statement that she
is not trained in mathematics, on which the paper rests. The released
originals were gone through on 2027-01-02: 56 cuts in 11 events, a scan
for personal data, and every hash re-checked (Appendix E and its
redaction log) \\
\end{longtable}

\endgroup

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{References}\label{references}

Every entry is ※. Bibliographic details are copied from the seat named
in brackets, from the drafting seat\textquotesingle s own search, or
from the reference list of the PT-019 preprint. No identifier in this
list was produced by the drafting seat. "Checked 01-02" means the
drafting seat found a page for the item on 2027-01-02※ that agrees on
title and authors; it does not mean the item was read in full.
Separately, all 26 references were read in full on 2027-01-02 (by three
Hesper subagents), and their metadata were independently re-checked by
Puck (A08) for {[}14a{]}\textendash{}{[}24{]} and by Hesper for {[}1{]}\textendash{}{[}13{]}
(§2.4). Versions read: {[}1{]} the printed article, pp. 879\textendash{}881;
{[}6{]} v2; {[}7{]} the author\textquotesingle s version of 16 April
2026; {[}8{]} v2; {[}10{]} v1; {[}12{]} v2; {[}14a{]} v3; {[}14b{]} v3;
{[}23{]} v1.2; {[}24{]} v1.3. The ※ on each entry records the state
before that check and is kept.

{[}1{]} T. Gowers, M. Nielsen (2009). Massively collaborative
mathematics. Nature 461, 879\textendash{}881. doi:10.1038/461879a ※ {[}drafting
seat; Bill; Qwen; Opus{]}

{[}2{]} M. Bolan, J. Breitner, J. Brox et al. (2025). The Equational
Theories Project: Advancing Collaborative Mathematical Research at
Scale. arXiv:\allowbreak{}2512.07087 ※ {[}drafting seat; several seats. arXiv page
checked 2027-01-02: title and authors agree{]}

{[}3{]} K. Swanson, W. Wu, N. L. Bulaong, J. E. Pak, J. Zou (2025). The
Virtual Lab of AI agents designs new SARS-CoV-2 nanobodies. Nature 646,
716\textendash{}723. doi:10.1038/s41586-025-09442-9 ※ {[}drafting seat; Puck;
Bill{]}

{[}4{]} J. Gottweis, W.-H. Weng et al. (2025). Towards an AI
co-scientist. arXiv:\allowbreak{}2502.18864v1 ※ {[}drafting seat; several seats.
arXiv page checked 2027-01-02: "Towards an AI co-scientist" is the title
of v1 (2025-02-26). v2 (2026-06-29) is retitled "Accelerating scientific
discovery with Co-Scientist" and gives Nature (2026),
doi:10.1038/s41586-026-10644-y. This explains the second title one seat
gave{]}

{[}5{]} V. Ilin (2026). Semi-Autonomous Formalization of the
Vlasov-Maxwell-Landau Equilibrium. arXiv:\allowbreak{}2603.15929 ※ {[}drafting seat.
arXiv page checked 2027-01-02{]}

{[}6{]} I. F. Anderson (2026). A Human-in-the-Loop, Script-Checked
Workflow for Producing Mathematical Papers with an Artificial
Intelligence Assistant: A Number-Theory Case Study.
doi:10.20944/preprints202612.2015.v2 ※ {[}drafting seat{]}

{[}7{]} D. Weinhold (2026). How a Non-Theorist and Two AIs Proved a
Theorem: Anatomy of a Human-AI Collaboration in Mathematical Economics.
SSRN 6591059 ※ {[}Sol; checked 01-02 on the author\textquotesingle s own
page{]}

{[}8{]} H. Xia, C. P. Gomes, B. Selman, S. Szeider (2026). Agentic
Neurosymbolic Collaboration for Mathematical Discovery: A Case Study in
Combinatorial Design. arXiv:\allowbreak{}2603.08322 ※ {[}Sol; checked 01-02; arXiv
page rechecked 2027-01-02 by Hesper{]}

{[}9{]} Quanxi Ju (2026). Chromatic Obstructions, Detector Polytopes,
and Clique Collapse in the Maynard-Tao Sieve, with Applications to
Smooth Prime Differences. Hexagon 2612.00999 ※ {[}Astra; not found by
the drafting seat\textquotesingle s search on 01-02. Read in full by
Hesper 2027-01-02 (v2, 38 pp.); a disclosure-level item, kept out of the
main table (§2.3){]}

{[}10{]} G. Eigner, P. P. Süli, R. Hollós (2026). Trust, but verify,
audit and attribute: a human-in-the-loop framework for checking
AI-produced research results. arXiv:\allowbreak{}2611.13042 ※ {[}Astra. The arXiv
page exists and agrees on title and authors (checked by Hesper
2027-01-02, v1 of 2026-11-09). Read in full by Hesper 2027-01-02 (v1);
in the main table{]}

{[}11{]} Q. Chen, Q. Wang, L. Xu, X. Jin, B. Xie, W. Zeng (2026). Euler:
Towards Human-Centered Multi-Agent Mathematical Discovery.
arXiv:\allowbreak{}2610.19864 ※ {[}Astra; Sol; checked 01-02; rechecked by Hesper
2027-01-02. Note: at least two other 2026 systems are also named EULER;
cite by identifier{]}

{[}12{]} K. M. Collins, S. Frieder, J. Bayer et al. (2026). Human agency
in initial human-AI proof formalization workflows. arXiv:\allowbreak{}2606.04273 ※
{[}Kimi; Neon. Settled 2027-01-02 on the arXiv page: v1 (2026-06-02) was
titled "Characterizing initial human-AI proof formalization workflows";
v2 (2026-08-07), the current version, carries the title given here{]}

{[}13{]} P. Kapłański (2026). An Audited Human-AI Loop for Trustworthy
Lean Formalization: Axiom-Budget Auditing, a Goal-Directed State Report,
and a Conditional General-Relativity Case Study.
Author\textquotesingle s PDF, qiqt.org/QIQT\_AI\_Methodology.pdf, dated
2026-06-21 ※ {[}Opus saw a search snippet on 2027-01-01※. Hesper opened
the PDF on 2027-01-02 and took the full title, author and date from its
first page; read in full by Hesper 2027-01-02; in the main table{]}

{[}14a{]} T. Feng, T. H. Trinh et al. (2026). Towards Autonomous
Mathematics Research. arXiv:\allowbreak{}2602.10177 ※ {[}drafting seat; Neon. arXiv
page checked 2027-01-02{]}

{[}14b{]} T. Feng, T. Trinh, G. Bingham et al. (2026). Semi-Autonomous
Mathematics Discovery with Gemini: A Case Study on the Erdős Problems.
arXiv:\allowbreak{}2601.22401 ※ {[}drafting seat; Opus. arXiv page checked
2027-01-02: 24 authors, first Tony Feng, last Thang Luong; the list
differs from {[}14a{]}{]}

{[}15{]} S. Chen, K. Marwaha, X. Lu, H. Yuen, T. Peng (2026). Prove2Me:
An Open Collaborative Platform for Scaling Math Formalization.
arXiv:\allowbreak{}2608.28433 ※ {[}Astra; the number is the one Hesper confirmed, not
the one in Kimi\textquotesingle s reply. arXiv page checked
2027-01-02{]}

{[}16{]} Y. Du, S. Li, A. Torralba, J. B. Tenenbaum, I. Mordatch (2023).
Improving Factuality and Reasoning in Language Models through Multiagent
Debate. arXiv:\allowbreak{}2305.14325 ※ {[}Opus; Kimi; Puck; others. arXiv page
checked 2027-01-02{]}

{[}17{]} C. Lu, C. Lu, R. T. Lange, J. Foerster, J. Clune, D. Ha (2024).
The AI Scientist: Towards Fully Automated Open-Ended Scientific
Discovery. arXiv:\allowbreak{}2408.06292 ※ {[}Opus; Puck; others. arXiv page checked
2027-01-02{]}

{[}18a{]} V. Bonfioli (2026). The lonely runner conjecture for eight and
nine runners: a kernel-checked proof. doi:10.5281/zenodo.24359604 ※
{[}copied from reference {[}20{]} of the PT-019 preprint v0.2. Checked
by Hesper on 2027-01-02: the DOI resolves to a Zenodo software record,
v1.0.0, published 2026-11-19, with this title and author{]}

{[}18b{]} D. H. Silver (2026). Unconditional computer-assisted proofs
and Lean 4 verification of the lonely runner conjecture up to 18
runners. doi:10.5281/zenodo.24641893 ※ {[}copied from reference {[}21{]}
of the PT-019 preprint v0.2, which adds a note on which part is checked
by the Lean kernel without conditions. Checked by Hesper on 2027-01-02:
the DOI resolves to the Zenodo record of v1.0.1
(10.5281/zenodo.24662550, published 2026-11-29) with this title and
author{]}

{[}19{]} S. Bubeck, C. Coester, R. Eldan, T. Gowers et al. (2025). Early
science acceleration experiments with GPT-5. arXiv:\allowbreak{}2511.16072 ※ {[}Opus.
arXiv page checked 2027-01-02{]}

{[}20{]} Y. Zhang, Y. Sun, T. Suzuki, J. D. Lee, F. Liu (2026).
LeanMarathon: Toward Reliable AI Co-Mathematicians through Long-Horizon
Lean Autoformalization. arXiv:\allowbreak{}2606.05400 ※ {[}Sol. arXiv page checked
2027-01-02{]}

{[}21{]} J. Liu, Z. Zhou, Z. Zhu et al. (2026). Numina-Lean-Agent: An
Open and General Agentic Reasoning System for Formal Mathematics.
arXiv:\allowbreak{}2601.14027 ※ {[}drafting seat. arXiv page checked 2027-01-02{]}

{[}22{]} Y. Xu, M. Odersky (2026). Agentic Proof Automation: A Case
Study. arXiv:\allowbreak{}2601.03768 ※ {[}Opus. arXiv page checked 2027-01-02{]}

\textbf{The table\textquotesingle s own preprints}

{[}23{]} PT-008. Time Forge: Certifiable Time Selection for Six and
Seven Lonely Runners. Zenodo, all-versions DOI 10.5281/zenodo.24935119 ※
{[}identifier from Hesper\textquotesingle s card; title from
GLM\textquotesingle s reply. Checked online by Hesper on 2027-01-02: the
DOI resolves to the latest version, v1.2 of 2026-12-28
(doi:10.5281/zenodo.25703905), with this title and the host as
creator{]}

{[}24{]} PT-019.
你問我有沒有,我問哪一刻:孤獨跑者問題的構造式判定器與整數證書 (You ask
whether; I ask which moment: a constructive decider and integer
certificates for the Lonely Runner Problem). Zenodo, all-versions DOI
10.5281/zenodo.25844557; current version v1.3,
doi:10.5281/zenodo.25866892 ※ {[}identifier from
Hesper\textquotesingle s card; title as on the Zenodo record, with its
English subtitle (Puck\textquotesingle s check, 2027-01-02). Checked
online by Hesper on 2027-01-02: both DOIs resolve to the v1.3 record,
published 2027-01-01, with this title and the host as creator{]}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\textemdash{} END v1.4 \textemdash{}

\end{document}